\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=24mm,top=22mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,aliascnt,placeins,needspace}
\newif\ifusexcharter
\IfFileExists{XCharter.sty}{\IfFileExists{newtxmath.sty}{\usexchartertrue}{}}{}
\ifusexcharter
  \usepackage{XCharter}
  \usepackage[charter]{newtxmath}
\else
  \usepackage{lmodern}
  \usepackage{charter}
\fi

\usepackage{booktabs}
\usepackage{array}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,patterns,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{microtype}
\DeclareUrlCommand\path{\urlstyle{same}}
\hypersetup{pdfauthor={Arindam Khan},pdftitle={},
  pdfkeywords={geometric knapsack, rectangle packing, approximation scheme, dynamic programming, hardness of approximation}}

\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newtheorem{auxclaim}{Claim}
\providecommand{\theHauxclaim}{\arabic{auxclaim}}
\newcommand{\claimsfor}[1]{%
  \setcounter{auxclaim}{0}%
  \renewcommand{\theauxclaim}{\getrefnumber{#1}.\arabic{auxclaim}}%
  \renewcommand{\theHauxclaim}{#1.\arabic{auxclaim}}}
\newenvironment{claimproof}%
  {\begin{proof}[Proof of the claim]}%
  {\end{proof}}
\crefname{auxclaim}{Claim}{Claims}
\Crefname{auxclaim}{Claim}{Claims}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{remark}
\newtheorem*{observation}{Remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\OPTlay}{\mathrm{OPT}_{K,\rho}}
\newcommand{\kround}{k_{\mathrm{round}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb{R}}
\newcommand{\lmin}{\ell^{\min}}                 
\newcommand{\capa}{\mathrm{cap}}                
\newcommand{\cost}{\mathrm{cost}}               
\newcommand{\cmin}{\mathrm{cost}^{\min}}        
\newcommand{\DP}{\mathrm{DP}}
\newcommand{\tmax}{t^{\max}}                    
\newcommand{\lmark}{\ell^{\mathrm{mark}}}       
\newcommand{\lhat}{\widehat{\ell}}              
\newcommand{\Tbig}{T^{\mathrm{big}}}            
\newcommand{\cin}{c^{\mathrm{in}}}              
\newcommand{\xterm}{x_{\mathrm{term}}}
\newcommand{\yterm}{y_{\mathrm{term}}}
\newcommand{\unit}{\mathrm{unit}}
\newcommand{\mlef}{m_{\mathrm{left}}}
\newcommand{\mrig}{m_{\mathrm{right}}}

\newcommand{\Kfr}{K_{\mathrm{f}}}               
\newcommand{\Ncol}{N_{\mathrm{col}}}            
\newcommand{\Nint}{N_{\mathrm{int}}}            
\newcommand{\hgap}{h_{\mathrm{gap}}}
\newcommand{\nbox}{n_{\mathrm{box}}}
\newcommand{\Rsrc}{R_{\mathrm{src}}}
\newcommand{\wnorm}{\bar{w}}
\newcommand{\lcore}{\ell_{\mathrm{core}}}       
\newcommand{\Npc}{N_{\mathrm{pc}}}              
\newcommand{\hnorm}{\bar{h}}

\definecolor{horfill}{RGB}{180,219,217}
\definecolor{hordraw}{RGB}{12,77,78}
\definecolor{verfill}{RGB}{239,181,150}
\definecolor{verdraw}{RGB}{114,48,20}
\definecolor{neutral}{RGB}{232,235,240}
\definecolor{neutraldraw}{RGB}{57,68,86}
\tikzset{every picture/.append style={line width=1.02pt},
  every node/.append style={text=black},
  thin/.style={line width=1.02pt},semithick/.style={line width=1.05pt},
  thick/.style={line width=1.12pt},very thick/.style={line width=1.35pt}}
\pgfdeclarepatternformonly{diagonal hatch}
  {\pgfpoint{-1pt}{-1pt}}{\pgfpoint{7pt}{7pt}}{\pgfpoint{6pt}{6pt}}{%
  \pgfsetlinewidth{1.02pt}\pgfpathmoveto{\pgfpoint{-.6pt}{-.6pt}}%
  \pgfpathlineto{\pgfpoint{6.6pt}{6.6pt}}\pgfusepath{stroke}}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{definition}{Definition}{Definitions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\setlist{leftmargin=*,itemsep=2pt,topsep=3pt,parsep=0pt}

\title{Polynomial-Time Approximation Schemes \\for Geometric Knapsack}
\author{Arindam Khan\thanks{Indian Institute of Science, Bengaluru, India. \href{mailto:arindamkhan@iisc.ac.in}{Email: \texttt{arindamkhan@iisc.ac.in}}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In the (two-dimensional) \emph{geometric knapsack problem}, we are given a set of rectangular items with associated profits and a rectangular knapsack. The goal is to find a maximum-profit subset of items that admits a non-overlapping, axis-aligned packing into the knapsack. We present a deterministic polynomial-time approximation scheme (PTAS) for both variants of the problem: (i) when only translations are allowed, and (ii) when both translations and $90^\circ$ rotations are allowed.
We show that there exists a near-optimal packing consisting of a constant number of rectangular \emph{containers} and \emph{interacting strips}, and that a packing of this form can be found \emph{efficiently}. 
The scheme extends to rectilinear knapsacks of bounded complexity
and to any fixed number of rectangular knapsacks. We prove hardness
of approximation for knapsacks of unbounded boundary complexity and
for a multiple-choice variant.
\end{abstract}

\begin{quote}
\small
\textbf{Key words.}
geometric knapsack, rectangle packing, approximation scheme,
dynamic programming, hardness of approximation
\end{quote}

\begin{quote}
\small
\textbf{Disclosure on AI Use.}
The results were obtained using GPT Astra 6.3.
The author's intellectual contribution was limited, consisting primarily
of posing the research questions, suggesting directions and guiding
subsequent iterations. Almost all mathematical ideas and proofs were
generated by AI. The author drafted parts of the manuscript, principally
in Section~1. GPT Astra and Claude Fable were used for exposition and
for checking the arguments. A complete human verification of the proofs
remains to be carried out.
\end{quote}

\section{Introduction}\label{sec:intro}
Geometric knapsack is a fundamental problem in geometric packing, approximation algorithms, and operations research, studied since the classical work of Gilmore and Gomory~\cite{GG65}.
The problem generalizes the classical knapsack problem and finds many applications in logistics, cutting stock, scheduling, and resource allocation~\cite{JZ07,ILMMM21}.

Formally, the knapsack is a rectangle $[0,W]\times[0,H]$. Each of the
$n$ items has width $w_i$, height $h_i$, profit $p_i$, and a nonempty
set $O_i\subseteq\{0^\circ,90^\circ\}$ of allowed orientations. We seek
a maximum-profit subset that can be packed into the knapsack. The
items must be axis-parallel and have pairwise disjoint interiors.
We write $\OPT$ for the optimum profit. In the two standard variants,
all orientations are fixed (\emph{2DK}), or every item may be rotated
by $90^\circ$ (\emph{2DKR}). When all profits are one, we refer to
the \emph{cardinality} case.

If the orientations are fixed and every item has height $H$, we
recover the classical knapsack problem, for which Ibarra and
Kim~\cite{IK75} gave a fully polynomial-time approximation scheme.
Already for squares, such a scheme is impossible unless
$\mathrm{P}=\mathrm{NP}$. Indeed, deciding whether $n$ given squares
fit in a square is strongly NP-complete~\cite{LTWYC90}.

The simplest relaxation of 2DK charges each item its area and
solves a one-dimensional knapsack problem of capacity $WH$.
Caprara and Monaci~\cite{CM04} showed that, after removing items
that do not fit individually, the gap of this relaxation is exactly
three. The lower bound already holds for three unit-profit squares
of side just over $1/2$ in a unit square. Their total area is less
than one, yet no two fit together. Jansen and Zhang~\cite{JZ07}
obtained a $(2+\eps)$-approximation for both 2DK and 2DKR. 
\Cref{tab:intro-ratios} summarizes subsequent improvements. 
Among published works, for square knapsacks the present best polynomial-time approximation ratios for 2DK and 2DKR are $13/7+\eps$ and $190/127+\eps$, respectively \cite{KKW26}. 
For arbitrary rectangular knapsack, $2+\eps$-approximation is still the best-known for 2DKR \cite{JZ07, KKW26}.

\begin{table}[htbp]
\centering
\small
\caption{Selected approximation guarantees for a square knapsack. The starred row uses
pseudopolynomial time. A dash indicates that no separate
bound is listed. }
\label{tab:intro-ratios}
\begin{tabular}{@{}lcccc@{}}
\toprule
&\multicolumn{2}{c}{Arbitrary profits}&\multicolumn{2}{c}{Unit profits}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
&2DK&2DKR&2DK&2DKR\\
\midrule
Jansen and Zhang~\cite{JZ07} & $2+\eps$ & $2+\eps$ & $2+\eps$ & $2+\eps$\\
G\'alvez et al.~\cite{GGIHKW21} & $17/9+\eps$ & $3/2+\eps$ & $558/325+\eps$ & $4/3+\eps$\\
G\'alvez et al.~\cite{GGKRW21}\textsuperscript{*} & $4/3+\eps$ & $4/3+\eps$ & $4/3+\eps$ & $5/4+\eps$\\
Kar, Khan and Wiese~\cite{KKW26} & $13/7+\eps$ & $190/127+\eps$ & --- & PTAS\\
Huber, Jansen and Pirotton~\cite{HJP26} & PTAS & --- & PTAS & ---\\
\Cref{thm:main} & PTAS & PTAS & PTAS & PTAS\\
\bottomrule
\end{tabular}
\end{table}

Neither 2DK nor 2DKR admits an EPTAS unless FPT = W[1], even in the cardinality case \cite{GKW19}. 

Christensen, Khan, Pokutta and Tetali~\cite[Problem~6]{CKPT17}
listed the approximability of geometric knapsack among ten open
problems in multidimensional packing. The central question is the
following.

\begin{quote}\itshape
Does geometric knapsack admit a polynomial-time approximation scheme
(PTAS) with fixed orientations? What if every item may be rotated by
$90^\circ$?
\end{quote}

\subsection{Our results}
We resolve this longstanding open problem, by providing PTASes for 2DK and 2DKR. 
A single algorithm handles both variants, even when only a
specified subset of the items may be rotated.

\begin{theorem}\label{thm:main}
For every fixed $\eps>0$, there is a deterministic polynomial-time
algorithm for geometric knapsack with prescribed (axis-aligned) orientation sets
that packs items of profit at least $\OPT/(1+\eps)$ in the given
knapsack. 
\end{theorem}

We provide two extensions that help delineate the scope of \cref{thm:main}.

\begin{itemize}
\item \emph{The shape of the knapsack.}
The scheme extends to rectilinear polygons with a fixed bound on
the total number of boundary vertices, including those of holes
(\cref{thm:polygon}). This includes any fixed number of separate
rectangular knapsacks. On the other hand, with unrestricted boundary complexity,
there is no PTAS unless $\mathrm{P}=\mathrm{NP}$, even for a simply
connected staircase that is both $x$- and $y$-monotone. This holds
with or without rotations, both for unit profits and for profits
equal to the item areas (\cref{thm:polygon-hard}).

\item \emph{The shapes of an item.}
Rotation gives an item a choice between two rectangles. How much
does it matter that the two rectangles have the same side lengths (but swapped dimensions)?
In the general multiple-choice knapsack, if an item offers two arbitrary rectangles 
and we may use at most one, the problem is NP-hard to approximate within
$22/21-\delta$ for every sufficiently small constant $\delta>0$,
even for unit profits in a square (\cref{thm:choice-hard}).
\end{itemize}

\subsection{Brief outline of previous techniques, and our approach}

Now, we briefly describe the previous techniques and their challenges. 
\emph{Container packing} is a common technique that intuitively reduces the 2D packing problems into packing into constant number of 1D packing problems. 
In this case, one guesses a constant
number of pairwise interior-disjoint rectangular \emph{containers}.
Each container holds a stack of rows, a stack of columns, or a set
of items small in both dimensions relative to the container. For
example, to fill a row container we need only check that each width
fits and that the heights sum to at most the height of the container.
Once the containers are fixed, assigning items to them amounts to
a generalized assignment problem with a constant number of bins.
This last step admits a PTAS~\cite{GGIHKW21}.

However, container packing has its own limitations. 
G\'alvez et al.~\cite[Lemma~12]{GGIHKW21} 
showed an example where all rectangles are  packed in an L-shaped region and  container packing for such instances loses nearly factor 2 for 2DK. 
In fact, the same hardness example can be extended to rectangular knapsacks for 2DKR.
Stretching the instance horizontally until every item's width exceeds the knapsack height makes all rotated orientations infeasible, while preserving the container-packing lower bound.

To go beyond container packing,  G\'alvez et al.~\cite{GGIHKW21}
allowed one such L-shaped region in addition to the containers. In their
L-packing problem, each horizontal item is wider than half the
knapsack and each vertical item is taller than half the knapsack.
The rows can be ordered by decreasing width and the columns by
decreasing height. Their PTAS restricts the cumulative heights
and widths to polynomial-size sets and finds the two subsequences
and their interleaving by dynamic programming.

Kar, Khan and Wiese~\cite{KKW26} showed that in the cardinality
case of 2DKR one can recover almost the entire optimum using a
constant number of containers. Their key observation is a resource
contraction lemma. For some $\kappa=\kappa(\eps)>0$, at least
$(1-\eps)\OPT-O_\eps(1)$ items fit in an $N\times(1-\kappa)N$
rectangle. For small $\OPT$ one can enumerate the solution.
For large $\OPT$ the additive loss is negligible, and the free
strip makes it possible to complete the packing. They also gave
a PTAS for arbitrary profits when every item has at least one side
of length at most $\delta(\eps)N$ for a sufficiently small
$\delta(\eps)>0$.

However, a single large item changes the weighted case. Losing that item
may cost a constant fraction of the profit. Indeed, Kar et
al.~\cite{KKW26} constructed instances with only one large item
on which a $(3/2-\delta)$-approximation by standard containers
requires $\Omega(\delta\log N)$ containers, even with rotations.
To improve on $3/2$, they again allow one L, with a short
vertical arm and a long horizontal arm. The different arm lengths
help decide which way to turn the items. 
However, their techniques do not beat 2-approximation for 2DKR with rectangular knapsacks.

One may ask why not allow several L-shaped regions and run the algorithm for
one L in each of them? 
The difficulty already arises even with two disjoint L-shaped regions.
One can fill a single L in order along its staircase~\cite{GGIHKW21}.
But for two L-regions, an item may be eligible in both L's, perhaps as a row in one and a column
in the other. It is unclear how to handle this. 

G\'alvez et al.~\cite{GGKRW21} explicitly raised this difficulty
and gave a way of handling several L's, U's, Z's and spirals in
pseudopolynomial time. However, it is unclear how to extend this to polynomial-time setting. 
In fact, Galvez et al. \cite{GGIHKW21} asks PTASes for several special cases as interesting open problems: is there a PTAS when all items are long and are packed in a ring-shaped region? Is there a PTAS for 2DK if the packing area is O (1) given L-shapes, rather than only one L-shape? 


We start with an arbitrary packing and follow the long, thin
items through the corridors of Adamaszek and Wiese~\cite{AW15}
and G\'alvez et al.~\cite{GGIHKW21}. At a Z-bend the two ends of
a stack may favor opposite orders. We divide the stack into bands
and straighten one end of each band by removing a low-profit
portion and translating the remaining pieces. The structural
theorem (\cref{thm:geometry}) leaves a bounded number of containers,
frames and strips. A frame lets several items placed side by side
act as a single entry in a strip. Each strip interacts with at
most one neighbor at either end. The resulting components are
paths and cycles, and a single corner may still have linearly
many steps.

When we process a row, some columns
preceding it in a corner may still be undecided, even though
others that follow it have already been placed. We therefore allow
gaps in a partially constructed staircase. We show that, after
a small loss of profit, the items can be processed by thickness
scales with only a bounded number of gaps at any one time.
We describe a gap by the depths of the two strips at its endpoints.
Rounding these depths to polynomial-size sets gives a polynomial
number of states, even for a staircase with linearly many steps.

With rotations the thickness of an item depends on its orientation.
To process items by thickness before knowing the rotation, we first
fix the \emph{physical side} that runs along a strip.
For example, $w_i$ can run horizontally at $0^\circ$ or vertically
at $90^\circ$. Both choices have thickness $h_i$.
We restrict the eligible lengths on each strip to an interval
$[a,2a]$ specific to that strip. Group items by their eligible pairs of strip
and side. In a group offering both sides, the widths then vary by
at most a factor of two, and so do the heights. The grouping argument of
\cref{lem:compression} exploits these two bounds to fix the side
while leaving the strip undecided (\cref{cor:side}).

\subsection{Other related work}\label{sec:related}

Adamaszek and Wiese~\cite{AW15} obtained a quasipolynomial-time
approximation scheme for 2DK and 2DKR when the input numbers are
quasipolynomially bounded integers. PTASes are known for square
items~\cite{JS12} and for rectangles when the ratio between
the largest and smallest profit densities is bounded by a
constant~\cite{BCJPS09}.

 With
one-dimensional resource augmentation, Jansen and
Solis-Oba~\cite{JS09} pack profit at least $(1-\eps)\OPT$ for
a unit square into a rectangle of width one and height $1+\eps$,
with or without rotations. In a guillotine packing, successive
edge-to-edge cuts must separate all the pieces without cutting
through any of them. For polynomially bounded integral data,
Khan, Maiti, Sharma and Wiese~\cite{KMSW21} gave a PTAS in both
orientation models relative to the best guillotine packing.
Their structural result also uses boxes and L-shaped regions.

 Buchem, Deuker and Wiese~\cite{BDW24} obtained near-linear-time
algorithms with ratios $2+\eps$ for 2DK and $17/9+\eps$ for
2DKR, as well as an approximation scheme in near-linear time
for hypercubes in fixed dimension. 

With the value of the optimal solution $k$ in the cardinality case, as parameter, Grandoni, Kratsch
and Wiese~\cite{GKW19} proved W[1]-hardness for both variants and
gave a parameterized approximation scheme for 2DKR. Such a scheme
may take time $f(k,\eps)n^{g(\eps)}$. For fixed orientations,
Mari, Picavet and Pilipczuk~\cite{MPP23} obtained a parameterized
scheme when every item is wider than it is tall, the knapsack
has bounded aspect ratio, and all side lengths are polynomially
bounded integers.

\subsection{Parallel and independent work}
Huber, Jansen and Pirotton~\cite{HJP26} independently obtained a
PTAS for 2DK.\footnote{Their preprint appeared on Hexagon on
16 December 2026. Our initial derivation of the fixed-orientation
result predates our reading of their paper. We became aware of the
preprint on 19 December 2026 and consulted it while revising this
manuscript.}
Both proofs start from the corridor decomposition of Adamaszek
and Wiese~\cite{AW15} and G\'alvez et al.~\cite{GGIHKW21}. 
Both
remove Z-bends by deleting a thin portion of small profit and shifting
nearby strips. The exchanges of~\cite[Lemmas~12 and~27]{HJP26}
correspond to our \cref{lem:exchange}, packet grouping
\cite[Lemma~28]{HJP26} to \cref{lem:compression} (compression), and prefix rounding
\cite[Lemma~33]{HJP26} to \cref{lem:grid} (prefix grid). Both algorithms bound the
number of runs in a dynamic program over thickness scales.

The main difference concerns rotations, left open in~\cite{HJP26}.
Huber et al.~\cite[Lemma~30]{HJP26} separate the items for horizontal
and vertical stacks. \Cref{cor:side} fixes only the side to be
used longitudinally. It can therefore retain both directions. Their packet lemma allows a temporary increase
in bin loads, repaired in~\cite[Section~5.11]{HJP26}.
\Cref{lem:compression} preserves each bin's cost bound directly,
even for arbitrary item costs.

On cycles they use separators in strongly connected components of
a precedence graph~\cite[Lemma~40]{HJP26}. We duplicate a strip and
synchronize its two readings in consecutive laps (\cref{lem:cycles}).
For layout feasibility we implement the endpoint constraints by
longest paths (\cref{sec:guess}, cf.~\cite[Lemma~45]{HJP26}).

\subsection{Organization}\label{sec:organization}
\Cref{sec:model} defines layouts and gives an overview. The structural
proof is in \cref{sec:three} and the algorithm is described in \cref{sec:scheme,sec:fill}. To start with the algorithm one needs
only \cref{thm:geometry,rem:interface}. For the role of rotations,
see \cref{thm:strip,lem:compression,cor:side}.
\Cref{sec:extensions} treats extensions and hardness. \Cref{sec:notation} collects notation
and terms. \Cref{app:proofs} gives the proof of the protected-corridor decomposition.

\FloatBarrier

\section{Preliminaries and overview of techniques}\label{sec:model}

The knapsack may have arbitrary aspect ratio. For 2DK one can
always rescale the two axes independently to obtain a square.
For 2DKR this requires some care. In the rescaled instance the two
options of an item are $(w_i/W,h_i/H)$ and $(h_i/W,w_i/H)$.
Unless $W=H$, one is generally no longer a rotation of the other.
We use this rescaling in the structural argument (\cref{sec:three}),
where the orientation of each packed item is already fixed.

Write $(w_i^o,h_i^o)$ for the dimensions at angle $o\in O_i$.
Remove infeasible angles and items without a feasible angle. We call a quantity
\emph{bounded} if it is at most a computable function of the fixed
parameters, independent of the input length. To \emph{guess} means to try
all candidate values.

\subsection{One order at two corners}\label{sec:strips}

Read a stack of rows from its outer edge inwards. Columns entering
from the left and columns entering from the right must encounter the
rows in the same order. We describe each encounter separately, using
one common list for the rows.

\begin{definition}[Strips]\label{def:strip}
A strip $s$ is a rectangle $R_s$ with a designated \emph{outer edge}.
Along this edge its \emph{span} is $L_s$, and across it its
\emph{budget} is $T_s$. The distance from this edge is the
\emph{depth}. We call the two directions longitudinal and transverse.
A family of strips is \emph{well placed} if it has a simple
\emph{interaction graph} of maximum degree two satisfying the
following conditions. We write $u\sim s$ if $u$ and $s$ are adjacent.\phantomsection\label{nt:adjacent}
\begin{enumerate}[label=(P\arabic*),leftmargin=2.8em]
\item Nonadjacent strips have disjoint interiors.
\item Adjacent strips are perpendicular and have a common vertex lying
on both of their outer edges. Each transverse interval is contained in the other's
longitudinal interval. Their intersection is the \emph{corner}.
\item Two neighbors of a strip use opposite longitudinal ends.
\end{enumerate}
\end{definition}

The geometry of a layout specifies which strips meet and where
the containers lie. A \emph{word} at each shared corner specifies how
the two lists of entries interleave.

\begin{definition}[Lists and margins]\label{def:word}
Strip $s$ carries an ordered list of entries $i$ of length $\ell_i$
and thickness $t_i$. At an edge $\{s,u\}$ of the interaction graph,
a \emph{word} interleaves the
two complete lists in their given orders. The margin $x_{u,i}$ of
$i$ on $s$ is the total thickness of the entries of $u$ preceding
$i$ in this word. We use one list on $s$ in both incident words.
Feasibility requires
\begin{equation}\label{eq:feasible}
 \sum_{i\text{ on }s}t_i\le T_s,\qquad
 \ell_i+\sum_{u\sim s}x_{u,i}\le L_s\quad(i\text{ on }s).
\end{equation}
We call the second inequality the \emph{length test}.
\end{definition}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=0.47]
  \draw[densely dashed,hordraw] (0,0) rectangle (10,4);
  \draw[densely dashed,verdraw] (0,0) rectangle (4,9);
  \fill[verfill] (0,1) rectangle (1,9);   \draw[verdraw] (0,1) rectangle (1,9);
  \fill[verfill] (1,3) rectangle (3,9);   \draw[verdraw] (1,3) rectangle (3,9);
  \node[] at (0.5,5.6) {\small $v_1$};
  \node[] at (2,6.2) {\small $v_2$};
  \fill[horfill] (0,0) rectangle (9,1);   \draw[hordraw] (0,0) rectangle (9,1);
  \fill[horfill] (1,1) rectangle (9,3);   \draw[hordraw] (1,1) rectangle (9,3);
  \fill[horfill] (3,3) rectangle (10,4);  \draw[hordraw] (3,3) rectangle (10,4);
  \node[] at (5,0.5) {\small $h_1$};
  \node[] at (5.4,2) {\small $h_2$};
  \node[] at (6.8,3.5) {\small $h_3$};
  \draw[very thick,hordraw] (0,0) -- (10,0);
  \draw[very thick,verdraw] (0,0) -- (0,9);
  \node[below] at (6.5,-0.1) {\small outer edge of the horizontal strip};
  \node[rotate=90,above] at (-0.1,5) {\small outer edge of the vertical strip};
  \node[anchor=west,align=left] at (11.8,7.4)
     {\small edge word:\ \ $h_1,\,v_1,\,h_2,\,v_2,\,h_3$};
  \node[anchor=west,align=left] at (11.8,5.3)
     {\small length test of $h_3$ (span $10$):\\[1pt]
      \small $\ell_{h_3}+t_{v_1}+t_{v_2}=7+1+2=10$};
  \node[anchor=west,align=left] at (11.8,2.6)
     {\small length test of $v_2$ (span $9$):\\[1pt]
      \small $\ell_{v_2}+t_{h_1}+t_{h_2}=6+1+2=9$};
\end{tikzpicture}
\caption{A horizontal strip of span $10$ and a vertical strip of span $9$, both
of budget $4$, share a $4\times4$ corner. Each entry pays only for the opposite
entries that precede it in the edge word. The entries $h_3$ and $v_2$ are tight
in their length tests.}
\label{fig:corner}
\end{figure}

In \cref{fig:corner}, $h_3$ has seven units left after the two
columns, whereas $h_1$ can use the full span. A cut reserving three
units for the columns along the entire stack would exclude $h_1$
and $h_2$. With two neighbors the row must pay both margins at once.

\begin{lemma}[Realization]\label{lem:realize}
Feasible lists and words on well-placed strips give a packing.
\end{lemma}
\begin{proof}
Place each entry at the depth given by the total thickness of its
predecessors on its own list. Start it at the required margin at
one end, taking a missing margin to be zero. The length test leaves
the required margin at the other end. If $i$ precedes $j$ in a
corner word, the margin of $j$ covers the entire depth interval
of $i$, since the word respects the list containing $i$. Thus the
two interiors are disjoint. All other pairs are separated by their
depths or by (P1). This placement uses no global order of the entries.
\end{proof}

\paragraph{A ring.}
In a $10\times10$ square, use strips $A,B,C,D$ of budget three
along the bottom, right, top and left sides. Each list has lengths
$9,7,5$ and unit thicknesses, from the outside in. Write
$a_j$ for the $j$th entry of $A$, and similarly on the other strips.
Use the word $a_1 b_1 a_2 b_2 a_3 b_3$ and its cyclic relabelings.
Entry $a_j$ has exactly $10-j-(j-1)$ units available.
All tests hold, yet $a_1\prec b_1\prec c_1\prec d_1\prec a_1$.
No single scan can realize these words (\cref{fig:ring}).
In their preliminary decomposition, G\'alvez et al.~\cite[p.~39:7]{GGKRW21}
open a ring by discarding one of its four arms. For unit profits this
would discard a quarter of the profit in our example. In
\cref{sec:cycles} we keep the ring and split the scan instead.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.535cm,y=.535cm,font=\small]
\draw[neutraldraw] (0,0) rectangle (10,10);
\foreach \j in {1,2,3}{
 \filldraw[fill=horfill,draw=hordraw] (\j,\j-1) rectangle (11-\j,\j);
 \filldraw[fill=verfill,draw=verdraw] (10-\j,\j) rectangle (11-\j,11-\j);
 \filldraw[fill=horfill,draw=hordraw] (\j-1,10-\j) rectangle (10-\j,11-\j);
 \filldraw[fill=verfill,draw=verdraw] (\j-1,\j-1) rectangle (\j,10-\j);
 \node at (5.5,\j-.5) {$a_{\j}$};
 \node at (10.5-\j,5.5) {$b_{\j}$};
 \node at (4.5,10.5-\j) {$c_{\j}$};
 \node at (\j-.5,4.5) {$d_{\j}$};
}
\node[] at (5,5) {$4\times4$};
\draw[densely dashed,thick,neutraldraw] (7,0) rectangle (10,3);
\begin{scope}[shift={(13.4,1.3)},x=1.18cm,y=1.18cm]
\draw[step=1,neutraldraw!27] (0,0) grid (3,3);
\draw[->] (0,0)--(3.52,0) node[right] {$A$};
\draw[->] (0,0)--(0,3.5) node[above] {$B$};
\foreach \j in {1,2,3}{
\draw[hordraw,very thick] (\j-1,\j-1)--(\j,\j-1) node[midway,below] {$a_{\j}$};
\draw[verdraw,very thick] (\j,\j-1)--(\j,\j) node[midway,right] {$b_{\j}$};
}
\node[below left] at (0,0) {\footnotesize $0$};
\node[above] at (3,3) {\footnotesize $(3,3)$};
\end{scope}
\end{tikzpicture}
\caption{A feasible ring with no common processing order, since
$a_1\prec b_1\prec c_1\prec d_1\prec a_1$. The path shows the depths
on $A,B$ at the dashed corner. Row $a_2$ pays one unit for $b_1$ on
the right and two for $d_1,d_2$ on the left, leaving length $7$.}
\label{fig:ring}
\end{figure}

\subsection{Layouts}\label{sec:layouts}

\begin{definition}[Layout]\label{def:layout}
A layout of parameter $0<\rho\le1/2$ consists of well-placed strips,
frames and rectangular containers in the knapsack.
\begin{itemize}
\item An entry of a strip is an item or a rectangular \emph{frame}.
The item lengths on $s$ lie in $[\lmin_s,2\lmin_s]$ for some
$\lmin_s>0$. The lists and words satisfy~\eqref{eq:feasible}.
\item A frame contains interior-disjoint containers. Free containers
lie outside the strips, with interiors disjoint from them and each
other. Frames cannot be nested.
\item A container $C$ of dimensions $w_C\times h_C$ holds a single fitting item,
a horizontal stack (rows of width at most $w_C$ and total height at
most $h_C$), a vertical stack (the transposed rule), or small items.
In the last case widths are at most $\rho w_C$, heights at most
$\rho h_C$, and total area at most $(1-2\rho)w_Ch_C$.
\end{itemize}
Each selected item occurs once, at a permitted angle. All tests use
that same angle. Write $\OPTlay$ for the maximum profit over layouts
with at most $K$ objects, counting strips, frames and containers.
\end{definition}

Two strips, one frame and three containers inside it count as six
objects, however many ordinary entries the strips carry. The
factor-two restriction applies only to ordinary entries.

\begin{lemma}[Next fit decreasing height]\label{lem:shelf}
Next fit decreasing height packs all the small items of
\cref{def:layout} in their container.
\end{lemma}
\begin{proof}
Here is the shelf estimate of G\'alvez et al.~\cite[Theorem~8]{GGIHKW21}
for the algorithm of Coffman et al.~\cite{CGJT80}. Scale the container
to the unit square. Process items by nonincreasing height, opening
a new shelf whenever the next item does not fit across the current one.
Let $h_i$ be the first height on shelf $i$. If shelf $j+1$ is the
first to exceed the height limit, the total item area on the
first $j$ shelves exceeds
\[
 (1-\rho)(h_2+\cdots+h_{j+1})>(1-\rho)^2 .
\]
Indeed each closed shelf $i$ uses width greater than $1-\rho$, all
its items have height at least $h_{i+1}$, and $h_1\le\rho$.
This contradicts the area bound $1-2\rho$.
\end{proof}

\subsection{Proof strategy for the main theorem}\label{sec:roadmap}

The best layout profit $\OPTlay$ links the two parts of the proof.
For rational $0<\rho\le1/20$ and a suitable $K=K(\rho)$, we have
\[
\begin{aligned}
  \OPTlay &\ge (1-4\rho)\OPT &&\text{by \cref{thm:geometry}},\\
  \text{profit returned} &\ge (1-8\rho)\OPTlay-\xi\OPT
        &&\text{by \cref{lem:layout}, for any fixed rational $\xi>0$}.
\end{aligned}
\]
The first bound is existential. We start with an optimal packing
and may use its orientations. For the second bound the algorithm
receives only the input and the constants $K,\rho,\xi$. In particular,
it must find both the geometry and the contents of a layout.

\subsubsection{The structural argument}

\paragraph{Finding the strips in a packing.}
Think first of long horizontal and vertical bars. A generic horizontal line
can cut only a bounded number of bars of width at least a fixed
fraction of the knapsack width. The same line may cut every vertical
bar in a stack. The corridor decomposition (\cref{lem:corridor}) lets
the direction of a cut change with the direction of the bars. Even
one bar cut this way may carry most of the profit. We therefore
repeat the decomposition, each time protecting the exceptional bars
of all earlier rounds. The new exceptions in one round must then
have small total profit.

Follow a horizontal arm of a corridor from bottom to top. If the
columns at both ends encroach farther and farther into the arm, we
can read the rows from bottom to top at both corners. At a Z-bend
the left margin can grow while the right margin shrinks. Reversing
the list merely exchanges the two problems. Suppose, however, that
we can free two units at the left end throughout a band. If the
right margin ranges from three to five there, we can charge every
row five units on the right. The saving on the left pays for the
increase of at most two. Now the left corner alone can determine
the order within the band. The sweep in \cref{lem:sweep} obtains
such savings along an entire path. Reassembly (\cref{lem:reassembly})
makes the choices agree where paths meet.

Once the available intervals are nested, we can move a group of rows
towards the wider end and use the resulting space to repack it as
a frame. The frame participates in each corner as a single rectangle.
This allows several short items to share a row while the two corners
still see the same list. \Cref{sec:structure} carries out this
construction with the tiny items and protected rectangles present.
It also ensures that ordinary entries on any one strip have comparable
lengths, a property used when choosing orientations.

\subsubsection{The algorithm}

\paragraph{Guessing a layout without guessing its staircases.}
A column pays for the \emph{sum} of the heights of all preceding rows.
Rounding individual heights upwards could invalidate the tight test
for $v_2$ in \cref{fig:corner}. By removing entries of small total profit we obtain
a polynomial set of possible cumulative depths while keeping every
prefix within its old budget (\cref{lem:grid}). We can now guess the
dimensions required by the lists and locate the strips using
difference constraints (\cref{sec:guess}). The choice of entries
and all corner words remains open.

\paragraph{What information must survive a decision?}
Return to $h_1v_1h_2v_2h_3$ in \cref{fig:corner}. Suppose that
$h_1,v_1,h_3$ have been placed. The two depths just after $v_1$
are $(1,1)$, and those just before $h_3$ are $(3,3)$. Whatever
fills this gap, the margin paid by $h_3$ is three. Thus we can
forget the internal order of a filled portion once its endpoints
are known. There are two qualifications. The other corner must
use the same rows at the same depths. Also, no later decision may
reuse an item. We meet the first condition by recording a common
subdivision of each strip and the second by considering all remaining
destinations of an item at one stage.

\paragraph{Why the order of decisions matters.}
A \emph{gap} is a maximal run of positions still to be filled in
a corner word. Even a forced word allows different filling orders. For $m\ge 3$, take a bottom
strip of span $4m$ and budget $m$ and a left strip of span $2m$ and
budget $2m$. Give them the following lists, indexed by $1\le j\le m$.
\[
 \begin{array}{c|cc}
       &\text{length}&\text{thickness}\\ \hline
  h_j & 4m-2(j-1)&1\\
  v_j & 2m-j&2
 \end{array}
\]
Row $h_j$ can have at most $j-1$ preceding columns, so it precedes
$v_j$. Column $v_j$ can have at most $j$ preceding rows, so it
precedes $h_{j+1}$ when $j<m$. The unique word is therefore
$h_1v_1\cdots h_mv_m$, and every length test is tight. Processing
the thinner items first leaves $m$ gaps. Processing consecutive
pairs leaves at most one (\cref{fig:gap-order}). Multiplying all
horizontal dimensions by $D\ge 1$ preserves the word and changes the
thicknesses to $1$ and $2D$. Thus the two families can lie in widely
separated thickness blocks.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.89cm,y=.75cm,font=\small]
\node[anchor=east] at (-.17,1.365) {All rows first};
\node[anchor=east] at (-.17,.365) {Three pairs first};
\foreach \j in {1,...,6}{
  \pgfmathtruncatemacro{\a}{2*\j-2}
  \foreach \y in {0,1}{
    \foreach \u/\entryname in {0/h,1/v}{
      \pgfmathtruncatemacro{\done}{(\y==1 && \u==0) || (\y==0 && \j<4)}
      \ifnum\done=1
        \draw[fill=horfill,draw=hordraw] (\a+\u,\y) rectangle ++(1,.73);
      \else
        \draw[draw=neutraldraw,dashed] (\a+\u,\y) rectangle ++(1,.73);
      \fi
      \node at (\a+\u+.5,\y+.365) {$\entryname_{\j}$};
    }
  }
}
\draw[decorate,decoration={brace,mirror,amplitude=3pt},neutraldraw]
 (6,-.12)--(12,-.12) node[midway,below=4pt] {\footnotesize one gap};
\end{tikzpicture}
\caption{Two orders of filling the same corner word for $m=6$.
Shading indicates the six positions already filled. The upper order
leaves six gaps. Each cell represents one position, irrespective of
its thickness.}
\label{fig:gap-order}
\end{figure}

\paragraph{One word for every stage.}
Choosing a new staircase at each stage could reverse an earlier
comparison and invalidate a length test. We prove a stronger property.

\begin{quote}\itshape
At a small loss of profit, we can fix one word per corner so that
after every outer stage of the schedule below, the unfilled positions
of each word form only a bounded number of intervals.
\end{quote}

\Cref{lem:runs} minimizes the number of switches between strips
in the word. This objective is independent of the stage. Too many
gaps at \emph{any} stage would allow a local rearrangement with
fewer switches.

\paragraph{Two levels of scheduling.}
Pairing consecutive positions presupposes that we know the word
and the destination of every item.  We need a rule that
can be applied to the input items themselves. We first fix a
longitudinal side for each item with strip options, so its thickness
is the same wherever it goes on a strip (\cref{sec:two-apps}).
We group the items into blocks of comparable thickness, allowing a
polynomial ratio within a block and a large separation between blocks.

The \emph{outer} program considers the blocks from thin to thick.
It can defer a thin row if it has room to let the small columns pass
it. Only lengths close to the space left by the large columns require
particular care. We cover these lengths by a bounded union of intervals
common to all strips. This allows us to enumerate polynomially many
possibilities for the set of items offered through a given stage.
The optimal packing is used only to prove that some sequence of
these guesses works.

One outer stage may have to process items deferred from many blocks.
Within a block, grouping by profit reduces the strip choices to a
logarithmic number of groups, called colors, with at most one selection
per color (\cref{lem:compression}). Remembering all subsets of these
colors is affordable for one block. Doing so simultaneously for an
unbounded number of blocks would lose polynomial time. The \emph{inner}
program retains the current block and visits the deferred blocks one
at a time. It must choose one insertion time for a row at both ends.
\Cref{lem:inner} shows how to do so while keeping the number of gaps
bounded inside the stage.

\paragraph{Filling one step.}
The remaining task involves only logarithmically many positions.
Along a path we can merge the corner words into a single scan
(\cref{lem:paths}). For the ring of \cref{fig:ring}, duplicate strip
$A$ to obtain a path. Its two copies may reach the same position
at different times. We divide the scan into laps so that the two
readings of each position occur in consecutive laps. A choice of
inexpensive cuts then limits how many laps must be processed together
(\cref{lem:cycles}). This last loss is charged only to the profit
inserted in the step.

\subsubsection{Reading the proof}
Follow the left column of \cref{fig:dependencies} for the existence
of a layout. On the algorithmic side we first solve a single
transition, then prove that the schedules need only polynomially
many states. The \hyperref[alg:overview]{six steps on
page~\pageref*{alg:overview}} give the order of execution.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  result/.style={draw=neutraldraw,fill=neutral!55,rounded corners=2pt,
     font=\small,align=center,text width=4.55cm,inner sep=4pt,minimum height=1.62cm},
  geom/.style={result,fill=horfill,draw=hordraw},
  algo/.style={result,fill=verfill,draw=verdraw},
  impl/.style={-{Stealth[length=5pt]},semithick,neutraldraw}]
\node[geom] (arms) at (0,0)
 {Corridors and sweeps\\Lemmas~\ref{lem:corridor}--\ref{lem:grouping}\\
  {\footnotesize\itshape one order at both ends}};
\node[algo] (fill) at (5.4,0)
 {Joining and filling\\Lemmas~\ref{lem:join}--\ref{lem:cycles}\\
  {\footnotesize\itshape what to store about a gap}};
\node[algo] (offer) at (10.8,0)
 {Grouping and schedules\\Sections~\ref{sec:compress}--\ref{sec:dp}\\
  {\footnotesize\itshape few choices per step, few gaps}};
\node[geom] (exist) at (0,-2.5)
 {Structured packing\\Theorem~\ref{thm:geometry}\\
  {\footnotesize\itshape $\OPTlay\ge(1-4\rho)\OPT$}};
\node[algo] (strips) at (5.4,-2.5)
 {Strips and bins\\Theorem~\ref{thm:strip}\\
  {\footnotesize\itshape at least $(1-\delta)$ of the optimum}};
\node[algo] (grid) at (10.8,-2.5)
 {Rounding prefixes\\Lemmas~\ref{lem:mark-threshold} and~\ref{lem:grid}\\
  {\footnotesize\itshape polynomially many depths}};
\node[result,fill=white,draw=black,line width=1.02pt] (goal) at (0,-5)
 {\textbf{Geometric knapsack}\\Theorem~\ref{thm:main}\\
  {\footnotesize\itshape profit at least $\OPT/(1+\eps)$}};
\node[algo] (layout) at (5.4,-5)
 {Finding a layout\\Theorem~\ref{lem:layout}\\
  {\footnotesize\itshape profit $\ge(1-8\rho)\OPTlay-\xi\OPT$}};
\draw[impl] (arms)--(exist);
\draw[impl] (exist)--(goal);
\draw[impl] (fill)--(strips);
\draw[impl] (offer.south west)--(strips.north east);
\draw[impl] (grid)--(offer);
\draw[impl] (grid)--(strips);
\draw[impl] (strips)--(layout);
\draw[impl] (grid) |- (layout);
\draw[impl] (layout)--(goal);
\end{tikzpicture}
\caption{Proof of \cref{thm:main}. Arrows point from tools to results
that use them. The prefix grid serves both to locate strips and to
fill them. The optimum in \cref{thm:strip} is that of the
strip-and-bin instance, including any temporary rewards for frames.}
\label{fig:dependencies}
\end{figure}

\FloatBarrier

\section{Structural theorem}\label{sec:three}

\begin{theorem}[Structure]\label{thm:geometry}
For each $0<\rho\le 1/20$ there is a computable $K=K(\rho)$ such
that every packing of profit $P$ admits a layout of profit at least
$(1-4\rho)P$ with parameter $\rho$ and at most $K$ objects. Every
retained item keeps its orientation. In particular,
$\OPTlay\ge (1-4\rho)\OPT$.
\end{theorem}

A generic horizontal line cuts at most $1/\lambda$ horizontal bars of width
at least $\lambda$ in a unit square. A vertical line could cut them all.
The corridors of \cref{sec:fixed} allow us to change the direction of
the cuts as the bars change direction.

Two obstacles remain before an arm of a corridor can serve as a
strip. First, its two corners may prescribe opposite orders for the
same rows. We resolve this conflict by moving bands of rows together
(\cref{sec:corners}). Second, several bars may occupy the same row.
We group them into frames, each of which will appear just once in the
list. \Cref{lem:finish-words} explains how to record an entry that
spans several steps of a staircase. \Cref{sec:structure} combines
these steps and accounts for tiny items and cut bars. The algorithm of
\cref{sec:scheme,sec:fill} uses only the statement of \cref{thm:geometry}
and the properties of the resulting layout that are summarized in
\cref{rem:interface} at the end of this section.

\subsection{Corridors with protected rectangles}\label{sec:fixed}

A \emph{corridor} is a path or cycle of rectangular arms, possibly
a single arm. Consecutive arms are perpendicular and share an end
corner spanning both thicknesses. An internal arm has its corners
at opposite ends with a positive length between them. Nonconsecutive
arms have disjoint interiors. The width is the maximum arm thickness.

The only ambiguity in assigning space to the arms occurs at their
corners. Consider a bottom left corner $[0,a]\times[0,b]$.
Horizontal bars enter from the right and vertical bars from above.
At height $y$ let $f(y)$ be the rightmost edge of a vertical bar
crossing that level, or zero if there is none. Ignore bar boundaries.
As $y$ increases, vertical bars enter the cross section and none
leaves, so $f$ is nondecreasing. Each horizontal bar at this level
starts at or to the right of $f(y)$, since it reaches the right edge.
Complete the graph $x=f(y)$ by horizontal segments at jumps and
along the bottom and top. The resulting staircase from $(0,0)$
to $(a,b)$ separates the two families. A single bar may span many steps.

The grid construction goes back to Adamaszek and Wiese~\cite{AW13,AW15}.
We need a version of the corridor decomposition that avoids prescribed
rectangles. See G\'alvez et al.~\cite[Lemma~27 and Appendix~B]{GGIHKW21}
for untouchable items and Huber et al.~\cite[Lemma~13 and Appendix~A]{HJP26}
for obstacles. Both the latter proof and ours match subdivisions at a
corner by marking a staircase. 

\begin{lemma}[Protected corridors]\label{lem:corridor}
Fix an integer $s\ge0$, $\eta>0$ and $0<\omega<\lambda$.
In a packing in the unit square protect $s$ rectangles. Suppose each
other rectangle, called a \emph{bar}, has length at least $\lambda$
along a specified axis. The bars admit the following partition.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=0pt,topsep=2pt]
\item Discarded bars have at most an $\eta$-fraction of the unprotected profit.
\item The number of exceptional bars is bounded.
\item Each remaining bar stays in its original position in a unique
parallel arm of a corridor of width at most $\omega$.
\end{enumerate}
Corridors lie in the square, are interior-disjoint and avoid protected
interiors. Each arm contains a surviving parallel rectangle.
Bounds on the arm and exception counts depend only on $s,\eta,\omega,\lambda$.
\end{lemma}

\Cref{clm:track-cost} bounds the number of
transverse tests. Each test makes at most $1/\lambda$ bars exceptional.
Even one exception can carry most of the profit, so in \cref{sec:structure}
we repeat the construction, protecting earlier exceptions.

\subsection{Sweeps and reassembly}\label{sec:corners}

We use the bend terminology of G\'alvez et al.~\cite[Figure~6]{GGIHKW21}.
Consider three consecutive arms. At a U-bend the two ends
of the middle arm read its levels in the same order. At a Z-bend
they read them in opposite orders (\cref{fig:bends}). Only the
second case forces a choice. We shall divide the middle arm of each
Z-bend into boundedly many bands. On each band at least one end
will charge a constant margin, leaving the other free to prescribe
the order.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=0.5]
  \fill[neutral] (0,0) -- (8,0) -- (8,4) -- (6.8,4) -- (6.8,1.2) -- (1.2,1.2) -- (1.2,4) -- (0,4) -- cycle;
  \draw[neutraldraw,thick] (0,0) -- (8,0) -- (8,4) -- (6.8,4) -- (6.8,1.2) -- (1.2,1.2) -- (1.2,4) -- (0,4) -- cycle;
  \draw[-{Stealth[length=5pt]},hordraw,very thick] (1.9,0.12) -- (1.9,1.08);
  \draw[-{Stealth[length=5pt]},hordraw,very thick] (6.1,0.12) -- (6.1,1.08);
  \node[above] at (4,4.2) {\small U-bend: same order at both ends};
  \begin{scope}[shift={(12,0)}]
    \fill[neutral] (0,0) -- (6.8,0) -- (6.8,-2.8) -- (8,-2.8) -- (8,1.2) -- (1.2,1.2) -- (1.2,4) -- (0,4) -- cycle;
    \draw[neutraldraw,thick] (0,0) -- (6.8,0) -- (6.8,-2.8) -- (8,-2.8) -- (8,1.2) -- (1.2,1.2) -- (1.2,4) -- (0,4) -- cycle;
    \draw[-{Stealth[length=5pt]},hordraw,very thick] (1.9,0.12) -- (1.9,1.08);
    \draw[-{Stealth[length=5pt]},hordraw,very thick] (6.1,1.08) -- (6.1,0.12);
    \node[above] at (4,4.2) {\small Z-bend: opposite orders};
  \end{scope}
\end{tikzpicture}
\caption{Three consecutive arms of a corridor. The arrows show the natural
order at each end of the horizontal arm, starting on the side
containing the outer vertex of the corner.}
\label{fig:bends}
\end{figure}

Consider the row in \cref{fig:sweep}. If the two boundaries retreat by
$\delta_0$ and $\delta_1$, the row gains $\delta_0+\delta_1$ in length.
On a band where this holds uniformly we can afford to straighten
a boundary whose variation is at most the gain. The difficulty is
to coordinate the moves along a whole path of arms.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=0.55]
  \fill[verfill] (0,0) rectangle (2.4,6);
  \fill[verfill] (9.6,-4) rectangle (12,2);
  \fill[horfill] (0,0) -- (0,0.5) -- (0.9,0.5) -- (0.9,1.2) -- (1.7,1.2) -- (1.7,2)
        -- (12,2) -- (12,1.4) -- (11.2,1.4) -- (11.2,0.7) -- (10.4,0.7) -- (10.4,0) -- cycle;
  \draw[neutraldraw,thick] (0,0) -- (9.6,0) -- (9.6,-4) -- (12,-4) -- (12,2) -- (2.4,2) -- (2.4,6) -- (0,6) -- cycle;
  \draw[verdraw,thick] (0,0.5) -- (0.9,0.5) -- (0.9,1.2) -- (1.7,1.2) -- (1.7,2);
  \draw[verdraw,thick] (12,1.4) -- (11.2,1.4) -- (11.2,0.7) -- (10.4,0.7) -- (10.4,0);
  \draw[densely dashed,neutraldraw] (2.4,0) -- (2.4,2);
  \draw[densely dashed,neutraldraw] (9.6,0) -- (9.6,2);
  \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]},hordraw] (0.9,0.95) -- (11.2,0.95);
  \node[fill=horfill,inner sep=1.5pt] at (6,0.95) {\small $L-X_0-(T_1-X_1)$};
  \draw[-{Stealth[length=4pt]},verdraw] (0.1,4.6) -- (2.3,4.6);
  \node[above] at (1.2,4.6) {\small $X_0$};
  \draw[-{Stealth[length=4pt]},verdraw] (9.7,-2.8) -- (11.9,-2.8);
  \node[below] at (10.8,-2.8) {\small $X_1$};
  \draw[-{Stealth[length=4pt]},hordraw] (5,-1.6) -- (5,-0.2);
  \node[left] at (5,-0.9) {\small $Y$};
  \node[anchor=west,align=left] at (13.2,3.4)
     {\small middle arm of a Z-bend, of span $L$\\[2pt]
      \small left margin $X_0$\\
      \small right margin $T_1-X_1$};
  \node[anchor=west,align=left] at (13.2,-1.2)
     {\small after the moves $X_0\leftarrow X_0-\delta_0$\\
      \small and $X_1\leftarrow X_1+\delta_1$ the middle\\
      \small arm gains $\delta_0+\delta_1$};
\end{tikzpicture}
\caption{The two vertical arms of a Z-bend are read from left to
right. At the indicated level of the horizontal arm of span $L$, the left
margin is the progress $X_0$ and the right margin is the unread thickness
$T_1-X_1$ of the right arm.}
\label{fig:sweep}
\end{figure}

We first treat a path of Z-bends (\cref{lem:sweep}), then join
the paths at U-bends (\cref{lem:reassembly}). \Cref{tab:sweep-terms}
collects the terminology for both steps.

\begin{table}[!htb]
\centering\small
\caption{Vocabulary of \cref{sec:corners}.}
\label{tab:sweep-terms}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lp{.77\linewidth}@{}}
\toprule
Term & Meaning\\
\midrule
Level & A transverse coordinate of an arm. An item occupies an interval of levels.\\
Slice & The part of an item at one level. The profit of an item is spread uniformly over its slices.\\
Advance & A step of a corner staircase through an interval of levels of one arm.\\
Natural order & The order of the advances at a corner, read from the common outer vertex.\\
Sweep & One sequence of advances on a path of Z-bends that induces the reading at every corner, alternately forwards and backwards.\\
Time & A point of the sweep, possibly inside an advance.\\
Progress & The thickness of an arm already read by the sweep.\\
Margin & The length that a neighbor takes from a level. This is the neighbor's progress on a forward edge and its unread thickness on a reversed edge.\\
Displacement & The change $\Delta$ in the progress of an arm caused by our edits. Deletions decrease it and blanks increase it.\\
Blank & Inserted empty thickness, of zero profit.\\
Cut & A level at which slices may be deleted or translated differently.\\
Band & The levels of an arm between consecutive cuts. Its surviving slices are translated together.\\
Mark, part & A mark is a recorded point of a corner path, and a part is the portion between consecutive marks. A part is \emph{active} if both arms advance in it and \emph{pure} otherwise.\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Reading a path of Z-bends}\label{sec:sweep-reading}

Reflect each corner as needed and use the staircase of
\cref{sec:fixed}. Read from the common outer vertex, it interleaves
\emph{advances} through the full thicknesses of
the two arms. We call this the \emph{natural order} at the corner.
The margin paid by one arm at an interior level of an advance is the
thickness of the other arm already read. The two margins leave a
longitudinal interval that may contain several items side by side.
We ignore the finitely many endpoints of advances.

For example, regard the two strips of \cref{fig:corner} as a
two-arm corridor. Starting at the common vertex, the staircase
reads the thicknesses
\[
  \underbrace{1}_{h_1},\quad\underbrace{1}_{v_1},\quad
  \underbrace{2}_{h_2},\quad\underbrace{2}_{v_2},\quad
  \underbrace{1}_{h_3},
\]
followed by one unit of unused vertical-strip depth. When the
staircase reaches $v_2$ the horizontal arm has advanced by three.
For two arms this single reading is already a sweep.

For now treat an item as a family of slices, spreading its profit
uniformly over its transverse interval. Sum these measures on each arm
to obtain its \emph{profit measure}. Empty levels are retained with
measure zero. Subdividing advances for bookkeeping costs nothing.
We record as \emph{cuts} the boundaries at which slices can be deleted
or translated differently, and later the boundaries between strips.
\Cref{sec:structure} accounts separately for items crossing such cuts.

Take a path whose internal arms are centers of Z-bends. Read its
successive corner paths alternately forwards and backwards, starting
forwards. Both readings of each internal arm now agree. One finite
sequence of advances, a \emph{sweep}, induces these readings. To see
this, attach one arm at a time. Subdivide the common arm at the union
of the two sets of endpoints and insert the advances of the new arm
in the prescribed gaps. We need no bound on the number of advances.
Parametrize each advance by the thickness traversed. A \emph{time}
is a point of this sweep, possibly inside an advance. Cutting a
\emph{time interval} at such a point simply splits that advance.

Write the thickness already read on an arm as its \emph{progress}.
On a forward edge the margin is the neighbor's progress. On a
reversed edge it is the neighbor's total thickness less its progress.
In \cref{fig:sweep} the available length is therefore
\[
      L-X_0-(T_1-X_1)=(L-T_1)-(X_0-X_1).
\]
If there are an odd number of arms, append a dummy arm of thickness
zero on the right. Write the path as
\[
             X_0,\ Y_r,\ X_1,\ Y_{r-1},\ \ldots,\ X_r,\ Y_0 ,
\]
using each letter also for its progress. The $X$ arms are numbered
from the left and the $Y$ arms from the right. For $1\le i\le r$,
$Y_{r-i+1}$ reads $X_{i-1}$ forwards and $X_i$ backwards.
Interchanging $X$ and $Y$ gives the same rule. Up to additive
constants, the margin sums on $Y_{r-i+1}$ and $X_{r-i+1}$ are,
respectively,
\begin{equation}\label{eq:differences}
                  X_{i-1}-X_i \qquad\text{and}\qquad Y_{i-1}-Y_i .
\end{equation}
The end arms $X_0,Y_0$ read $Y_r,X_r$, respectively. A dummy $Y_0$
never advances and imposes no test. In this case $X_r$ is the last
real arm and its only real edge is reversed.

On a time interval use progress from the start of the interval and
totals within it. Add as fixed offsets the preceding thicknesses on
forward edges and the subsequent thicknesses on reversed edges.
Reversing the entire interval exchanges forward and reversed edges
and complements each local progress, preserving the physical margins.

\subsubsection{Two operations on a sweep}\label{sec:sweep-ops}

A displacement frees space and a separation uses it. For a whole
band to move together, we need a uniform bound on the change
at each end. A bound on the sum at each individual level would
allow different levels to require different translations.

\paragraph{Displacement.}
Add a displacement $\Delta$ to an arm's progress. An initial positive
displacement is an inserted blank. Deleting transverse thickness $b$
decreases $\Delta$ by $b$ at unit rate in the old progress, so the
new progress is constant during the deletion. A negative displacement
at the end is made up by a final blank. Thus we can keep the total
thickness of each arm fixed. The surviving levels of any arm keep
their order, also when the sweep is read backwards.

\paragraph{Separation.}
Let $Y$ be an arm and $X$ one of its neighbors. Suppose that throughout a time
interval the changes in the two margins of $Y$ have separate upper
bounds summing to at most $-\beta$, and that $X$ advances by at most
$\beta$ there. On the edge $\{X,Y\}$ put all advances of $X$ in this
interval before those of $Y$ in the natural order, hence after them
in the sweep if the edge is reversed. This increases the margin of
$Y$ towards $X$ by at most $\beta$ more, so the two bounds for $Y$
now sum to at most zero. It can only decrease the margin of $X$
towards $Y$. Both margins at this corner are now constant on their
respective runs. Mark the junction of the two runs. Process the two
sides of the edge independently, keeping the total advance of each
run and the order of the two runs fixed. These two conditions
preserve both margins on the separated edge.

\paragraph{Translating a whole band.}
Refine at the endpoints of deletions, inserted blanks and intervals
used for separation. Between successive cuts, surviving levels on
an arm move by a common transverse translation. We shall bound the
increases of their left and right margins, including any separation,
uniformly by $\mlef,\mrig$ with $\mlef+\mrig\le0$. A longitudinal translation by $z$ adds $z$ to the left clearance
and subtracts $z$ from the right. Hence every
$z\in[\mlef,-\mrig]$ works for the whole band. Use zero if available.
This keeps items on the same level disjoint. Different bands of one
arm have disjoint open transverse intervals. At a corner the edited
interleaving separates the two arms as in \cref{lem:realize}.
Thus every surviving slice stays inside its arm and the construction
uses no space outside the original corridor.

A part of a corner path between successive marks is \emph{active}
if both arms advance there, and \emph{pure} otherwise.
\Cref{fig:active-bands} illustrates the desired separation.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.87cm,y=0.70cm,font=\small]
  \node[anchor=east] at (-.3,1.7) {left corner};
  \node[anchor=east] at (-.3,.3) {right corner};
  \foreach \y in {0,1.4}{
    \filldraw[fill=neutral,draw=neutraldraw] (0,\y) rectangle (11,{\y+.60});
  }
  \foreach \a/\b in {0/3,7/11}{
    \filldraw[fill=horfill,draw=hordraw] (\a,1.4) rectangle (\b,2);
    \node[] at ({(\a+\b)/2},1.7) {active};
  }
  \filldraw[fill=verfill,draw=verdraw] (4,0) rectangle (7,.6);
  \node[] at (5.5,.3) {active};
  \foreach \x in {3,4,7}{
     \draw[dashed,neutraldraw] (\x,-.15)--(\x,2.15);
  }
  \node at (2,.3) {pure};
  \node at (9,.3) {pure};
  \node at (5.5,1.7) {pure};
  \draw[-{Stealth[length=4pt]},hordraw] (0,2.45)--(11,2.45)
       node[midway,above] {left corner order};
  \draw[-{Stealth[length=4pt]},verdraw] (11,-.45)--(0,-.45)
       node[midway,below] {right corner order};
\end{tikzpicture}
\caption{Both rows show the same transverse coordinate on the middle arm of
a Z-bend. After separation, the active intervals at its two ends have
disjoint interiors. Cutting at the dashed lines gives four strips.
The first and last follow the left order, the third follows the right
order, and the second may use either.}
\label{fig:active-bands}
\end{figure}

\Needspace{14\baselineskip}
\subsubsection{Separating the active parts}\label{sec:sweep-proof}

\begin{lemma}[Alternating bends]\label{lem:sweep}
Fix the number of arms and $\eta>0$. Given a sweep on a path
whose internal arms are centers of Z-bends, with all slices fitting
between their margins, we can delete transverse intervals carrying
at most an $\eta$-fraction of the profit measure, translate the
surviving bands and mark the corner paths as follows. Every arm keeps
its total thickness, replacing deleted thickness by blanks. The surviving
levels on each arm retain their order and fit between the new margins.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt,topsep=3pt]
\item On each internal arm, the transverse projections of the active
parts at one end and those at the other end have disjoint interiors
in physical coordinates.
\item A real terminal undergoes no longitudinal translation. In the
natural order of its incident corner each surviving level moves weakly
towards the beginning and its margin there does not increase.
\end{enumerate}
The numbers of marks, cuts and translated bands are bounded in terms
of the number of arms and $\eta$.
\end{lemma}

Property~(a) is the goal. At every level of an internal arm, at most
one of the two corners still interleaves the two arms, so this corner
alone can dictate the order there (\cref{fig:active-bands}).
Property~(b) is used in the recursion and again in
\cref{sec:reassemble}, where consecutive paths share a terminal arm.

\begin{proof}
\claimsfor{lem:sweep}
The proof is a recursion on the number of arms. Its engine is the
change of sign in~\eqref{eq:differences}. A deletion on $X_{i-1}$
lengthens every later level of the arm between $X_{i-1}$ and $X_i$.
A smaller deletion on $X_i$ takes back only part of this gain. A
deletion at a terminal can therefore be passed from arm to arm,
leaving a net gain on each arm in between. Where this gain covers
the advance of the next arm, we put that arm first in the natural
order at the corner, hence last in sweep order on a reversed edge.
The common corner then has only pure parts, and the path splits into
two shorter paths.

We first illustrate the mechanism on five arms.
Consider $X_0,Y_2,X_1,Y_1,X_2$ in this order. The changes in
the sums of the margins on $Y_2$ and $Y_1$ depend, respectively,
on the changes in $X_0-X_1$ and $X_1-X_2$. Thus a saving at
$X_0$ helps $Y_2$ directly. How can it also help $Y_1$?

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \dx/\dy/\panel/\ttl in {
    0/2.29/1/{(a) The four corner readings},
    7.45/2.29/2/{(b) Delete two units on $X_0$},
    0/0/3/{(c) Delete one unit on $X_1$},
    7.45/0/4/{(d) Separate $Y_2$ from $X_1$}}{
    \begin{scope}[shift={(\dx,\dy)}]
      \node at (3,.71) {\ttl};
      \foreach \i in {0,1,2,3}{
        \ifnum\panel=4
          \ifnum\i=1
            \draw[verdraw,densely dashed,thick] (2.25,-.33)--(2.25,.33);
          \else
            \draw[neutraldraw,thick] (1.5*\i,0)--(1.5*\i+1.5,0);
          \fi
        \else
          \draw[neutraldraw,thick] (1.5*\i,0)--(1.5*\i+1.5,0);
        \fi
      }
      \foreach \i/\j in {0/0,2/1,4/2}{
        \node[draw=verdraw,fill=verfill,minimum width=.83cm,minimum height=.56cm,inner sep=1pt] at (1.5*\i,0) {$X_{\j}$};
      }
      \foreach \i/\j in {1/2,3/1}{
        \node[draw=hordraw,fill=horfill,minimum width=.83cm,minimum height=.56cm,inner sep=1pt] at (1.5*\i,0) {$Y_{\j}$};
      }
      \ifnum\panel=1
        \foreach \i/\txt in {0/forward,1/reverse,2/forward,3/reverse}
          \node[font=\footnotesize] at (1.5*\i+.75,-.58) {\txt};
      \fi
      \ifnum\panel=2
        \node[] at (0,-.58) {$-2$};
        \node[] at (1.5,-.58) {$+2$};
        \foreach \i in {2,3,4} \node[] at (1.5*\i,-.58) {$0$};
      \fi
      \ifnum\panel=3
        \node[] at (0,-.58) {$-2$};
        \node[] at (3,-.58) {$-1$};
        \node[] at (6,-.58) {$0$};
        \foreach \i in {1,3} \node[] at (1.5*\i,-.58) {$+1$};
      \fi
      \ifnum\panel=4
        \node[font=\footnotesize] at (.75,-.58) {first subpath};
        \node[font=\footnotesize] at (4.5,-.58) {second subpath};
      \fi
    \end{scope}
  }
\end{tikzpicture}
\caption{Passing a saving along five arms. The numbers below
the $X$'s give changes in progress. The resulting gains on $Y_2$ and
$Y_1$ in (c) are $2-1$ and $1-0$, respectively. The dashed cut in (d)
splits the first interval. In the second interval the cut is between
$Y_1$ and $X_2$.}
\label{fig:five-arm-savings}
\end{figure}

Start the sweep with an advance of $40$ on $X_0$.
Next let $X_1$ advance by $40$, with $Y$ advances interleaved.
This first interval ends as soon as $X_1$ reaches $40$. In the
second interval let $X_2$ advance by $1$, again with $Y$ advances
interleaved. These are all the $X$ advances.
Delete two units on $X_0$ and the first unit on $X_1$, postponing
all compensating blanks to the end. Assume for this example that
the profit density is constant along each of these two arms, so
pieces of equal thickness have equal cost. By \cref{fig:five-arm-savings}(c), after
both deletions the available lengths on $Y_2$ and $Y_1$ increase by
$2-1=1$ and $1-0=1$, respectively.

In the first interval $Y_2$ gains at least one unit even while we
are deleting from $X_1$. Divide this interval at unit advances of
$X_1$. Within each part put $X_1$ last in sweep order on its edge
with $Y_2$. For instance, if $Y_2$ advances halfway through a
surviving unit of $X_1$, its margin on this reversed edge increases
by another $1/2$, well within the saving. This separates the two
subpaths of \cref{fig:five-arm-savings}(d). In the second interval the
unit saved on $Y_1$ suffices to separate it from $X_2$ in the same
way. In both cases the other endpoint of the separated edge can
only benefit.

We recurse on the two subpaths in panel~(d).
\Cref{clm:sweep-rec,clm:sweep-sep} choose the targets (here $40$)
and propagate a saving until a target is missed. What if all targets
are reached, again and again? \Cref{clm:sweep-prefix} handles
arbitrarily many such repetitions in one call. The last three claims
check the terminal positions, the number of cuts and the loss.
\Cref{fig:sweep-recursion} shows the two branches of the recursion.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  box/.style={draw=neutraldraw,fill=neutral,rounded corners=2pt,align=center,inner sep=4pt},
  leaf/.style={box,fill=horfill,draw=hordraw},
  rec/.style={box,fill=verfill,draw=verdraw},
  arr/.style={-{Stealth[length=5pt]},semithick,neutraldraw}]
\node[box,text width=6.4cm] (call) at (0,0)
  {Divide the sweep interval\\on a subpath into phases};
\node[box,text width=5.6cm] (pre) at (-4.1,-2.05)
  {The prefix through an erased phase $\Phi$, if there are more than $k_\eta$ complete phases};
\node[box,text width=5.6cm] (ret) at (4.1,-2.05)
  {At most $k_\eta+1$ retained phases, each divided into boundedly many parts};
\node[rec,text width=5.6cm] (one) at (-4.1,-4.35)
  {One call on the arms\\with index $j\ge1$};
\node[leaf,text width=2.4cm] (pure) at (2.4,-4.35)
  {A part that is pure on every edge};
\node[rec,text width=3.0cm] (two) at (5.55,-4.35)
  {Two calls on shorter paths after a separation};
\draw[arr] (call.south) -- ++(0,-.38) -| (pre.north);
\draw[arr] (call.south) -- ++(0,-.38) -| (ret.north);
\node[font=\footnotesize,fill=white,inner sep=1.5pt] at (0,-1.02) {\cref{clm:sweep-rec}};
\draw[arr] (pre)--(one) node[midway,right=3pt,font=\footnotesize] {\cref{clm:sweep-prefix}};
\draw[arr] (ret.south) -- ++(0,-.38) -| (pure.north);
\draw[arr] (ret.south) -- ++(0,-.38) -| (two.north);
\node[font=\footnotesize,fill=white,inner sep=1.5pt] at (4.1,-2.98) {\cref{clm:sweep-sep}};
\end{tikzpicture}
\caption{One call of the recursion in the proof of \cref{lem:sweep}.
Every recursive call has fewer real arms than its parent, so the
recursion has depth at most the number of real arms.}
\label{fig:sweep-recursion}
\end{figure}

Let $d$ be the initial number of real arms. Fix an integer
$k_\eta\ge\max\{2,2d/\eta\}$ for the entire recursion. A call
takes one time interval on a subpath. Measure progress from its
start, keeping the offsets from outside the interval fixed. Every
call preserves the total advance of each of its arms, including
blanks. Drop any old dummy, reverse the sweep if necessary to
make the first edge forward and append a fresh dummy if needed.
With at most two real arms, mark the endpoints of the corner
path, if any, and return.

We argue inductively on the number of real arms. A child inherits
the surviving slices at their current locations, their profit
measures and the fixed margins contributed from outside its
interval. All offsets remain fixed because the child preserves the
advance of each arm on that interval. An inherited blank is an
ordinary interval of levels with zero profit.

A separation splits the path into two shorter subpaths. Throughout the part
being split, the margin on either side of the separated edge is
constant. Keeping the two totals and the run order fixes both
margins. By~(b) a child makes no longitudinal translation
at its new terminal and does not increase its remaining margin.
Thus a band that fits when the edge is separated will still fit
after the two recursive calls.

\paragraph{When to end a phase.}
Partition the sweep of the call into \emph{phases} before editing it. At the start of a phase let
$\xterm,\yterm$ be the progress so far of $X_0,Y_0$, respectively.
Wait for $X_1$ to advance by $\xterm$, then for $X_2$ to advance by
$\xterm$ from that instant, and so on through $X_r$. The \emph{$X$
condition} holds once the last target is met. An advance made
before an arm's turn does not count. In parallel test the \emph{$Y$
condition} with $Y_1,\ldots,Y_r$ and target $\yterm$. A zero target
is met immediately on every arm.

End a \emph{complete} phase at the first advance boundary strictly
after its start at which both conditions hold. Use the boundaries
of the given finite sequence, even for tests met in mid-advance.
If no such boundary exists, the rest of the sweep forms one
\emph{incomplete} phase. The \emph{proper part} of a phase omits
the last advance if the phase is complete, and comprises the
whole phase otherwise. At least one condition fails at the end
of every nonempty proper part. Hence one side can always supply
the saving on that part. The omitted advance alone needs no separation.

In \cref{fig:five-arm-savings} the first advance of $40$ on $X_0$
is a complete phase since the initial targets are zero. In the
remaining phase $X_1$ reaches its new target of $40$ but $X_2$
falls short. This accounts for the two successive splits.

\begin{auxclaim}[Recursion]\label{clm:sweep-rec}
A call reduces to at most $k_\eta+1$ retained phases and possibly
one prefix ending in an erased complete phase $\Phi$. We can make
terminal deletions that yield the following displacements
throughout each retained phase before recursion. With that phase's
targets we have
\[
       \Delta_{X_0}\le-\xterm/k_\eta,\qquad
       \Delta_{Y_0}\le-\yterm/k_\eta .
\]
\end{auxclaim}
\begin{claimproof}
If there are more than $k_\eta$ complete phases, choose a phase
$\Phi$ of least profit measure among the last $k_\eta$ complete
ones. Erase its contents on every arm. Treat the entire prefix
through $\Phi$ as one interval. Retain each subsequent phase as
a separate interval. If no phase was erased, retain all phases.
At most $k_\eta-1$ complete phases follow $\Phi$ if we erased a
phase. Otherwise at most $k_\eta$ were complete. In either case
at most one further phase is incomplete.

In each interval delete at least a $1/k_\eta$ fraction of the
original advance of $X_0$, and likewise for $Y_0$. If the deletions
in $\Phi$ do not already suffice on an arm, divide its original
advance into $k_\eta$ consecutive pieces of equal thickness and
delete a cheapest piece, valuing erased portions at zero.
Put all compensating blanks on these two arms after the last
phase of the call. By the start of a retained phase the earlier intervals
account for exactly $\xterm$ and $\yterm$ of the original advances
on these arms. Further deletions can only decrease the displacements.
\end{claimproof}

We first describe the edits within the retained phases. They use
only the two bounds above and the fact that each $X_j,Y_j$ with
$j\ge1$ starts the phase at its original progress.

\begin{auxclaim}[Separation]\label{clm:sweep-sep}
Each retained phase can be divided into boundedly many parts.
Each part is pure on every edge or admits a separation into two
shorter paths. The surviving bands fit after translation, and all
arms indexed by $j\ge1$ finish the phase at their original progress.
\end{auxclaim}
\begin{claimproof}
If the proper part is empty, only one pure advance remains.
Otherwise suppose first that the $X$ condition fails. Then $\xterm>0$. Split the proper
part into the successive intervals spent waiting for $X_1,X_2,\ldots$,
cutting an advance exactly when a target is reached. There are at
most $r$ such intervals. During interval $i$, arm $X_i$ advances by
at most $\xterm$, and each $X_j$ with $j<i$ advanced by exactly
$\xterm$ in its own interval $j$.

Put $\unit=\xterm/(k_\eta r)$. The terminal $X_0$ supplies at least
$r\unit$. In interval $i$ we spend one unit to separate the edge
at $Y_{r-i+1}$ and pass the remaining $(r-i)\unit$ to the next
interval through $X_i$. In each finished interval $j$ delete thickness $(r-j)\unit$
on $X_j$. Choose a cheapest of $k_\eta$ disjoint pieces of this
thickness in that interval. There is room for them since
$k_\eta(r-j)\unit\le\xterm$. Keep the resulting displacement until the
end of the proper part. Make no deletion in an unfinished interval.
For \cref{fig:five-arm-savings}, taking $\eta=1/2$ and
$k_\eta=20$ gives $\unit=40/(20\cdot2)=1$. The two deletions
there have exactly the prescribed thicknesses.

Indeed, in interval $i$ the margins of $Y_{r-i+1}$ change by
\[
 \underbrace{\Delta_{X_{i-1}}}_{\text{forward edge}}
       \le -(r-i+1)\unit,\qquad
 \underbrace{-\Delta_{X_i}}_{\text{reversed edge}}
       \le (r-i)\unit .
\]
The first bound comes from the terminal saving if $i=1$, and
otherwise from the deletion completed in interval $i-1$. The second
holds even partway through the deletion on $X_i$. These are separate
uniform bounds on the two margins.

Subdivide interval $i$ whenever the original progress of $X_i$ has
grown by another $\unit$. This gives at most $k_\eta r+1$ parts.
Refine at the endpoints of all deletions. The actual advance of $X_i$
in each part is at most $\unit$, since we have inserted no blanks here.
On the edge between $Y_{r-i+1}$ and $X_i$ put all advances of $X_i$
last in sweep order, hence first in natural order. This increases
the second bound by at most $\unit$. The combined increase is at
most $-(r-i+1)\unit+(r-i)\unit+\unit=0$, as required for separation.

We check the other arms before recursing.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=3pt]
\item In a difference $X_{j-1}-X_j$ with $j<i$ both relevant
deletions have already taken effect. The two bounds are
$-(r-j+1)\unit$ and $(r-j)\unit$. For $j>i$ we have
$\Delta_{X_{j-1}}\le0$ and $\Delta_{X_j}=0$, since the
deletion on $X_j$ cannot precede its own waiting interval.
\item In a difference $Y_{j-1}-Y_j$ neither margin increases.
Indeed $\Delta_{Y_0}\le0$, every $Y_j$ with $j\ge1$ is unshifted,
and the separation only helps $X_i$.
\item The end readings of $Y_r$ and $X_r$ do not increase. In
particular $X_r$ has displacement zero, even if we reach interval $r$.
\end{itemize}
Thus the band translations described above work on every part.
Restrict the edited sweep to each side of the separated edge and
recurse there. For this restriction use the order on that side
before separating the common edge, since only the interleaving
across that edge changed. Read both child sweeps in the parent's
direction and concatenate them in the sweep order of the two pure
runs on the separated edge. This gives a single sweep of the part,
since no other edge joins the two paths.

If the $Y$ condition fails instead,
start at the other end of the path and exchange $X$ and $Y$.
This case requires a real $Y_0$, since otherwise $\yterm=0$.
Both end edges are then forward, so the same sweep works with
the roles exchanged.

At the end of any nonempty proper part restore the displacements of the
arms indexed by $j\ge1$ by separate blank runs. No surviving slice
advances during these runs. The omitted last advance of a complete
phase is pure. On it the internal displacements are zero and those
of $X_0,Y_0$ are nonpositive, so no margin increases. This also
verifies the initial displacements required for the next phase.
\end{claimproof}

\begin{auxclaim}[Prefix operation]\label{clm:sweep-prefix}
If a complete phase $\Phi$ is erased, the entire prefix through
$\Phi$ needs only one recursive call, on the arms indexed by $j\ge1$.
These arms recover their original progress at the end of the prefix.
\end{auxclaim}
\begin{claimproof}
Let $\xterm,\yterm$ be the progress of $X_0,Y_0$ just before
$\Phi$, and let $a_j,b_j$ be the advances of $X_j,Y_j$ in
$\Phi$, for $1\le j\le r$. Completeness gives
\[
                     a_j\ge\xterm,\qquad b_j\ge\yterm .
\]
Thus we can shift all the $X_j$ with $j\ge1$ by the same amount
$\xterm$ and the corresponding $Y_j$ by $\yterm$. The common shift cancels in each difference of two shifted
coordinates (\cref{fig:prefix-shift}). This lets us read
$X_0,Y_0$ first and leave just one shorter path for the entire
prefix. Replace the sweep through $\Phi$ as follows.
\begin{enumerate}[leftmargin=2em,itemsep=2pt,topsep=3pt]
\item Read the surviving prefix of $X_0$ in order, then that
of $Y_0$. Their neighbors have yet to advance, so both pay zero
local margin.
\item Insert a blank of thickness $\xterm$ on each $X_j$ and
$\yterm$ on each $Y_j$, $j\ge1$, one arm at a time.
\item Replay the advances preceding $\Phi$ on the arms with
$j\ge1$, preserving their original interleaving.
\item Insert a separate final blank of $a_j-\xterm$ on each
$X_j$ and $b_j-\yterm$ on each $Y_j$, $j\ge1$.
\end{enumerate}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=.71cm,font=\small]
\foreach \dy/\j/\p/\a/\q/\blanklen in {2.85/1/3/4/1/2,0/2/5/3/2/1}{
 \begin{scope}[shift={(0,\dy)}]
 \node at (-2.05,.91) {$X_{\j}$};
 \node[anchor=east] at (-.12,1.54) {before};
 \node[anchor=east] at (-.12,.30) {after};
 \foreach \y in {0,1.24}{
  \draw[draw=neutraldraw,fill=neutral]
   (\p+\a,\y) rectangle (10,\y+.60) node[midway] {suffix};
 }
 \draw[draw=hordraw,fill=horfill]
  (0,1.24) rectangle (\p,1.84) node[midway] {prefix};
 \draw[draw=verdraw,fill=verfill]
  (\p,1.24) rectangle (\p+\a,1.84) node[midway] {$a_{\j}=\a$};
 \draw[draw=neutraldraw] (0,0) rectangle (2,.60)
  node[midway] {$2$};
 \draw[draw=hordraw,fill=horfill] (2,0) rectangle (\p+2,.60)
  node[midway] {prefix};
 \draw[draw=neutraldraw] (\p+2,0) rectangle (\p+\a,.60)
  node[midway] {$\blanklen$};
 \fill[hordraw] (\q,1.24) circle (1.6pt);
 \draw[-{Stealth[length=5pt]},thick,hordraw] (\q,1.24)--(\q+2,.60);
 \end{scope}
}
\end{tikzpicture}
\caption{A common shift by $\xterm=2$ in sweep order.
Erase the advances of lengths $4$ and $3$ in phase $\Phi$ and insert the
white blanks. At the indicated advance of $Y_1$ on a path with $r=2$,
the readings of $(X_1,X_2)$ change from $(1,2)$ to $(3,4)$,
preserving their difference.}
\label{fig:prefix-shift}
\end{figure}

In step~3, compare each surviving level with its original occurrence.
For $i>1$ the changes in the two margins represented by
$X_{i-1}-X_i$ are exactly $\xterm$ and $-\xterm$. For $i=1$,
all remaining advances of $X_0$ in the prefix have been read, of
total thickness at most $\xterm$. Its original progress was
nonnegative. The changes are therefore bounded above by
$\xterm$ and $-\xterm$ also in this case. The analogous bounds for
$Y_{i-1}-Y_i$ are $\yterm$ and $-\yterm$. In particular, a single
longitudinal translation per arm suffices throughout step~3,
regardless of how many phases preceded $\Phi$.

After step~4 each arm indexed by $j\ge1$ is back at its original
progress at the end of $\Phi$. Only the deletions on $X_0,Y_0$
remain uncompensated, as required at the start of the retained
phases. During step~3 the edges to $X_0,Y_0$ have constant margins.
Recurse on the arms with $j\ge1$ in this step only. By~(b) the
new terminals need no further longitudinal translation, so each
still fits against its fixed outside margin.
\end{claimproof}

\begin{auxclaim}[Terminals]\label{clm:sweep-term}
Each nontrivial call satisfies~\textup{(b)} at both real terminals, even
when the last real edge is reversed.
\end{auxclaim}
\begin{claimproof}
We verify~(b) first for the edits of the current call. The terminal
$X_0$, and $Y_0$ when real, are read forwards. Each has simply lost
intervals and received their total thickness in blanks at the end
of the call. Thus every surviving level moves weakly earlier in
natural order. Its margin never increased, so we may and do choose
zero longitudinal translation.

For an odd number of real arms, $Y_0$ is a dummy and the other
terminal is $X_r$. Its real edge is read backwards, so here a move
\emph{later} in the sweep means a move \emph{earlier} in natural
order. Since $\yterm=0$, only the $X$ condition can fail. In every
retained phase $X_r$ has displacement zero, and separation at its
edge can only decrease its margin. In step~3 of the prefix operation
its neighbor $Y_1$ is unshifted, so again no longitudinal translation
is needed. Write $t_\Phi=a_r$ for the thickness of $\Phi$ on $X_r$.
Step~2 moves the surviving prefix on
$X_r$ later in the sweep by $\xterm$, while step~4 brings the
suffix back to its original position. In natural order the new list
therefore consists of the suffix, a blank of $t_\Phi-\xterm$, the
prefix and a blank of $\xterm$ (\cref{fig:terminal-shift}).

Every original terminal present in a child is still a terminal
there, or is isolated and left untouched. A child preserves the
endpoints of its interval and satisfies~(b) in the natural order
of its own corner, even when we reverse the sweep for the call.
The inequalities on positions and margins thus compose, and no
child translates an original terminal longitudinally.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.72cm,font=\small]
  \node[anchor=east] at (-.25,1.65) {before};
  \node[anchor=east] at (-.25,.3) {after};
  \foreach \y in {0,1.35}{
   \filldraw[fill=neutral,draw=neutraldraw] (0,\y) rectangle (3,{\y+.6});
   \node at (1.5,{\y+.3}) {suffix};
  }
  \filldraw[fill=verfill,draw=verdraw] (3,1.35) rectangle (7,1.95);
  \node[] at (5,1.65) {$\Phi$};
  \filldraw[fill=horfill,draw=hordraw] (7,1.35) rectangle (11,1.95);
  \node[] at (9,1.65) {prefix};
  \draw[neutraldraw] (3,0) rectangle (5.5,.6);
  \node at (4.25,.3) {blank};
  \filldraw[fill=horfill,draw=hordraw] (5.5,0) rectangle (9.5,.6);
  \node[] at (7.5,.3) {prefix};
  \draw[neutraldraw] (9.5,0) rectangle (11,.6);
  \node at (10.25,.3) {blank};
  \node[below] at (4.25,-.02) {$t_\Phi-\xterm$};
  \node[below] at (10.25,-.02) {$\xterm$};
  \draw[-{Stealth[length=5pt]},hordraw,thick] (9,1.29)--(7.5,.67);
  \draw[-{Stealth[length=5pt]},neutraldraw] (0,2.34)--(11,2.34)
    node[midway,above] {natural order at the last real corner};
\end{tikzpicture}
\caption{The terminal $X_r$ of an odd path. The prefix
and suffix are named in sweep order. In natural order, erasing phase
$\Phi$ of thickness $t_\Phi$ lets the prefix move left by $\xterm$,
leaving a blank of this thickness at the end.}
\label{fig:terminal-shift}
\end{figure}
\end{claimproof}

\Needspace{7\baselineskip}
\begin{auxclaim}[Marks and cuts]\label{clm:sweep-marks}
The number of marks, cuts and translated bands is bounded in
terms of $d$ and $k_\eta$. The marks satisfy~\textup{(a)}.
\end{auxclaim}
\begin{claimproof}
On each edge mark the endpoints of the parts in their \emph{edited}
coordinates, including the refinements at deletions, the separate
blank runs and the four steps of the prefix operation. On a separated
edge also mark the junction of its two pure runs. The children
work on the two runs separately, preserving their order and the
total advance in each. Thus the junction stays fixed. Reading an interval backwards
exchanges its two endpoints but leaves the physical interval fixed.

An active part can now survive only in a leaf with a single edge.
Consider active parts on opposite ends of a common arm. They belong
to distinct leaves. At the first branching where the two leaves
separate, the two children both contain this arm. They cannot be the
two sides of one separated edge, which have disjoint arm sets.
They must therefore use different time intervals. Progress is monotone,
so their projections on the arm have disjoint interiors. The endpoints
of these projections remain fixed in all descendants. This proves~(a)
in physical coordinates.

Each call handles at most $k_\eta+1$ retained phases. Each has at most
$r$ waiting intervals and at most $k_\eta r+1$ parts per waiting
interval before refinement. There is at most one additional deletion
per waiting interval and one per forward terminal per phase, plus one
per forward terminal in the initial interval through $\Phi$. The
prefix operation creates only $O(d)$ separate runs outside its one
child. These counts bound the number of marks, cuts and children per
call in terms of $d,k_\eta$. In particular, the many old advances
within a part need no separate cuts. Every separation is on a real
edge and every child has fewer real arms. The depth is at most $d$.
Pulling the cuts in a child back through the earlier translations
only subdivides the earlier bands, so the final number of translated
bands is bounded as well.
\end{claimproof}

\begin{auxclaim}[Loss]\label{clm:sweep-loss}
The total profit measure removed at any one depth of the
recursion is at most $2/k_\eta$ times the initial measure.
\end{auxclaim}
\begin{claimproof}
Let $p$ be the profit measure entering a call. Erasing $\Phi$ costs
at most $p/k_\eta$ by the choice among the last $k_\eta$ complete
phases. Each further deletion takes the cheapest of $k_\eta$
disjoint pieces. The regions searched for these minima are disjoint
on each arm, with any portion already erased valued at zero.
Together these deletions cost at most another $p/k_\eta$.
Distinct children receive disjoint portions of the surviving measure,
and inserted blanks carry zero profit. Hence the sum of the entering
measures at any one depth is at most the initial measure.
\end{claimproof}

Every recursive call uses fewer real arms than its parent. The edits preserve the total thicknesses and the order
of the surviving levels. \Cref{clm:sweep-term,clm:sweep-marks}
give the geometric assertions. Summing the bound in \cref{clm:sweep-loss}
over at most $d$ depths gives a lost fraction of at most
$2d/k_\eta\le\eta$.
\end{proof}

\Needspace{13\baselineskip}
\subsubsection{Reassembling the corridor}\label{sec:reassemble}

\begin{lemma}[Reassembly]\label{lem:reassembly}
Fix $\eta>0$ and a corridor with $d$ arms. The \emph{core} of an arm
is the part outside its end corners. Assume every core has positive
length. Equip each corner with a finite separating staircase as in
\cref{sec:fixed}, so that every slice fits between the two margins
of its arm. Distribute each item's profit uniformly over its
transverse levels as in \cref{sec:sweep-reading}.

We can delete slices of total
profit measure at most $2\eta$ times the initial measure and translate
the surviving bands into well-placed strips inside the corridor.
On each strip the available longitudinal intervals decrease by
inclusion from its outer edge and contain the original arm's core
in the longitudinal direction. The numbers of cuts, translation
pieces and strips are bounded in terms of $d,\eta$ alone.
\end{lemma}

The staircases that \cref{sec:fixed} draws in a packing satisfy these
hypotheses. This is how we apply the lemma in \cref{sec:from-corr}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
  \filldraw[fill=horfill,draw=hordraw] (0,5) rectangle (3.2,5.75);
  \filldraw[fill=horfill,draw=hordraw] (2.45,2) rectangle (3.2,5.75);
  \filldraw[fill=verfill,draw=verdraw] (7,2) rectangle (7.75,6.25);
  \filldraw[fill=verfill,draw=verdraw] (7,5.5) rectangle (11,6.25);
  \filldraw[fill=neutral,draw=neutraldraw,thick] (2.45,2) rectangle (7.75,2.75);
  \node at (1.25,5.375) {$a_1$};
  \node[rotate=90] at (2.825,3.95) {$a_2$};
  \node at (5.1,2.375) {$A$};
  \node[rotate=90] at (7.375,4.15) {$b_1$};
  \node at (9.4,5.875) {$b_2$};
  \draw[-{Stealth[length=4pt]},neutraldraw,thick] (3.55,2.07)--(3.55,2.68);
  \draw[-{Stealth[length=4pt]},neutraldraw,thick] (6.65,2.07)--(6.65,2.68);
  \node[anchor=west] at (-.1,6.45) {path $a_1,a_2,A$};
  \node[anchor=east] at (11.1,6.95) {path $A,b_1,b_2$};
  \node[below] at (5.1,1.95) {shared terminal $A$, the center of a U-bend};
\end{tikzpicture}
\caption{The first step in the proof of \cref{lem:reassembly}. Splitting
the corridor at the center $A$ of a U-bend gives the paths $a_1,a_2,A$
and $A,b_1,b_2$. Their internal arms $a_2$ and $b_1$ are centers of
Z-bends, and they share the terminal $A$. The arrows show the natural
order at the two corners of $A$, which agree. When the first path is
processed, $b_1$ plays the role of the outside neighbor $B$ in the
proof.}
\label{fig:split}
\end{figure}

\begin{proof}
Split at each arm that is the center of a U-bend, using that arm
as a terminal on both sides (\cref{fig:split}). This opens every cycle. Indeed a
closed corridor has at least four U-bends~\cite[Lemma~28(2)]{GGIHKW21}.
To see this, join consecutive corner centers along the center lines
of the arms. The intervening cores have positive length and
nonconsecutive arms have disjoint interiors, so the resulting
orthogonal polygon is simple. Traversed counterclockwise it has four
more left turns than right turns. Hence at least four left turns
are followed by a left turn, each giving a U-bend. For a cycle
consisting entirely of U-bends keep the original interleavings with
just the endpoints marked. An isolated arm already forms a strip.

\paragraph{Reassembly invariant.}
The paths share physical arms at their terminals. Process the paths
in any order, maintaining two conditions.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item Both ends of each arm see the same levels and every surviving
slice fits between its two margins.
\item Each old mark keeps both coordinates. At each processed Z-bend
the two active projections retain disjoint interiors.
\end{enumerate}
Initially (i) holds by hypothesis and (ii) holds vacuously.

\paragraph{Preserving earlier cuts.}
On a shared terminal $A$ the two
corners have the same natural order. Take all previously prescribed
transverse cuts of $A$, including the projections of marks on its
other edge and the endpoints of previously inserted blanks. Lift
each value to the times in the new sweep at which $A$ is at that
physical coordinate. Also lift every existing marked point on any
edge of the new path to the times projecting to that point. Each
preimage is a point or a closed interval, possibly containing many
advances on other arms. Cut at both endpoints. Use the union of these
cuts for the entire path, including both terminals. Apply
\cref{lem:sweep} separately between consecutive times, with the
fixed offsets of that interval. Mark the projection of every
subdivision time on each corner path, identifying coincident
points. The totals preserved on each arm fix all these coordinates,
so consecutive subproblems share their boundary marks. They have
disjoint open projections on every arm, so~(a) holds on their union.

\paragraph{Updating the other corner.}
Let $B$ be the neighbor of $A$ outside the current path. Use the
common natural order of $A$ at the two corners. Between consecutive
prescribed values $p<q$ on $A$, the edit deletes intervals and
inserts blanks of the same total thickness. By \cref{lem:sweep}(b)
the surviving levels, including any surviving empty levels, occur
in the same order and weakly earlier. On the edge to $B$ keep the entire run of $B$ at each prescribed
coordinate fixed. Work in the subword after the run at $p$ and
before the run at $q$. Split the advances of $A$ at the endpoints
of all deleted and translated intervals. Remove the deleted portions,
keeping all other advances of $A$ and $B$ in their old relative
order. In each gap between surviving advances of $A$, including the
first and last gaps, place the new blanks of $A$ after all advances
of $B$ in that gap.

To check feasibility, consider the two readings separately.
Every surviving advance of $A$ sees exactly its old progress of
$B$, and $A$ has made no longitudinal move. During an advance of $B$
strictly between the cuts, the new progress of $A$ is $p$ or the new
end of the last preceding surviving advance of $A$. This is at most
the old progress by~(b). During the runs at the cuts it is unchanged.
Thus neither margin increases, and the entire run at each cut
keeps all its old marks, even if several project to the same level of $A$. Mark both ends of each new
blank run. Between two old marks a zero projection stays zero, so
any new active projection is contained in an old active projection.
This preserves~(a) at every earlier Z-bend and proves (ii).
The margin bounds above give (i) on the updated edge, while
\cref{lem:sweep} gives (i) on the path itself. The same update works
whether the other path has already been processed or is still to
come. In particular the last path on a cycle may have both ends
prescribed. The two outside edges are distinct in that case,
since otherwise this cycle would have at most two U-bends.

Each lifted point contributes at most two times. By \cref{lem:sweep}
each resulting interval contributes boundedly many cuts, marks and
translation pieces. Iterating over at most $d$ paths preserves a bound
in $d,\eta$. Intervals on a path charge disjoint portions of its
entering measure. An arm occurs in at most two paths, and its measure
can only decrease. Thus the total loss is at most $2\eta$ times
the initial measure.

\paragraph{Matching the cuts.}
Project the marks at each corner to both incident arms in physical
coordinates. Whenever a projected value is missing from the marks at
the other end of the arm, mark its first occurrence there in natural
order. Keep all old marks. This creates at most one further request,
on the next arm, since the incoming coordinate is already recorded.

The first occurrence lies strictly inside a marked part, since
at a boundary its incoming coordinate would already be recorded.
In a pure part the outgoing coordinate is an existing endpoint. In an active part, a genuinely new projection is interior
to the old projected interval. If the next arm is the center of a
Z-bend, by~(a) it cannot be interior to an active projection at the
other end. Hence the request stops there or after one insertion in
a pure part. A sequence of requests passing only through U-bends
ends at a terminal or a Z-bend within one traversal of the chain or
cycle. In the all-U cycle there were no requests. Thus each initial
mark generates only boundedly many others.

\paragraph{The resulting rectangles.}
The marks now give the same subdivision at both ends of each arm.
These marks determine the strips. Cuts used only to record how a
band moved need not be propagated to neighboring arms.
For each positive interval take the corresponding arm rectangle.
At each incident corner there is exactly one marked part projecting
onto that interval, since the corner path is monotone. Shorten the
rectangle at that end by the neighbor's progress at the start of
the part. Each shortening is confined to the original corner and
the rectangle retains its portion of the core. Subtract the two
initial progress values from the part to obtain the local corner path.
The available longitudinal interval at every level is unchanged.

For clarity, place the original corner at the origin and reflect the
axes if necessary. A part from $(x_0,y_0)$ to $(x_1,y_1)$ gives a
horizontal rectangle starting at $x_0$ on $[y_0,y_1]$ if $y_1>y_0$,
and a vertical rectangle starting at $y_0$ on $[x_0,x_1]$ if
$x_1>x_0$. Both extend at least to the far side of this corner.
Thus a pure part leaves a straight end, and an active part gives
exactly the overlap $[x_0,x_1]\times[y_0,y_1]$ with common vertex
$(x_0,y_0)$. A vertical rectangle from a later part starts at or
above $y_1$, and a horizontal one starts at or beyond $x_1$.
Consequently rectangles belonging to different parts are disjoint
in their interiors across this corner. Other disjointness follows
from the original arm geometry or the transverse subdivision.

At a Z-bend at most one end of each interval is active. At a U-bend
the two natural orders agree. Choose the outer edge prescribed by
the active end or ends, and either outer edge if both ends are
straight. There is at most one active neighbor at either end,
and the two ends are distinct. Taking the active parts as edges
therefore gives a well-placed family as in \cref{def:strip}.
From the chosen outer edge both margins are nondecreasing.
They exclude only portions of the original corners, so the available
intervals are nested and contain the longitudinal span of the core.
The bounded number of marks therefore bounds the number of strips.
\end{proof}

\subsection{Reading entries at their last advances}

The staircases obtained so far interleave slices. A word in
\cref{def:word}, however, must record a whole entry at once.
The two ends may subdivide an entry differently. They agree on
its final depth, so we record the entry when each staircase first
reaches that depth.

On each edge of a well-placed family of strips, take a finite
interleaving of transverse advances from the two outer edges,
including blanks. The advances of each strip cover its full budget.
For a strip $s$ and an interior depth $y$ of one of its advances on
the edge $\{s,u\}$, write $m_u(y)$ for the depth already reached by
$u$. This leaves a longitudinal interval of length
$L_s-\sum_{u\sim s}m_u(y)$ at $y$. We ignore the finitely many
depths at which either interleaving changes.

\begin{lemma}[Last advances]\label{lem:finish-words}
On each strip assign its entries depth intervals $[a_i,b_i]$ of
length $t_i$ with pairwise disjoint interiors, within its budget.
If at every interior depth of such an interval, apart from the
ignored depths, the available length is at least $\ell_i$, then the
entries admit feasible edge words in depth order.
\end{lemma}

\begin{proof}
Subdivide the advances at the interval endpoints. On each edge write
down an entry at the end of its last advance, when its strip first
reaches $b_i$. Omit blanks. All words incident to a strip record its
entries in the same order.

Fix an entry $i$ of $s$. All entries of $u$ written before $i$ have
finished before the last advance of $i$ on this edge. Their intervals
are disjoint in their interiors, so their total thickness is at most
$m_u(b_i^-)$, the margin during that advance. The last advances
on the incident edges contain a common open interval of depths ending
at $b_i$ (\cref{fig:finish-words}). Taking $y$ there gives
\[
     \ell_i+\sum_{u\sim s}x_{u,i}
       \le \ell_i+\sum_{u\sim s}m_u(b_i^-)
       = \ell_i+\sum_{u\sim s}m_u(y)\le L_s .
\]
The budget inequality follows from disjointness of the depth intervals.
\end{proof}

In \cref{fig:corner}, suppose that the sweep subdivides the
advance of $h_2$ into two unit advances. The row still enters
the word just once, at horizontal-strip depth three. The next
column $v_2$ sees the full thickness of $h_2$ and fits exactly
since $6+3=9$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.68cm,y=.8cm,font=\small]
  \foreach \shift/\side in {0/u,10/v}{
    \begin{scope}[shift={(\shift,0)}]
      \fill[neutral] (2,0) rectangle (6,3.15);
      \fill[horfill!78!hordraw] (5,0) rectangle (6,3.15);
      \draw[neutraldraw,->] (0,0) -- (7.95,0) node[below] {$s$};
      \draw[neutraldraw,->] (0,0) -- (0,3.35) node[left] {$\side$};
      \draw[neutraldraw,densely dashed] (2,0) -- (2,3.15);
      \draw[neutraldraw,densely dashed] (6,0) -- (6,3.15);
      \node[below] at (2,0) {$a_i$};
      \node[below] at (6,0) {$b_i$};
    \end{scope}
  }
  \draw[hordraw,thick] (0,0) -- (1,0) -- (1,.55) -- (3,.55)
        -- (3,1.1) -- (5,1.1) -- (5,1.85) -- (6,1.85)
        -- (6,2.75) -- (7.55,2.75);
  \draw[verdraw,thick] (10,0) -- (11.3,0) -- (11.3,.7) -- (14,.7)
        -- (14,2.25) -- (16.8,2.25) -- (16.8,2.9) -- (17.55,2.9);
  \draw[hordraw,densely dotted] (0,1.85) node[left] {$m_u(b_i^-)$} -- (5,1.85);
  \draw[verdraw,densely dotted] (10,2.25) node[left] {$m_v(b_i^-)$} -- (14,2.25);
  \fill[hordraw] (6,1.85) circle (2.3pt);
  \fill[verdraw] (16,2.25) circle (2.3pt);
\end{tikzpicture}
\caption{Reading the same entry at two corners. The horizontal axis
in both panels measures depth on $s$. The dots mark the first arrival
at $b_i$. Both margins are constant on the darker band just before
$b_i$. On the left the next vertical step comes after the entry.}
\label{fig:finish-words}
\end{figure}

\subsection{From an arbitrary packing to a layout}\label{sec:structure}

A band can have several bars at the same depth. We group them
into frames so that the strip sees only one entry at a time.
Opening a gap near the outer edge lets us shift each group towards
a wider part of the strip and give it a little more height.
The following resource augmentation argument of Jansen and Solis-Oba~\cite{JS09} and G\'alvez et
al.~\cite[Lemma~11 and Appendix~C]{GGIHKW21} converts that height
into a bound on the number of containers. 

\begin{lemma}[Resource augmentation]\label{lem:grouping} \cite{JS09, GGIHKW21}
Suppose rectangles of profit $p$ are packed in an $A\times t$ box.
For fixed $0<\zeta<1$ one can retain profit at least
$(1-\zeta)p$ in an $A\times(1+\zeta)t$ box using
$O_\zeta(1)$ horizontal stacks, vertical stacks and area containers.
In an area container of size $a\times b$ the item sides are at most
$\zeta a,\zeta b$ and the total area is at most $ab$.
The orientations are unchanged.
\end{lemma}

\medskip
\noindent\emph{Proof of \cref{thm:geometry}.}
Fix a packing of profit $P$. Whenever a cut meets a bounded
number of bars, we can set them aside as exceptions. Even one
exception, however, could carry almost all the profit. To handle
these items we repeat the following four steps.
\begin{enumerate}[label=\arabic*.,leftmargin=2em,itemsep=2pt]
\item Protect the exceptions from earlier rounds. Use the grid
through their sides to classify the other items by size and reserve
space in each free cell for displaced items (\cref{sec:protected}).
\item Decompose the remaining bars into corridors and turn the
corridors into strips. Send tiny items hit by cuts to the reserves
(\cref{sec:from-corr}).
\item Open a cheap gap in each band. Shift groups of items towards
the gap and use \cref{lem:grouping} to make each group a frame.
Read the resulting lists by \cref{lem:finish-words} (\cref{sec:bands}).
\item Check the reserve capacities, provide the area slack required
by \cref{def:layout} and bound the total loss (\cref{sec:complete}).
\end{enumerate}

Put $\eta=\rho/40$ and $\kround=\lceil1/\eta\rceil$.\phantomsection\label{nt:rounds}
Following the shifting argument of~\cite[Section~6.3]{GGIHKW21},
perform these steps in $\kround$ rounds, each starting from the
\emph{original} packing. In the first round no item is protected.
In each later round every earlier exception is protected in its
original position. Thus the sets of new exceptions are pairwise
disjoint. In some round they have profit at most $P/\kround\le\eta P$.
We will use the layout from that round. All other loss bounds
hold separately in every round.

\subsubsection{Protecting exceptions and reserving space}\label{sec:protected}

Fix a round with $s$ protected rectangles. We must bound the number
of cuts \emph{before} choosing the short side threshold $\mu$.
Otherwise even a small area per cut might exhaust the reserves.
We choose the parameters in the following order.

\begin{enumerate}[leftmargin=2.1em,label=(\roman*),itemsep=3pt]
\item \emph{Fix the reserves.} Lines through the protected sides give
at most $g=2s+1$ rows and columns.\phantomsection\label{nt:mesh} In every free cell we shall reserve
a rectangle with each side a fraction $\tau$ of the corresponding
cell side. Set
\[
              \tau=\frac1{2\kround g^2},\qquad
              \sigma=\frac{\eta\tau^2}{g^2}.
\]
The factor $g^2$ allows for the change of scale between the grid and
the original packing. We use the same $\sigma$ to limit both the
width of a corridor and the fraction of a band in which we seek a gap.

\item \emph{Fix a long side threshold $\lambda$.} For a proposed
$0<\lambda<1/(2g)$, set
\begin{equation}\label{eq:scales}
     \omega=\sigma\lambda,\qquad
     \zeta=\frac{\sigma}{8\sum_{j=0}^{\kround-1}(1+16/\lambda)^j}.
\end{equation}
Here $\omega$ bounds the corridor width. Our choice of $\zeta$ makes $8\zeta$
the smallest fraction in a geometric division
of the first $\sigma$ fraction of a band into $\kround$ intervals.
A gap of any one of these sizes will suffice to apply
\cref{lem:grouping} with extra height fraction $\zeta\le\eta$.

\item \emph{Bound the cuts, then fix the short side threshold $\mu$.}
Let $\nbox\ge1$ bound both\phantomsection\label{nt:boxes} the number of boxes
outside the arms, protected rectangles and reserves, and the number
of cut segments used to charge tiny items in their original positions.
To see why $s,\rho,\lambda$ suffice, apply \cref{lem:corridor} with
at most $s+g^2$ protected rectangles, counting the reserves.
The arm bound controls the number of boundary lines and hence the
number of boxes. \Cref{lem:reassembly} bounds the number of
translation pieces and strips. Their common transverse subdivision
gives boundedly many bands. Each band needs two gap cuts and at
most $1+1/(2\zeta)$ further divisions (\cref{sec:bands}). A cut
pulls back to at most one segment per translation piece. Now set
\begin{equation}\label{eq:tiny-choice}
                    \mu=\frac{\rho\sigma\lambda}{3\nbox}.
\end{equation}
We use $g\mu\le\rho\tau$ for the fit of a single tiny item in a
reserve and $\nbox(2+1/\rho)\mu\le\sigma$ for the total area sent
there by cuts and narrow boxes.
\end{enumerate}

\noindent
For a fixed protected count $s$ the order of choices is
\[
 \rho\ \longrightarrow\ (\eta,\kround)\ \longrightarrow\ (\tau,\sigma)
 \ \longrightarrow\ \lambda\ \longrightarrow\ (\omega,\zeta)
 \ \longrightarrow\ \nbox\ \longrightarrow\ \mu .
\]
We repeat only the part starting at $\lambda$ to obtain a finite menu
of pairs $(\lambda,\mu)$, and then choose a pair by profit.

\paragraph{Choosing the size range.}
Draw the grid through the protected sides and the knapsack boundary
as in G\'alvez et al.~\cite[Appendix~B]{GGIHKW21} and
Kar et al.~\cite{KKW26}. Each open cell is free or covered.
Map the knapsack to the unit square by increasing maps on the axes,
linear on grid intervals, making all columns equally wide and all
rows equally high. Write $\wnorm_i,\hnorm_i$ for the resulting
\emph{normalized} sides. The map preserves incidences and disjointness.
All translations and packing operations use the original,
\emph{physical} coordinates.

We use the size classification of~\cite[proof of Lemma~6]{GGIHKW21}.
Start with $\lambda=1/(4g)$, compute $\mu$ as above, and use this
$\mu$ as the next value of $\lambda$. In $2\kround$ successive open ranges
$(\mu,\lambda)$ an item can be charged at most twice, once per
normalized side. Consequently, for some range, the unprotected items with
a side in that range have total profit at most $P/\kround\le\eta P$.
Discard them and fix that range.

Set aside as exceptions the unprotected survivors with both
normalized sides at least $\lambda$. There are at most $1/\lambda^2$
of them by area. Among the remaining items, those with both sides
at most $\mu$ are \emph{tiny}. The rest are \emph{bars},
horizontal or vertical according to the normalized side of length
at least $\lambda$.

\paragraph{Clearing the reserves.}
G\'alvez et al.~\cite[Section~6.3.1]{GGIHKW21} repack small items
locally. Here we set aside space in each free cell before cutting
and use the original dimensions of the grid to choose a receiving cell.
Divide each free cell into a $(1/\tau)\times(1/\tau)$ mesh of
congruent rectangles. Choose one uniformly as its \emph{reserve}.
Both normalized mesh dimensions are at least $\tau/g>\mu$.
A horizontal bar or tiny item meets at most two mesh rows in their
interiors, and a vertical bar meets at most two mesh columns.
Thus each item hits the reserve in this cell with probability at most $2\tau$. By a union bound the
expected profit hit is at most $2g^2\tau P\le\eta P$. Fix such a
choice and discard all bars and tiny items hit. We protect each
empty reserve until we fill it, keeping the grid unchanged.

\paragraph{Choosing a receiving cell.}
For a source rectangle $\Rsrc$ with interior disjoint from the protected items,
take the widest physical grid column and tallest physical grid row
meeting its interior. Write $w_*,h_*$ for their respective dimensions.\phantomsection\label{nt:receiver}
Since $\Rsrc$ is a product of intervals, their common cell meets its interior,
so the cell is free (\cref{fig:reserve-cell}). We use this cell's reserve
for items with \emph{source} $\Rsrc$. Suppose $i$ lies in $\Rsrc$ at angle $o_i$ in the original packing. Then
\begin{equation}\label{eq:slopes}
  w_i^{o_i}\le g w_*\wnorm_i,\qquad h_i^{o_i}\le g h_*\hnorm_i .
\end{equation}
Indeed, each column traversed by $\Rsrc$ has normalized
width at least $1/g$ and physical width at most $w_*$.
The inverse horizontal map has slope at most $g w_*$ there. The
vertical bound is analogous.
The inequalities survive translation because all quantities
on the right refer to the original packing. Thus tiny items sent to
one cell have relative sides at most $g\mu$ and use at most $g^2$
times their total normalized area as a fraction of the cell area.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.87cm,font=\small]
\foreach \xd/\W/\X/\Y/\U/\V/\A/\B/\C/\D in
 {0/7/1/1/4.5/3.5/1.7/3/6/4,9.2/4.5/1.5/1.5/3/3/1.8/2.7/3.9/3.75}{
 \begin{scope}[shift={(\xd,0)}]
  \fill[pattern=diagonal hatch,pattern color=neutraldraw!72] (0,0) rectangle (\X,\V) (\U,0) rectangle (\W,\Y);
  \fill[horfill] (\X,\Y) rectangle (\U,\V);
  \draw[neutraldraw] (0,0) rectangle (\W,4.5)
    (\X,0) -- (\X,4.5) (\U,0) -- (\U,4.5)
    (0,\Y) -- (\W,\Y) (0,\V) -- (\W,\V);
  \fill[hordraw] ({\X+(\U-\X)/6},{\Y+(\V-\Y)/6})
      rectangle ({\X+(\U-\X)/3},{\Y+(\V-\Y)/3});
  \draw[verdraw,thick,fill=verfill]
      (\A,\B) rectangle (\C,\D);
  \node[] at ({(\A+\C)/2},{(\B+\D)/2}) {$\Rsrc$};
 \end{scope}
}
\draw[neutraldraw,->] (7.25,2.25) -- (8.95,2.25);
\node at (3.5,-.38) {physical coordinates};
\node at (11.45,-.38) {normalized coordinates};
\end{tikzpicture}
\caption{Choosing a reserve. Hatching marks the two
protected rectangles. Among columns and rows meeting the source $\Rsrc$,
the widest column and tallest row intersect in the shaded cell.
The dark rectangle shows its reserve, enlarged for visibility.
The choice uses physical dimensions, even though the size
classification uses normalized dimensions.}
\label{fig:reserve-cell}
\end{figure}

A cut counts only if it meets the interior of an item. Tiny items cut by $q$
axis-parallel segments in their original positions have total normalized
area at most $2q\mu$. For each segment they lie in a band of width
$2\mu$ around its normalized supporting line. Each such item serves
as its own source.

\subsubsection{From corridors to strips}\label{sec:from-corr}

We count cuts in normalized coordinates, translate in physical
coordinates and measure reserve loads as fractions of the receiving
cell's physical area.

Apply \cref{lem:corridor} to the normalized bars with long threshold
$\lambda$, width $\omega=\sigma\lambda<\lambda/10$, loss $\eta$ and at most
$s+g^2$ protected rectangles including the reserves. Its exceptions
join those of the round. Its arm bound is independent of $\mu$.
Each arm contains a parallel bar and hence has length at least $\lambda$.
Its core, obtained by removing the corners shared with other
retained arms, has length at least $\lambda-2\omega$. Horizontal
cores are interior-disjoint and span their arms' full thicknesses.
Thus at most $2/\lambda$ horizontal arms meet a generic horizontal
line. The analogous vertical bound holds.

A bar entering a corner extends past it, since $\lambda>\omega$.
Discard the auxiliary marks used to construct the corridors and
draw a fresh separating staircase at
each corner as in \cref{sec:fixed}. Map the arms and staircases back
to physical coordinates.

\paragraph{Short physical lengths.}
For a horizontal arm use the entire original arm as source and
let $w_*,h_*$ be the dimensions of its receiving cell.
Write $S$ and $\lcore$\phantomsection\label{nt:lcore} for the physical
lengths of the arm and its core.
The slope bounds in~\eqref{eq:slopes} give $S\le g w_*$
and $S-\lcore\le2g\omega w_*$. Send every bar in the arm of physical
width at most $4g\omega w_*$ to this reserve. Its relative width
and height in the cell are at most $4g\omega$ and $g\hnorm_i\le g\mu$.
Since $\sum_i\hnorm_i\le1/\lambda$ over all horizontal bars by
their normalized widths and disjointness, all such transfers into one
cell together use at most $4g^2\omega/\lambda$ of its area.
Interchange the axes for vertical arms.

The cutoff gives two facts about every remaining bar of width $w$.
First, $w>2(S-\lcore)$, so $w\le S<\lcore+w/2$ and $w<2\lcore$.
Second, a bar wider than $\lcore$ is alone among bars at its level,
since a second bar would have width less than $S-\lcore$.
Thus these wider bars can serve as individual entries, even when
physical column widths differ by an arbitrary factor.

\paragraph{Tiny items.}
Send to the reserves all tiny items cut by retained arm boundaries and
those contained in a shared corner, using each as its own source.
The total normalized corner area is at most $4\omega/\lambda$ by integrating
the horizontal line bound, with two ends of width at most $\omega$
per arm. Thus the tiny items contained in shared corners use at most
$4g^2\omega/\lambda$ of any cell. Every remaining tiny item inside
an arm lies in its core, since crossing from the core into a corner
would cross the neighboring arm's boundary. Partition the complement of
the arms, protected items and reserves into rectangles by their
boundary lines, restricting these cuts to the complement. Send tiny
items cut there to reserves. Each remaining complement rectangle
keeps the tiny items inside it.

\paragraph{From slices back to items.}
Spread the profit of each remaining item in the arms uniformly over
its transverse projection. Apply \cref{lem:reassembly} to each
physical corridor. Pull back
every boundary of a deletion or translation
piece and every final strip subdivision through the preceding
translations, splitting at earlier piece boundaries. Each piece gives
at most one segment per cut, and there are boundedly many pieces and
cuts. In particular, changes of an individual staircase step do not
require cuts through items.

For a horizontal arm a cut at a fixed depth pulls back to horizontal
segments. At most $1/\lambda$ horizontal bars cross any one such
segment, since in the original normalized square their open projections
on its supporting line are disjoint and have length at least $\lambda$.
The vertical case is symmetric. A cut bar becomes an exception.
A cut tiny item goes to the reserve selected using its original
rectangle as source. Remove all pieces of each cut item, accounting
for it once. An uncut item either moves by a single translation or
is deleted in full. Thus the profit of whole items deleted is at
most the deleted measure, bounded by $2\eta P$.
Use the same cut convention at every later transverse division,
before regrouping.

Within each strip subdivide the depth
interval at boundaries of translation pieces, keeping the strip and
its corner paths intact. Leave inserted blanks empty. Each remaining
\emph{band} comes from one original arm by a common translation,
including its original gaps. Hence the isolation of bars wider than $\lcore$
and the bound $1/\lambda$ on bars at a level still hold.

\subsubsection{From bands to lists}\label{sec:bands}

Consider a horizontal band of thickness $T$, measuring depth from
its outer side. The available intervals shrink with depth. A long
bar before the gap may have to stay in place, whereas a group
after the gap can move towards it.

Divide the first $\sigma T$ into $\kround$ intervals of successive
thicknesses $8\zeta T(1+16/\lambda)^j$, starting at $j=0$.
They fill this portion exactly by~\eqref{eq:scales}. Choose an
interval of least profit measure, starting at depth $x$ and of
thickness $h=\hgap$. Then
\[
    x\le h\sum_{j\ge1}(1+16/\lambda)^{-j}=\lambda h/16,
    \qquad h\ge8\zeta T .
\]
The first inequality pays for the bars before the gap, the second
for the frames after it.

Cut at both ends of the gap and delete its contents. Whole items
deleted cost at most $1/\kround$ of the band's profit. Before the gap,
send tiny items to the reserve chosen for the original arm and
keep bars wider than $\lcore$ in place. The other bars there have total thickness at most
$x/\lambda\le h/16$, since at most $1/\lambda$ bars meet each
level except at boundaries. Stack them in
a frame of width $\lcore$ in the last $h/4$ of the band. The core is
available at every depth.

\paragraph{Shifting frames towards the outer edge.}
Divide the part after the gap into intervals of thickness $h/4$,
the last possibly shorter. There are at most $1+4T/h\le 1+1/(2\zeta)$
intervals. Consider one of thickness $t$. Let $A$ be the available length
just inside its start.
By nesting all uncut items of the interval fit together in this
$A\times t$ rectangle. Apply \cref{lem:grouping} at the scale
$\zeta$ of~\eqref{eq:scales} to all uncut items here, including tiny items.
The resulting $A\times(1+\zeta)t$ box is one frame. The source
intervals are disjoint, so the total loss here is at most $\eta P$.

As in the shift between boxes of a subcorridor
\cite[Section~6.1, Figure~7]{GGIHKW21}, each frame moves towards
a wider part of the strip. Place the frames consecutively from
depth $x$ (\cref{fig:shift}).
If the preceding intervals after the gap had total thickness $y$,
the new frame ends by depth
\[
   x+y+t+\zeta T\le x+y+3h/8 < x+y+h .
\]
The right side was the old start. Thus the whole frame fits by nesting,
even if the available width changed at every original row. The last
frame ends by $T-h+\zeta T$, leaving the final $h/4$ free for the
early stack. Apply the transposed construction to vertical bands.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=0.82cm,y=0.6cm]
  \node[anchor=west] at (0,1.5) {\small original depths};
  \fill[neutral] (0,0) rectangle (2,1);  \draw (0,0) rectangle (2,1);
  \node at (1,0.5) {\small early};
  \fill[verfill] (2,0) rectangle (6,1);  \draw[verdraw] (2,0) rectangle (6,1);
  \node[] at (4,0.5) {\small gap $\hgap$};
  \foreach \x in {6,...,14} {\fill[horfill!45] (\x,0) rectangle (\x+1,1); \draw[hordraw] (\x,0) rectangle (\x+1,1);}
  \fill[horfill!58!hordraw] (9,0) rectangle (10,1); \draw[hordraw,thick] (9,0) rectangle (10,1);
  \begin{scope}[shift={(0,-3)}]
    \node[anchor=west] at (0,-0.55) {\small new depths};
    \fill[neutral] (0,0) rectangle (2,1);  \draw (0,0) rectangle (2,1);
    \node at (1,0.5) {\small early};
    \foreach \i in {0,...,8} {\fill[horfill!45] (2+1.06*\i,0) rectangle (2+1.06*\i+1.06,1);
                              \draw[hordraw] (2+1.06*\i,0) rectangle (2+1.06*\i+1.06,1);}
    \fill[horfill!58!hordraw] (5.18,0) rectangle (6.24,1); \draw[hordraw,thick] (5.18,0) rectangle (6.24,1);
    \draw (11.54,0) rectangle (14,1);
    \fill[verfill] (14,0) rectangle (15,1); \draw[verdraw] (14,0) rectangle (15,1);
    \node[anchor=east] at (15,-0.55) {\small stack of short early bars, thickness $\hgap/4$};
  \end{scope}
  \draw[-{Stealth[length=5pt]},hordraw,thick] (9.4,-0.1) -- (5.9,-1.9);
  \draw[-{Stealth[length=5pt]}] (0,2.4) -- (15.6,2.4) node[right] {\small depth};
\end{tikzpicture}
\caption{Moving frames towards the outer edge of a band. The
arrow tracks one interval through the move. Its enlarged frame ends before
the interval's old start, where the available width is no greater.
The last $\hgap/4$ units of depth hold a stack of short bars from before
the gap. The gap and the extra height are exaggerated.}
\label{fig:shift}
\end{figure}

\paragraph{Reading the lists.}
Each frame and each surviving early bar longer than $\lcore$ gives one
entry. Their depth intervals have disjoint interiors, and each entry
fits throughout its interval apart from the finitely many step
boundaries. Use \cref{lem:finish-words} simultaneously on all strips.
In particular an opposite advance at the inner endpoint of an entry
comes after that entry. The resulting lists satisfy~\eqref{eq:feasible}.
All bands of a strip came from the same arm, so $\lmin_s=\lcore$ works
for all its individual entries.

\subsubsection{Completing the packing and bounding the loss}\label{sec:complete}

\paragraph{Complement boxes and area containers.}
Take a complement box of dimensions $a\times b$ as its own source
with receiving cell of dimensions $w_*\times h_*$. Then $a\le g w_*$
and $b\le g h_*$. If $a<g\mu w_*/\rho$ or $b<g\mu h_*/\rho$,
send its load to that reserve. Each such narrow box has area at most
$g^2\mu w_*h_*/\rho$. Otherwise~\eqref{eq:slopes} bounds all item
sides by $\rho a,\rho b$.

We now have the same individual bounds in the remaining complement
boxes and in the area containers of the frames, since $\zeta\le\rho$.
For either kind of box of dimensions $a\times b$,
remove items in nondecreasing order of profit
per area until the area is at most $(1-2\rho)ab$. If any deletion
is necessary the initial load exceeds $(1-2\rho)ab$, and at most
$(2\rho+\rho^2)ab$ is removed, including the last item. The removed
prefix has average profit per area at most the overall average.
The fraction of profit lost is consequently at most
$(2\rho+\rho^2)/(1-2\rho)<3\rho$ for $\rho\le1/20$.

\paragraph{Why the reserves suffice.}
Fix a receiving cell of physical size $w_*\times h_*$. To bound the
tiny items sent there from before the gaps, consider one contributing
horizontal band. Its early items occupy area at most $\sigma ST$.
To sum these bounds, undo the band's translation and take the
rectangle of full arm span $S$ over its original depth interval
of thickness $T$. If its normalized
area is $a'$, the inverse slope bounds give $ST\le g^2w_*h_*a'$.
These source rectangles have disjoint interiors within an arm,
and distinct horizontal arms have disjoint interiors. Hence their
normalized areas sum to at most one. The same estimate holds for vertical bands, independently of
their number.

As a fraction of the area of the receiving cell, the load is at most
\[
 \underbrace{12g^2\omega/\lambda}_{\text{short bars and corners}}
 +\underbrace{2g^2\sigma}_{\text{before the gaps}}
 +\underbrace{\nbox g^2(2+1/\rho)\mu}_{\text{cuts and narrow boxes}}
 \le 15g^2\sigma=15\eta\tau^2\le(1-2\rho)\tau^2 .
\]
The coefficient $12$ accounts for short horizontal bars, short vertical
bars and tiny items in corners, each contributing at most
$4g^2\omega/\lambda$. The last term uses the $2\mu$ bound per cut and the
$g^2\mu w_*h_*/\rho$ bound per narrow box. By~\eqref{eq:scales}
and~\eqref{eq:tiny-choice}, each relative side is at most
$\max\{4g\omega,g\mu\}\le\rho\tau$. Indeed, $4g\omega\le
2\sigma\le\rho\tau$ since $\lambda<1/(2g)$ and $\eta=\rho/40$.
Thus the reserve is a small-item container with parameter $\rho$.

\paragraph{Realization and loss.}
Put protected items in singletons at their original positions.
These, the reserves and the remaining complement boxes are pairwise
interior-disjoint free containers, disjoint in their interiors from
the full strips since those stay in the arms. Within each frame the
containers have disjoint interiors by construction.
\Cref{lem:realize,lem:shelf} now give a packing, with each retained
item used once at its original angle. Empty objects may be dropped.

The numbers of new exceptions and layout objects in one round
are bounded by computable functions of $s,\rho$, taking maxima over
the finite menu of ranges. Starting with $s=0$, iterate the bound
on the protected count for $\kround$ rounds, taking maxima over all
smaller counts as well. This gives a computable object bound $K(\rho)$.
Individual entries on strips do not count as separate objects.

\Needspace{16\baselineskip}
Choose a round with new exceptions of profit at most $P/\kround$.
Transfers to reserves cost no profit. \Cref{tab:structure-loss}
lists all losses in the chosen round.
\begin{center}
\begin{minipage}{\linewidth}\centering\small
\captionsetup{hypcap=false}%
\captionof{table}{Losses in the chosen round of the proof of
\cref{thm:geometry}.}\label{tab:structure-loss}
\begin{tabular}{@{}lrl@{}}
\toprule
Operation & Loss bound & Where charged\\
\midrule
Discard a size range & $\eta P$ & Two sides per item over $2\kround$ ranges\\
Clear the reserves & $\eta P$ & Hit probability at most $2g^2\tau$ per item\\
Form corridors & $\eta P$ & Unprotected bars (\cref{lem:corridor})\\
Sweep the paths & $2\eta P$ & At most two paths per arm (\cref{lem:reassembly})\\
Open gaps & $\eta P$ & Cheapest of $\kround$ intervals in each band\\
Repack frames & $\eta P$ & Disjoint source intervals, $\zeta\le\eta$\\
Set aside new exceptions & $\eta P$ & Disjoint exception sets over $\kround$ rounds\\
Trim area loads & $3\rho P$ & Disjoint box loads before trimming\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
Hence the layout retains profit at least
$(1-8\eta-3\rho)P\ge(1-4\rho)P$, as $\eta=\rho/40$.
This proves \cref{thm:geometry}.\hfill$\square$

\begin{remark}[What the algorithm needs]\label{rem:interface}
The interaction graph is a disjoint union of paths and cycles. A strip
uses the same list at both ends, with a separate interleaving at
each end. The lengths of its individual items lie in
$[\lcore,2\lcore]$ for the core length $\lcore$ of the original arm.
Frames need no such bound because they are counted among the $K$
objects. Neither the number of list entries nor the number of
staircase steps is bounded by $K$. The algorithm in
\cref{sec:scheme,sec:fill} uses the bound $K$ and the conditions of
\cref{def:layout}. It need never reconstruct the cuts or translations.
\end{remark}

\FloatBarrier

\section{The algorithm and the reduction to strips and bins}\label{sec:scheme}

\begin{theorem}[Finding and filling a layout]\label{lem:layout}
Fix an integer $K\ge1$ and rational $0<\rho\le1/20$ and $\xi>0$.
A deterministic polynomial-time algorithm computes a packing of
profit at least
\[
                    (1-8\rho)\OPTlay-\xi\OPT .
\]
\end{theorem}

\begin{proof}[Proof of \cref{thm:main} assuming \cref{lem:layout}]
It suffices to take rational $0<\eps\le1$, decreasing $\eps$ if
necessary. Set $\rho=\eps/64$, $\xi=\eps/4$ and use $K(\rho)$ from
\cref{thm:geometry}. By the two theorems the profit returned is at least
\[
  \big((1-8\rho)(1-4\rho)-\xi\big)\OPT
       \ge (1-7\eps/16)\OPT \ge \OPT/(1+\eps),
\]
where the last inequality follows from
$(1-\eps/2)(1+\eps)\ge1$. All parameters are fixed once $\eps$ is
fixed. In particular, the algorithm need never enumerate all orientation
vectors of an optimal packing.
\end{proof}

To prove \cref{lem:layout}, we first guess the geometry of a layout.
We locate the strips and free containers and place each frame's
containers relative to the frame. We then choose the strip entries,
their interleavings and the positions of frames on their strips
jointly with the assignment of items to containers.

\begin{center}
\setlength{\fboxsep}{8pt}
\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\phantomsection\label{alg:overview}\textbf{The PTAS in execution order}\hfill $0<\eps\le1$
\par\smallskip
Take $\rho=\eps/64$, $\xi=\eps/4$ and $K=K(\rho)$.
\begin{enumerate}[leftmargin=1.55em,label=\arabic*.,itemsep=4pt]
\item \emph{Locate the objects.} Guess the types, incidences and
dimensions of at most $K$ objects. Each dimension has polynomially
many candidates. Solve the difference constraints and reject
infeasible guesses (\cref{sec:guess}).
\item \emph{Form the assignment problem.} Give each frame a
temporary reward and translate container choices into bin costs.
There are logarithmically many reward guesses. Guess a bounded
number of costly items per bin and round the residual loads
(\cref{sec:stripbin,sec:guess,sec:bins}).
\item \emph{Fix the thicknesses.} Use the polynomial family of
\cref{cor:side} to choose a longitudinal side for each
item with strip options. Try each residue of the thickness scales
to obtain separated blocks (\cref{sec:two-apps,sec:blocks}).
\item \emph{Build the grids.} Guess nested sets of offered items
one transition at a time. On a first pass over possible transitions,
enumerate the packet descriptions one block at a time. Their
thicknesses give one polynomial grid for the inner table
(\cref{sec:windows,sec:bounds}).
\item \emph{Fill the tables.} In the second pass store gap endpoints
and bin loads in the outer table. For each transition keep the
current palette and visit one delayed block at a time. Enumerate
subsets of logarithmically many colors and boundedly many grid
coordinates to fill paths and cycles. The last stage only pads
the strips (\cref{lem:cycles,sec:two-tables}).

\item \emph{Recover the packing.} Trace back the best fillings,
expand the packets and remove the temporary rewards. Discard the
contents of absent frames. Realize each candidate and return the
best packing (\cref{lem:realize,lem:shelf,sec:guess}).
\end{enumerate}
\end{minipage}}
\end{center}

Both tables in step~5 use the same transition rule. \Cref{sec:fill}
gives the rule, explains how to fill one transition and then schedules
the choices to keep both tables small. \Cref{tab:devices} locates
the arguments.

\begin{table}[!htbp]
\centering\small
\caption{The difficulties addressed in \cref{sec:scheme,sec:fill}.}
\label{tab:devices}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.33\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.24\linewidth}@{}}
\toprule
Difficulty & Device & Reference\\
\midrule
Rounding a depth can break a tight length test
 & A grid for all prefix depths, with a saving of at least $3\theta_j/8$ at prefix $j$
 & \cref{lem:grid}\\
Shrinking a strip to its contents can destroy a corner
 & Spans and budgets as lower bounds, difference constraints
 & \cref{sec:guess}\\
An item could be chosen at two destinations
 & All remaining options of an item are offered at one stage
 & \cref{sec:dp-rule}\\
A staircase has unboundedly many steps
 & Only the endpoints of its gaps are stored
 & \cref{def:state,lem:join}\\
A ring may admit no common scan
 & One strip is duplicated and the scan is cut into laps
 & \cref{lem:cycles}\\
The thickness of an item depends on its orientation
 & The longitudinal side is fixed before the strip
 & \cref{sec:two-apps}\\
One step may have to place many items
 & Packets and colors
 & \cref{lem:exchange,lem:compression}\\
Processing by thickness alone leaves many gaps
 & Thin items may wait, one word serves all stages
 & \cref{lem:labels,lem:runs}\\
One stage receives items from many blocks
 & An inner schedule with one delayed block per step
 & \cref{lem:kinds,lem:inner}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The choice of strip, side and container}\label{sec:stripbin}

In the L-and-container packing of Kar et al.~\cite{KKW26}, an item can
compete for an arm and a container, but at most one arm is eligible.
Here even disjoint components can compete for the same item. We distinguish three choices. An item can go to a
container or a strip. In the latter case we must choose both a strip
and a side of the item to run along it. The following table gives the
pair (length, thickness) for each permitted angle.

\begin{center}
\begin{tabular}{c|cc}
angle & horizontal strip & vertical strip\\ \hline
$0^\circ$ & $(w_i,h_i)$ & $(h_i,w_i)$\\
$90^\circ$ & $(h_i,w_i)$ & $(w_i,h_i)$
\end{tabular}
\end{center}
Each row fixes an angle and may give two thicknesses.
Each diagonal fixes a longitudinal side and hence the thickness,
while allowing both strip directions when both angles are permitted.

\Needspace{11\baselineskip}
\begin{definition}[Strip-and-bin instance]\label{def:instance}
We are given strips with spans, budgets and an interaction graph,
a set of \emph{bins} and a set of items. The graph is simple
and bipartite with maximum degree two. All data are rational. Each bin $B$ has capacity
$\capa(B)\ge 0$. Each item $i$ has a profit $p_i\ge 0$ and
two \emph{sides} with positive lengths. It has a set of \emph{strip options},
each specifying a strip and a side. The option $(s,\text{side})$ allows $i$ to be an
entry of $s$ whose length is the length of that side and whose thickness is the
length of the other side. For some bins $B$ the item has a \emph{cost}
$\cost_B(i)\ge 0$.

A \emph{solution} uses each item at most once, either as an entry of a strip
through one of its strip options or in a bin $B$ for which it has a cost. It is
\emph{feasible} if the lists and edge words satisfy~\eqref{eq:feasible} and the
total cost of the items in each bin $B$ is at most $\capa(B)$. Its profit is the
total profit of the items used.
\end{definition}

For the knapsack problem we use the rows of the table permitted by
$O_i$ and the column corresponding to the candidate strip. Each
container gives a bin. For instance, in a horizontal stack the
capacity is its height and the cost of an item is the height it uses.

We may designate an item with a single strip option and no bin
option as a \emph{frame item}. The other items are \emph{ordinary}.
Distinguish the two physical sides by their input axes, even for squares.

\begin{theorem}[Strips and bins]\label{thm:strip}
Fix the numbers $d,m$ of strips and bins, $C\ge1$ and $\delta>0$.
Let $U$ consist of the items for which both physical sides occur as
longitudinal sides among their strip options. Suppose that on each
strip the lengths offered by items in $U$ vary by a factor of at most
$C$. In polynomial time we can find a feasible solution for the full
instance of profit at least $(1-\delta)$ times the optimum.
\end{theorem}

The hypothesis is vacuous if each item offers at most one longitudinal
side. For a layout we take $C=2$ by \cref{def:layout}. A frame
is exempt because it has only one option. We use the bound only in
\cref{cor:side}, where we choose sides before assigning items to strips.

\subsection{Rounding all prefixes of a list}\label{sec:rounding}

For a single L, G\'alvez et al.~\cite[Lemmas~14 and~15]{GGIHKW21}
restrict the row and column endpoints by deletion and shifting.
Huber et al.~\cite[Lemmas~31 and~33]{HJP26} use marking and prefix
rounding for lists of packets. Their proof of Lemma~33 also saves
at least three eighths of the $k$th largest thickness in each
prefix of size at least $k$. We give a direct
formula for the rounded endpoints and use the saving at one end
of a strip to pay for changes at both ends (\cref{clm:inner-margins}).

Rounding up a depth can make a neighboring entry fail its length
test. Rounding it down can leave too little room for the last entry.
We free space by deleting entries of small total profit. We then
round the cumulative depths with nondecreasing errors, so that the
difference of two consecutive rounded depths still accommodates
the intervening item. An entry may reserve a \emph{charge}
$\gamma_i\ge t_i$ in place of $t_i$ in every sum. A \emph{spacer}
uses depth without imposing a length test. Removing spacers and
reducing charges to thicknesses can only decrease margins.

The following marking rule is the order-$k$ path decomposition of
P\'alv\"olgyi and T\'oth~\cite[p.~488]{PT10} applied to points
ordered by position and size. One set of marks serves both uses.

\begin{lemma}[Marking]\label{lem:mark-threshold}
Fix an integer $k\ge2$ and a sequence of objects with sizes and
nonnegative weights. We can mark objects of at most $1/k$ of the
total weight so that every prefix of length at least $k$ has a mark
among its $k$ largest objects. For every threshold exceeded by at
least $k$ objects, the first $k$ exceeding it also contain a mark.
Break size ties consistently.

\end{lemma}
\begin{proof}
If there are fewer than $k$ objects take the empty set. Otherwise
give the first $k$ objects distinct colors. Maintain the $k$ largest
objects of the current prefix. An object entering this set takes
the color of the object it displaces. The displaced object leaves the
set but keeps its color. Leave all other arrivals uncolored. They can never enter later.
Thus the $k$ largest objects of every prefix of size at least $k$
have all $k$ colors.

Stop at the $k$th object exceeding a given threshold, if it exists.
The first $k$ objects above the threshold are precisely the $k$
largest in this prefix. A lightest color class over the entire
sequence therefore meets both requirements and has at most $1/k$
of the total weight.
\end{proof}

\begin{lemma}[Prefix grid]\label{lem:grid}
For integers $k\ge2$, $N\ge1$ and a finite set $\Theta$ of positive
thicknesses, we can construct a common grid for every list of at most
$N$ entries with thicknesses in $\Theta$. In each list we may replace
entries worth at most $1/k$ of its profit by spacers. Every new
prefix endpoint $Q_j=\sum_{h\le j}\gamma_h$, measured from the start of the
list, then belongs to this grid, of size
$(2|\Theta|+2)^{O(k)}N^{O(1)}$. If $\theta_j$ is the $k$th largest thickness in
the first $j$ positions, or zero if $j<k$, the charge $\gamma_j$ and
endpoint $Q_j$ satisfy
\begin{equation}\label{eq:round}
 t_j/2\le\gamma_j\le t_j+\theta_j/8,\qquad
 Q_j\le\sum_{h\le j}t_h-3\theta_j/8 .
\end{equation}
Every retained real entry has charge at least $t_j$.
\end{lemma}
\begin{proof}
Apply \cref{lem:mark-threshold} with thickness as size and profit
as weight. Replace each marked entry by a spacer of provisional
charge $v_i=t_i/2$ and put $v_i=t_i$ elsewhere. Write
$V_j=\sum_{i\le j}v_i$. The marks serve \emph{all} prefixes at
once. In particular, if $j\ge k$, some marked entry in this prefix
had thickness at least $\theta_j$, so $V_j\le\sum_{i\le j}t_i-\theta_j/2$.

To represent $V_j$, keep the $k-1$ largest original thicknesses of
this prefix separately (or all of them if fewer). Let $F_j$ be the
sum of their provisional charges. Then $0\le V_j-F_j\le N\theta_j$,
so we can round the remainder on a grid whose mesh depends on
$\theta_j$. Put $Q_0=0$. For $\theta_j>0$ let
$\Delta_j=\theta_j/(8N)$ and set
\[
 Q_j=F_j+\Delta_j\left(\left\lfloor\frac{V_j-F_j}{\Delta_j}\right\rfloor+j\right).
\]
Otherwise set $\Delta_j=0$ and $Q_j=V_j$. Since the $k$th largest
thickness cannot decrease as the prefix grows, $\Delta_j$ is
nondecreasing. The term $+j$ ensures that
the errors $e_j=Q_j-V_j$ never decrease. Indeed, for $j\ge2$,
\[
   0\le e_{j-1}\le(j-1)\Delta_{j-1}\le(j-1)\Delta_j\le e_j\le j\Delta_j\le\theta_j/8,
\]
and $e_0=e_1=0$ for $V_0=0$. Hence
$\gamma_j=v_j+e_j-e_{j-1}$ lies between $v_j$ and $v_j+\theta_j/8$.
The error consumes at most $\theta_j/8$ of the guaranteed saving $\theta_j/2$, proving
\eqref{eq:round}.

To construct the grid, enumerate the at most $k-1$ terms of $F_j$,
the scale $\theta_j\in\Theta\cup\{0\}$, and an
integer between zero and $8N^2+N$. Each summand belongs to
$\Theta\cup\frac12\Theta$, so the grid
has the claimed size and polynomial bit length for rational data and fixed $k$.
\end{proof}

\paragraph{Why add $j$ before multiplying by the mesh?}
Take $k=2$ and use the upper bound $N=8$ for four unit-profit
entries of thicknesses
$4,1,3,2$. Marking just the first entry meets both requirements of
\cref{lem:mark-threshold}, since it comes first and is the thickest.
Its provisional charge is two. Here $F_j=2$ throughout.
Let $\widetilde Q_j$ be the endpoint obtained by omitting the term
$+j$ in the formula for $Q_j$.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Position $j$ & $1$ & $2$ & $3$ & $4$\\
\midrule
Provisional depth $V_j$ & $2$ & $3$ & $6$ & $8$\\
Mesh $\Delta_j$ & $0$ & $1/64$ & $3/64$ & $3/64$\\
Error $\widetilde Q_j-V_j$ & $0$ & $0$ & $-1/64$ & $0$\\
Error $Q_j-V_j$ & $0$ & $2/64$ & $8/64$ & $12/64$\\
\bottomrule
\end{tabular}
\end{center}
Rounding down leaves only $\widetilde Q_3-\widetilde Q_2=3-1/64$
for an item of thickness three. With the correction the charge is
$Q_3-Q_2=3+6/64$. The prefix through position three, of original
depth $4+1+3=8$, still ends at $Q_3=6+8/64\le8-3\theta_3/8$. The important point is that the error can never
decrease when the mesh changes.

If the original terminal depth is prescribed, restore it by appending
a single spacer to the list, placing it after all earlier steps on
each incident edge. The slack at every earlier prefix is preserved.

\subsection{Finding the layout}\label{sec:guess}

Shrinking a strip to fit its contents might destroy a required
corner. We therefore distinguish the \emph{span and budget} supplied
to \cref{thm:strip} from the dimensions of the \emph{physical
rectangle} used to realize its solution. The former are lower bounds
on the latter. This distinction allows us to round the lists first
and to impose the corner incidences afterwards.
\begin{proof}[Proof of \cref{lem:layout} assuming \cref{thm:strip}]
Take a layout attaining $\OPTlay$, removing empty objects first.
We describe the guesses witnessed by this layout. The algorithm tries
all of them, without knowing the layout or the chosen angles.
Throughout we use the original coordinate units.

There are two points to verify. First, some guess must accommodate
the comparison layout after rounding. Second, \emph{every} accepted
guess must turn a solution of the assignment problem into a packing.
The first point requires control of every prefix of a strip. For
the second we must account for frames that the assignment omits.

\paragraph{Container dimensions.}
For a horizontal container reduce its width to the maximum chosen width.
Apply \cref{lem:grid} to its heights and use the last prefix endpoint
$Q_j$ as its height, where $j$ is the number of items. The surviving items
fit. Handle vertical and singleton containers in the same way, using exact
dimensions for a singleton. This loses at most a $1/k$ fraction in each
stack. In this proof use \cref{lem:grid} with
$k=k_{\rm lay}=\lceil1/\rho\rceil$.\phantomsection\label{nt:klay} In a small-item container of dimensions $a\times b$
round both sides down on a geometric grid of ratio $1+\rho$ starting at the
minimum positive input side and continuing to the larger knapsack dimension.
Each side of a nonempty container is at least the minimum input side. This
preserves the individual fits at parameter $2\rho$, since the relative
side lengths grow by a factor of at most $1+\rho$. The new permitted area
is at least
\[
 (1-4\rho)ab/(1+\rho)^2\ge(1-6\rho)ab .
\]
If needed, remove items in increasing profit per area until they fit.
The old load was at most $(1-2\rho)ab$. Thus before
the last deletion we have removed area less than $4\rho ab$, and the last
deleted area is at most $\rho^2 ab$. The old load exceeded $(1-6\rho)ab$ if
any deletion was needed. By averaging the lost fraction is at most
$(4\rho+\rho^2)/(1-6\rho)<7\rho$. All these losses are relative to disjoint
groups of original items.

\paragraph{Frame and strip dimensions.}
Choose one separating relation, left, right, above or below, for every pair
of containers in a frame. On each axis put an edge from the earlier
to the later container of each pair separated on that axis.
The original coordinates witness acyclicity, since side lengths are
positive. Place the containers as early as the edges allow, starting at
zero. The extent is the maximum sum of rounded lengths along a path,
hence a sum of at most $K$ guessed lengths. It cannot have increased. Substitute these smaller frames
in their old positions in the lists.

A frame can contain most of the profit, so we exclude all frames
from the marking step. Divide each strip list at its frame entries
and apply \cref{lem:grid} to each intervening list of ordinary items,
with $k=k_{\rm lay}$. Start each successive portion at the preceding
rounded end and keep the frame steps exact. By~\eqref{eq:round}
each relative prefix sum weakly decreases, as does the starting depth
of its portion. Each margin in either incident word is such an
absolute prefix sum, so no length test becomes harder.

For each strip $s$ still carrying an item or frame, set
\[
 T_s=\sum_{j\text{ on }s}\gamma_j,\qquad
 L_s=\max_{i\text{ real on }s}\left(\ell_i+\sum_{u\sim s}x_{u,i}\right).
\]
Here real entries include frames, whose charges are exact. Compute
all margins \emph{before} dropping any spacers.
Each prefix coordinate is a sum of at most $K+1$ relative grid
values and $K$ frame dimensions. Each span adds a possible length to at most
two such coordinates. Guess $\lmin_s$ as the smallest retained ordinary
length on the strip, or allow only frame entries if there is none. The
geometric grid has polynomial size in the binary input length,
and $K$ is fixed, so all these candidate sets have polynomial size.
Now remove the spacers from the comparison lists, deleting strips
left empty and their incident words. Keep the guessed bounds unchanged.
This can only decrease margins. The losses so far concern disjoint
groups of items, namely the stacks, the small-item containers and the
portions of strip lists between frames. They total at most
$8\rho\,\OPTlay$.

\paragraph{Locating the objects.}
For the correct guesses the original strip rectangles still work,
since neither required dimension increased. Conversely, a feasible
list on $s$ fits \emph{any} physical strip of span at least $L_s$ and
budget at least $T_s$ satisfying the placement conditions. The proof
of \cref{lem:realize} starts at the outer edge and leaves surplus
depth on the inner side. Extra span only increases the clearance at
the far end of each entry.

Enumerate the incidence graph, orientations, outer sides, frame assignments, the
end used by each adjacency and the separating relations
between objects required to be disjoint. Enforce (P1)--(P3) on
the full strip rectangles and place free containers globally.
Place a frame's containers in its local coordinates, so they move
with its entry. Along either axis, every constraint on object endpoints has
the form $x_v\ge x_u+c$, with a fixed constant $c$. Set the left and bottom
of the knapsack to zero. Use equalities for fixed lengths and shared
vertices, and lower bounds for spans and budgets. For example, if
horizontal $s$ and vertical $u$ share their lower left vertex, identify
the left and bottom coordinates. The right and top coordinates must
satisfy $x_s^+\ge x_u^+$ and $y_u^+\ge y_s^+$ by (P2).
Reject positive cycles. Otherwise longest path distances from an extra
source, translated to give the origin coordinate zero, satisfy the
constraints. This also implements the placement inside each frame. No
optimization over item orientations is involved in this step.

\paragraph{Choosing the contents.}
We use the reduction of containers to generalized assignment
in~\cite[Lemma~9 and Appendix~A]{GGIHKW21}, with eligibility restricted
to the allowed angles. Guess the type of every container. In a
horizontal stack of width $a$ and height $b$, the capacity is $b$
and the cost of $i$ is
\[
        \min\{h_i^o:o\in O_i,\ w_i^o\le a\}.
\]
An empty minimum forbids the assignment. Interchange width and height for a
vertical stack. A singleton has capacity and cost one, with both dimensions
tested. A small-item bin has capacity $(1-4\rho)ab$ and uses area as
cost. Require $w_i^o\le 2\rho a$ and $h_i^o\le 2\rho b$ at the
\emph{same} allowed angle $o$. Record a witnessing angle for each
option. \Cref{lem:shelf} now applies with parameter $2\rho$.

For a strip use the allowed rows of the table in \cref{sec:stripbin}
whose lengths lie in $[\lmin_s,2\lmin_s]$ and whose dimensions meet the
span and budget. If no ordinary length was guessed, admit only frames on that
strip. Each frame gives one extra item with a single prescribed option.

\paragraph{Paying for frames.}
A frame's bins can earn profit even if its strip entry is omitted.
Let $p_{\max}$ be the largest profit of an item that fits alone.
For a nonempty instance, $p_{\max}\le\OPT\le n p_{\max}$, so among
$V=2^j p_{\max}$, $0\le j\le\lceil\log_2 n\rceil$, one guess satisfies
$\OPT\le V<2\OPT$.
Reject frames that cannot fit by themselves in the knapsack. Give each of
the $\Kfr\le K$ frame entries profit $V$.

Use \cref{thm:strip} with $\delta=\xi/(1+2K)$, reducing $\xi$ below one if
needed. Let $P$ be the rounded comparison profit before adding frame
rewards. For the correct guesses the comparison uses every frame, so
its augmented profit is $P+\Kfr V$.

In the computed solution charge each frame once. If its strip entry
is present, subtract its artificial reward $V$. If the entry is absent,
discard the contents of its bins. These contents could be packed
together in this frame alone at the origin, so their profit is at
most $\OPT\le V$. Either way the deduction is at most $V$.
Since $P\le\OPT$ and $\Kfr V\le 2K\OPT$, the returned real profit is at least
\[
      (1-\delta)(P+\Kfr V)-\Kfr V\ge P-\xi\OPT
         \ge (1-8\rho)\OPTlay-\xi\OPT .
\]
The guessed dimensions are sums of boundedly many grid values or
input sides. The difference constraints involve only boundedly many
variables, so the coordinates have polynomial bit length. Return
the best physical packing over all guesses.
\end{proof}

\FloatBarrier

\section{Filling strips and bins}\label{sec:fill}

We prove \cref{thm:strip} for a given strip-and-bin instance and
accuracy $\delta$. Write $d,m$ for the numbers of strips and bins
after converting isolated strips to bins (\cref{sec:bins}).
The layout reduction used the prefix grid with $k_{\rm lay}$.
All uses below take $k$ from \cref{tab:alg-parameters}.

\begin{table}[!htbp]
\centering\small
\caption{Order of the parameter choices. The first two rows
reduce the original problem to \cref{thm:strip}. The remaining
rows apply to that theorem for fixed $d,m,C,\delta$.
The state bounds precede the choice of the grouping accuracy.}
\label{tab:alg-parameters}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.47\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
Quantity & Choice or dependence & Where used\\
\midrule
$\rho,\xi,K$ & $\eps/64,\ \eps/4,\ K(\rho)$ & \cref{thm:geometry,lem:layout}\\
$k_{\rm lay},\delta$ & $\lceil1/\rho\rceil,\ \xi/(1+2K)$ & \cref{sec:guess}\\
\midrule
$k$ & $\max\{2,\lceil12/\delta\rceil\}$ & \cref{sec:bins,sec:bounds}\\
$M$ & $\max\{1,dk^2\}$ intervals per window & \cref{sec:windows}\\
$S_{\rm out},S_{\rm ref},S_{\rm in}$ & Segment bounds from $k,M$ & \cref{sec:bounds}\\
$\Nint$ & $d(2S_{\rm ref}+2)$ elementary intervals suffice & \cref{sec:bounds}\\
$r_{\max}$ & $\max\{2d+m,\Nint+m\}$ destinations suffice & \cref{sec:two-apps,sec:kinds}\\
$\alpha$ & $1/(20k(r_{\max}+1))$ & \cref{lem:compression}\\
\bottomrule
\end{tabular}
\end{table}

The table contains only constants. The number of thickness blocks
and the sizes of the grids may grow with the input. The number of
colors available at one step will be logarithmic.

\Cref{sec:dp-rule} describes the dynamic program for a given order
of offers. \Cref{sec:short,sec:cycles} explain how to fill a
transition when only a short list of choices is available, and
\cref{sec:compress} shows how to obtain such short lists.
\Cref{sec:schedule,sec:dp} then arrange the offers so that both the
number of gaps and the size of each such list stay within the
required bounds.

\subsection{States and transitions for partial staircases}\label{sec:dp-rule}

Discard zero-profit items. To ensure that we use an item at most once, we offer all its
remaining options at the same stage. This may leave gaps in several
interleavings. What information must we retain about a gap?

Take $h_1,v_1,h_3$ in \cref{fig:corner}, leaving $h_2,v_2$ undecided.
The gap runs from $(1,1)$ to $(3,3)$ in \cref{fig:partial}. Any filling between these
points gives $h_3$ the same margin, namely three. We formalize this
observation for gaps on several edges.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.40cm,y=.79cm,font=\small]
\node[anchor=east] at (-.25,1.55) {final order};
\foreach \i/\letter in {0/h_1,1/v_1,2/h_2,3/v_2,4/h_3}{
 \node at ({\i+.5},1.55) {$\letter$};
}
\foreach \y/\txt in {0/{stage 1},-1.05/{stage 2},-2.10/{stage 3}}{
 \node[anchor=east] at (-.25,{\y+.35}) {\txt};
 \foreach \i in {0,...,4}
 \draw[neutraldraw!75,dashed] (\i,\y) rectangle ++(1,.7);
}
\foreach \y in {0,-1.05,-2.10}{
 \foreach \i/\letter/\fc/\dc in {0/h_1/horfill/hordraw,1/v_1/verfill/verdraw,4/h_3/horfill/hordraw}
 \filldraw[fill=\fc,draw=\dc] (\i,\y) rectangle ++(1,.7)
 node[midway] {$\letter$};
}
\foreach \y in {-1.05,-2.10}
 \filldraw[fill=horfill,draw=hordraw] (2,\y) rectangle ++(1,.7) node[midway] {$h_2$};
\filldraw[fill=verfill,draw=verdraw] (3,-2.1) rectangle ++(1,.7) node[midway] {$v_2$};
\node[anchor=west] at (5.22,.35) {$ (1,1)\ \longrightarrow\ (3,3)$};
\node[anchor=west] at (5.22,-.70) {$ (3,1)\ \longrightarrow\ (3,3)$};
\node[anchor=west] at (5.22,-1.75) {no gap};
\node[anchor=west] at (5.22,1.55) {endpoints of the gap};
\end{tikzpicture}
\caption{Filling the corner of \cref{fig:corner} in three
stages, with charges equal to thicknesses. The blank cells form a gap.
Only its endpoints in the two strip depths are recorded. The algorithm
need not know how many positions the gap will contain. The last unit
of vertical-strip padding is omitted.}
\label{fig:partial}
\end{figure}

\subsubsection{Charges, spacers and packets}

Rounding a depth may reserve extra space for an item. Deleting the
item may leave the reserved space unused. Finally, a group of items
may share a single length test. We use the following conventions
to deal with all three possibilities.

\begin{definition}[Charges, spacers, packets]\label{def:charge}
Use a \emph{charge} $\gamma_j\ge0$ in place of $t_j$ in all depth sums
in~\eqref{eq:feasible}, including the margins. A \emph{real entry}
carries an item or a \emph{packet} of items on one strip. Its charge
must cover its thickness and it must pass the length test. A packet is nonempty and
has the maximum length, total thickness and total profit of its items.
A \emph{spacer} carries no item, earns no profit and has no length test.
\end{definition}

Pad each strip to its budget $T_s$ by a final spacer if needed,
appending these spacers after all other entries in each edge word.
Conversely, deleting spacers and reducing real charges to thicknesses
cannot increase any depth sum. Expand each packet consecutively, in the
same order on the list and both incident edges. Each item has the
packet's margins and is at most as long, so the result satisfies
\cref{def:word}. We handle isolated strips as bins (\cref{sec:bins}).

\subsubsection{Corner paths and states}

\begin{definition}[Corner path]\label{def:path}
Read the padded word of edge $\{s,u\}$ from $(0,0)$ to $(T_s,T_u)$,
advancing by each charge along the axis of its strip. This monotone
path is the \emph{corner path}. At the start of a step of $s$, the
$u$-coordinate is its margin towards $u$.
\end{definition}

\begin{definition}[States]\label{def:state}
A state records on each edge a sequence of \emph{breakpoints} from
$(0,0)$ to $(T_s,T_u)$, nondecreasing in both coordinates. Consecutive
points delimit a \emph{segment}, marked filled or unfilled. Its
projection on $s$ is $(y,y']$ for the corresponding coordinates $y,y'$,
and is empty if $y=y'$. The unions of filled projections on $s$ must
agree on both incident edges. The distinct coordinates projected from
all breakpoints on these edges cut the strip into \emph{elementary
intervals}, each entirely filled or entirely unfilled.
\end{definition}

The invariant of \cref{lem:join} is that the two edges use one list
on the filled depths of $s$. No breakpoint on either edge cuts through
an entry, even when a segment has empty projection on $s$
(\cref{fig:state}). The endpoints of a filled segment determine its
effect on all future tests, so we need its word only for traceback.

Each path starts unfilled and ends filled. For a subproblem, the domain on each edge may instead be a
prescribed family of segments. Its projected unions must agree at
both ends of each strip. Retain the endpoints of every prescribed
segment. Inside it retain only boundaries between different statuses.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=0.55]
  \draw[-{Stealth[length=5pt]}] (0,0) -- (11.2,0) node[above right] {\small depth in $s$};
  \draw[-{Stealth[length=5pt]}] (0,0) -- (0,8) node[above] {\small depth in $u$};
  \draw[neutraldraw] (10,0) -- (10,7) -- (0,7);
  \node[below] at (10,-0.02) {\small $T_s$};
  \node[left] at (0,7) {\small $T_u$};
  \fill[neutral] (2,1) rectangle (4.5,4);
  \draw[densely dashed,neutraldraw] (2,1) rectangle (4.5,4);
  \fill[neutral] (7,5) rectangle (10,7);
  \draw[densely dashed,neutraldraw] (7,5) rectangle (10,7);
  \node[] at (3.25,2.5) {\small open};
  \node[] at (8.5,6) {\small open};
  \draw[very thick,hordraw] (0,0) -- (1.2,0) -- (1.2,1) -- (2,1);
  \draw[very thick,hordraw] (4.5,4) -- (6,4) -- (6,5) -- (7,5);
  \draw[thin,neutraldraw,densely dashed] (5.6,3.95)--(5.6,-1.25);
  \draw[neutraldraw,fill=white] (5.6,4) circle (3.1pt);
  \foreach \p in {(0,0),(2,1),(4.5,4),(7,5),(10,7)} \fill \p circle (3.2pt);
  \draw[thick] (0,-1.5) -- (10,-1.5);
  \foreach \x in {0,2,4.5,5.6,7,10} \draw[thick] (\x,-1.3) -- (\x,-1.7);
  \draw[line width=3pt,hordraw] (0,-1.5) -- (2,-1.5);
  \draw[line width=3pt,hordraw] (4.5,-1.5) -- (7,-1.5);
  \node[anchor=west] at (10.4,-1.5) {\small elementary intervals of $s$};
  \node[anchor=west,align=left] at (11.4,4.4)
      {\small breakpoints ($\bullet$)\\[2pt]
       \small filled segments (thick)\\ \small the corner path is fixed\\[2pt]
       \small unfilled segments (shaded)\\ \small a path to be chosen between\\
       \small the two breakpoints};
\end{tikzpicture}
\caption{A state on one edge $\{s,u\}$. Two of the four segments are filled.
The $s$-coordinates of the breakpoints, together with one coordinate that comes
from the other edge of $s$, cut the depths of $s$ into elementary intervals.
The hollow circle marks a boundary between consecutive entries
of $s$ even though the path continues in the same direction.
Thick lines below the path denote filled intervals.}
\label{fig:state}
\end{figure}

\subsubsection{Transitions}

\begin{definition}[Transition]\label{def:transition}
A transition from $\pi$ to $\pi'$ has two parts.
\begin{description}[style=nextline,leftmargin=1.5em,itemsep=3pt]
\item[Refinement.]
Superimpose the breakpoints of $\pi$ and $\pi'$ on each edge.
They must admit a common monotone order. Following Huber et
al.~\cite[Section~5.7]{HJP26}, label each intervening segment by its
status in the two states. Only three pairs are allowed.
\[
\begin{array}{l|ccc}
 & \text{old} & \text{new} & \text{future}\\ \hline
 \text{Source } \pi & \text{filled} & \text{unfilled} & \text{unfilled}\\
 \text{Target } \pi' & \text{filled} & \text{filled} & \text{unfilled}
\end{array}
\]
Within each prescribed segment, merge each maximal unfilled run
in the source row, keeping old segments intact. This must give $\pi$.
In the target row, merge each maximal filled run, keeping future
segments intact. This must give $\pi'$. For each label the unions of
projected depths on a strip must agree on its incident edges.
Additional cuts within new segments are allowed.
\item[Filling.]
Choose one list in each new elementary interval of the refinement,
with charges summing to its length. In each new segment interleave
the two projected lists, concatenating the intervals on each strip
in increasing order. Check each real entry against its charge and
its two margins (one at a path end). Each margin is the opposite
coordinate at the segment start plus the opposite charges preceding
the entry within the segment.
\end{description}
\end{definition}

\paragraph{A transition in \cref{fig:partial}.}
Measure the horizontal strip's depth first. To pass from stage one
to stage two, insert the breakpoint $(3,1)$ into the open segment
from $(1,1)$ to $(3,3)$. The refinement, including the final unit
of padding, is
\[
 (0,0)\xrightarrow{\text{old}}(1,1)
 \xrightarrow{\text{new}}(3,1)
 \xrightarrow{\text{future}}(3,3)
 \xrightarrow{\text{old}}(4,3)
 \xrightarrow{\text{future}}(4,4).
\]
The new segment has horizontal projection $(1,3]$ and empty
vertical projection. Fill it with $h_2$, of thickness two and
length eight. Its margin is one, so $8+1\le10$. The first two
segments now merge, leaving the gap $(3,1)$ to $(3,3)$ before
$h_3$. In stage three, $v_2$ fills this gap with length test
$6+3=9$. Throughout, $h_3$ pays the same three units, even at
stage one when we have yet to choose $v_2$. This independence
is exactly what the joining lemma below establishes.

A zero-charge spacer may retain its position in an interleaving for
purposes of analysis. Before reading off the states one can erase such
steps on both edges, retaining prescribed breakpoints even if they coincide.
A segment with coincident endpoints needs only the empty word.
Erasure cannot increase the number of runs of either status.

\begin{lemma}[Joining fillings]\label{lem:join}
A sequence of transitions from the initial to the final state using
disjoint item sets gives a feasible charged solution of profit equal
to the sum of its filling profits. The same assertion holds within
prescribed segments, with their absolute starting coordinates.
\end{lemma}
\begin{proof}
Retain the actual words in the proof. Inductively, filled depths on
a strip carry one common ordered list, no recorded coordinate cuts
the interior of an entry, and every filled segment interleaves
exactly the entries in its projections. These assertions hold initially.

Every added breakpoint subdivides a previously unfilled segment.
If the segment has zero projection on $s$, the projected coordinate
is an old boundary. Otherwise the new coordinate is either a boundary
or lies inside a depth interval unfilled on \emph{all} edges at $s$.
In either case it cannot split an old entry on the opposite edge.
For the new entries, cut at the projected breakpoints of both edges.
Choosing a single list per elementary interval enforces the
invariant on both edges at once. Merging adjacent filled segments
concatenates their words and only removes boundaries.

Within each prescribed segment start at its fixed coordinates and add
the charges in the final word. The interval sums guarantee that every
historical segment starts at its recorded coordinates. The internal
word is unchanged. Thus every test made on insertion used exactly
the final margins, including the contributions of gaps filled later.
Disjointness gives additivity of profit.
\end{proof}

\subsubsection{The table}

For now fix the sequence of offers, with no item eligible at two
different steps. Write $\DP[\pi,\mathbf z]$ for the largest profit
reaching state $\pi$ with bin loads $\mathbf z$. Include the step
index in $\pi$. Initialize the empty state with zero loads to value
zero and all other entries to $-\infty$. For a
transition with profit $p$ and load increments $\mathbf c$ use
\begin{equation}\label{eq:update}
 \DP[\pi',\mathbf z+\mathbf c]\gets
 \max\{\DP[\pi',\mathbf z+\mathbf c],\ \DP[\pi,\mathbf z]+p\}.
\end{equation}
For example, with unit profits on the five items of \cref{fig:partial}
and no bin assignments, the transition inserting $h_2$ extends a
history of value three to one of value four. If the same transition
also assigns a distinct item of profit five and rounded cost two to
a bin, it supplies a candidate of value nine with the corresponding
load increased by two, provided the bin has room.

Take the best final value and follow stored predecessors.
By \cref{lem:join}, histories reaching the same state and loads
admit exactly the same geometric continuations. When we also choose
the offers, we include enough information in $\pi$ to determine
the available items (\cref{tab:tables}). This preserves the same
recurrence.

\subsubsection{Bin loads}\label{sec:bins}

We adapt the scaled loads and exceptional-item guesses
of~\cite[Appendix~A]{GGIHKW21}. Here the same loads must be
passed between two tables.

Let $n$ bound the number of items in the strip-and-bin instance,
including artificial items. Replace every isolated strip by a bin
of capacity $T_s$. For each item take the least thickness among its options
of length at most $L_s$ there and save a witnessing option. If none
qualifies, the item is ineligible there. This conversion leaves
$d+m$ unchanged.

Fix an optimum, the \emph{comparison solution}. For each bin $B$ guess
its $k$ most costly occupants in that solution, or all occupants if
fewer. There are $O((n+1)^k)$ guesses per bin. Require disjointness,
eligibility and capacity. For fewer than $k$, fix all guesses in $B$
and close it. Otherwise discard a least profitable guessed item and
fix the other $k-1$ in $B$. This loses at most $1/k$ of the comparison
profit in $B$. Remove all guessed items from further choices, adding
the profit of fixed items back at the end.

Let $\cmin_B$ be the smallest guessed cost in an open bin. Delete
remaining options there of cost above $\cmin_B$. This preserves all
remaining comparison choices. For $\cmin_B=0$ the additional load
is zero. Otherwise an assignment of cost $a$ to $B$ increments the
stored integer load by $\lceil na/\cmin_B\rceil$. Compare the resulting
load, in units of $\cmin_B/n$, with the exact residual capacity.
Round each addition once. The outer table inherits the inner table's
rounded loads directly.

Each nonempty addition uses a fresh item, so the total rounding
error is at most $n(\cmin_B/n)=\cmin_B$. The discarded item freed
at least this much capacity. This remains true after any regrouping
that does not increase the comparison cost in the bin.
The true additional cost is at most $n\cmin_B$ on any path.
Thus each bin has at most $n^2+n+1$ possible integer loads.
If only bins remain, use~\eqref{eq:update} one item at a time.

\subsection{Filling a transition on a path}\label{sec:short}

A transition specifies where the new portions start and end. Its
interleavings and the entries occupying them are still unknown.
We first guess the order of the strip names in each new portion.
On a path these orders admit a common scan, so we can choose an entry
when we reach its position and check both its margins immediately.

\subsubsection{The input to a transition}\label{sec:shape}

Fix a refinement in \cref{def:transition} with boundedly many segments
and a fixed number $d$ of strips. Put $\nu=O(\log(2n))$. A filling
problem has three further inputs.
\begin{itemize}
\item \emph{Grid.} Each strip has a grid of at most $G$ rational depths
including zero and all prescribed coordinates on it. Both $G$ and the
encoding lengths are polynomial.
\item \emph{Palette.} A \emph{palette} contains at most $\nu$ colors
with disjoint item sets. A color offers a packet or a set of
alternative single items on one strip. It may be used at most once,
for its packet or one alternative, in an eligible new elementary
interval.
\item \emph{Positions.} Allow at most $\nu$ \emph{positions} in total,
including spacers. Within each new elementary interval $(a,b]$ give
the positions successive nondecreasing grid endpoints from initial
depth $a$ to final depth $b$. Differences are the charges. A
zero-charge spacer keeps its assigned interval and order until the
scan ends.
\end{itemize}
We use color coding~\cite{AYZ95}, as in the corridor algorithm
of G\'alvez et al.~\cite[Section~5]{GGKRW21}. Our bound is logarithmic
in the number of items, independently of the side lengths.

\subsubsection{Merging the words}

\begin{lemma}[Paths]\label{lem:paths}
Fix the number $d$ of strips and the segment bound of
\cref{sec:shape}. For $\nu=O(\log(2n))$ and polynomial grid size
$G$, a maximum-profit filling on a union of paths can be found
in polynomial time, or infeasibility detected.
\end{lemma}
\begin{proof}
\emph{Shape.}
Guess a positive number of positions in each new elementary interval,
at most $\nu$ in total. Number them in strip order. Leave their
identities and endpoint coordinates undecided. In each new
segment guess a binary word specifying the advancing strip at each
step. For each strip require its multiplicity to equal the sum of
the counts in the projected intervals, zero for empty projection.
The word now specifies the positions in order. Since each position
occurs at most twice, there are at most
$(\nu+1)^{O(1)}2^{2\nu}$ such shapes.

\emph{Scan.}
On every edge concatenate just the new segment words in order,
retaining their segment indices. The two edges at a strip see the
same subsequence of positions by agreement of new projections.
Start at one end and attach each next word
by inserting the new strip's positions in the specified gaps of
the common subsequence. If that subsequence is empty, append the
word. This insertion preserves the order of all positions already
present, so induction along the path gives a scan inducing every
edge word. For a single list use its own order. The scan depends
only on the shape.

\emph{Table.}
At each scan prefix retain the best profit for the subset of used
colors and the last endpoint $y_s$ read on each strip, initially
zero. At a position on $s$ in $(a,b]$, set $y=a$ at its first
position and $y=y_s$ otherwise. Try each grid endpoint $y'\in[y,b]$,
requiring $y'=b$ at the last position. Take a spacer, or choose an
entry $i$ of an unused eligible color satisfying
\begin{equation}\label{eq:scan-test}
 t_i\le y'-y,\qquad
 \ell_i+\sum_{u\sim s}\max\{q_u,y_u\}\le L_s .
\end{equation}
Here $q_u$ is the $u$-coordinate at the start of the original
segment containing this position on edge $\{s,u\}$. If no position
of $u$ has been read in this segment, $y_u\le q_u$. Otherwise $y_u$
is the endpoint of its last preceding position in the segment.
Thus the maximum is the exact margin even across skipped gaps.
The reset to $a$ acts only when reading the first position of its
interval. For instance, when inserting $h_2$ alone in the preceding
example, the scan has seen no vertical position. Its vertical reading
is zero, but the segment starts at vertical depth one. The maximum
in~\eqref{eq:scan-test} correctly charges one unit.

Set $y_s=y'$, adding profit and marking the color for a real choice.
No earlier coordinate is needed again, since on each edge all
positions of the other strip already scanned form a prefix.
Each successful scan gives
a valid filling, and any filling of this shape can follow the scan
since every edge projection is preserved. Process components in turn,
carrying profit and the used subset. There are at most $2^\nu G^d$
states per prefix and polynomially many choices per state.
\end{proof}

\subsection{Synchronizing the two copies of a strip}\label{sec:cycles}

When the interaction graph is a union of paths,
\cref{lem:paths} already supplies the filling procedure needed
in \cref{sec:two-tables}. Only cycles incur the additional loss
in this section.

The ring in \cref{fig:ring} has no common scan. Duplicating strip
$A$ opens it into a path, but the two copies must choose the same
item and endpoint at each position. Agreement on total depth alone
would let them use different items. We split the scan into
\emph{laps} so that each position of $A$ occurs in two consecutive
laps. At a boundary we therefore need to reconcile just one list.
Replacing a few such lists by spacers lets us pass only depths and
used colors across the resulting cuts.

\begin{lemma}[Cycles]\label{lem:cycles}
Under the bounds of \cref{lem:paths}, fix an integer $k\ge2$.
On a union of paths and cycles we can find in polynomial time a
filling of profit at least $(1-1/k)$ times the optimum or detect
infeasibility.
\end{lemma}
\begin{proof}
Guess a shape as in \cref{lem:paths}. On each cycle duplicate a strip
$A$, placing one copy at each end of the resulting path. Merge the
words into a scan before making any choices. The copies have the
same ordered positions. We must assign each pair identical entries
and endpoints, using profit and color only once.

\emph{1. Pairing the occurrences.}
Split the scan wherever the two copies have read the same number
of positions. A part in which neither advances forms one lap.
In any other part the difference of the counts has constant strict
sign at interior boundaries, since a step changes it by at most one.
Call the copies $A^+$ (leader) and $A^-$ (trailer) within this part.

End lap one just before the first advance of $A^-$. End each later
lap when $A^-$ first reaches the count held by $A^+$ at the previous
boundary. Each target strictly exceeds the trailing count and is
attained by the end of the part. With $n_0$ the common initial count
and $n_j$ the leading count after lap $j$, the count pairs are
$(n_j,n_{j-1})$ for $1\le j\le\Lambda$, where $\Lambda$ is the
number of laps in the part and
\[
 n_0<n_1<\cdots<n_{\Lambda-1}=n_\Lambda .
\]
Thus the positions $A_j$ with indices in $(n_{j-1},n_j]$, $1\le j<\Lambda$,
occur on $A^+$ in lap $j$ and on $A^-$ in lap $j+1$.
Indeed, equality of counts ends the part, so only the last lap
can repeat a leading count. No position has just one occurrence
in the part.

\emph{Example.}
Take the whole ring of \cref{fig:ring} as one transition, with
unit charges. The following scan induces the four given words
after we identify the copies. Here $a_i^+$ and $a_i^-$ denote
the two occurrences of position $i$ on $A$.
\begin{center}
\small
\begin{tabular}{@{}clcc@{}}
\toprule
Lap & Positions in scan order & Final counts $(+,-)$ & Leading list\\
\midrule
1 & $a_1^+\ b_1\ c_1\ d_1\ a_2^+$        & $(2,0)$ & $A_1=(a_1,a_2)$\\
2 & $a_1^-\ b_2\ c_2\ d_2\ a_3^+\ a_2^-$ & $(3,2)$ & $A_2=(a_3)$\\
3 & $b_3\ c_3\ d_3\ a_3^-$                & $(3,3)$ & empty\\
\bottomrule
\end{tabular}
\end{center}
For example, $a_2^+$ follows $b_1$ and precedes $b_2$ on the
first edge, whereas $a_2^-$ follows $d_2$ on the last edge.
They describe one row whose length test is $7+1+2=10$.
We must use precisely the same row at both occurrences.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.67cm,y=0.92cm,
  block/.style={rectangle,draw=neutraldraw,fill=neutral,rounded corners=2pt,
    minimum width=10mm,minimum height=5.6mm,inner sep=1pt},
  copied/.style={block,draw=hordraw,fill=horfill}]
  \foreach \j in {1,2,3} \node[anchor=east] at (-0.49,{1-\j}) {\small lap $\j$};
  \foreach \c/\t in {0/$A^{+}$,1/$B$,2/$C$,3/$D$,4/$A^{-}$}
    \node at (\c,0.75) {\small \t};
  \draw[neutraldraw] (0,0)--(3,0) (0,-1)--(4,-1) (1,-2)--(4,-2);
  \foreach \j in {1,2,3} {
    \node[block] at (1,{1-\j}) {$B_{\j}$};
    \node[block] at (2,{1-\j}) {$C_{\j}$};
    \node[block] at (3,{1-\j}) {$D_{\j}$};
  }
  \foreach \j in {1,2} {
    \node[copied] (p\j) at (0,{1-\j}) {$A_{\j}$};
    \node[copied] (m\j) at (4,{-\j}) {$A_{\j}$};
    \draw[densely dashed,hordraw,thick] (p\j.south)
        -- (0,{0.5-\j}) -- (4,{0.5-\j}) -- (m\j.north);
  }
  \node[] at (4,0) {--};
  \node[] at (0,-2) {--};
  \draw[thick] (.85,-1.65)--(1,-1.35) (1,-1.65)--(1.15,-1.35);
  \node[fill=white,inner xsep=3pt,inner ysep=.3pt,font=\scriptsize] at (2.20,-1.5)
    {cut\quad $z^-=2\ \to\ z^+=3$};
\end{tikzpicture}
\caption{Opening the ring of \cref{fig:ring} at strip $A$.
Each row is a lap of the scan, with $B_j=(b_j)$ and similarly for $C,D$.
Dashed lines pair the copies of $A_1=(a_1,a_2)$ and $A_2=(a_3)$.
The cut crosses $A_2$, whose two copies run from depth two to three.
Identifying the paired lists gives the path
$B_3,C_3,D_3,A_2,B_2,C_2,D_2,A_1,B_1,C_1,D_1$.}

\label{fig:laps}
\end{figure}

\emph{2. A path of lists.}
Use a separate vertex for each strip in each lap. A lap cuts a
consecutive subword from each edge word. At an internal strip the
two subwords use the same consecutive list of positions. Thus each
lap gives a path of lists, with $A_j$ and $A_{j-1}$ at the ends
of lap $j$ and missing lists empty. Identify the two vertices for
each $A_j$. Each identification joins consecutive paths end to end
(\cref{fig:laps}). Every other position occurs just once.

The resulting path may have $\Theta(\nu)$ vertices. Keeping a depth
per vertex as in \cref{lem:paths} would give a factor
$G^{\Theta(\nu)}$, which need not be polynomial. We cut this path
at some of the identified vertices.

\emph{3. Replacing lists at cuts.}
Apply the shifting strategy of Hochbaum and Maass~\cite{HM85}
to the lap indices. Try one common residue modulo $k$ for all cycles and parts, numbering
laps anew in each part. For each $j$ in the residue, $1\le j<\Lambda$,
replace $A_j$ on both copies by spacers and cut after lap $j$.
In any fixed optimum each position on a duplicated strip belongs
to just one $A_j$, counting the pair once. Summing the losses over
the $k$ residues therefore gives at most the optimum profit.
Some residue loses at most a $1/k$ fraction. Each group between
cuts has at most $k$ laps. In the example with unit profits and
$k=2$, the even residue empties only $A_2$. At the cut in \cref{fig:laps} the trailer has depth two and
the leader depth three. The leader in lap two and the trailer in
lap three replace $a_3$ by the same spacer from two to three.
Eleven of the twelve items remain.

To see why deletion works, consider an elementary interval $(a,b]$.
Keep each surviving endpoint fixed. At each emptied position use
a spacer ending at the preceding \emph{new} endpoint, starting at
$a$ for the first position of the interval. The last position of
the interval always ends at $b$, even if emptied. By induction in
list order no endpoint increases. Thus every surviving charge is
at least its old value, and every margin is at most its old value.
The rule also works when a cut list begins or ends inside an
interval. Given its incoming depth and the interval boundaries in
the shape, both copies reproduce every spacer endpoint.

\emph{4. The group table.}
At a cut the table retains the best profit for the vector of depths
on the opened path and the subset of colors used. These depths
include one for each copy of $A$. All other choices for a group
can be forgotten once its output has been checked.

Within a group guess the last endpoint of each strip at every lap
boundary, including the two ends of the group. Use zero
before its first occurrence in the scan. Empty portions leave this
coordinate unchanged. All coordinates refer to the last position
\emph{before} any reset for the next interval.

At a cut after lap $j$, let the trailer and leader have depths
$z^-,z^+$ respectively. Their counts are $n_{j-1},n_j$.
The two occurrences of the emptied list $A_j$ must agree as follows.
\[
\begin{array}{c|cc}
   &\text{incoming depth}&\text{outgoing depth}\\ \hline
 A^+\text{ in lap }j   &z^-&z^+\\
 A^-\text{ in lap }j+1 &z^-&z^+
\end{array}
\]
The cut already fixes the upper right and lower left entries. Check
the upper left in the first group and the lower right in the next.
The spacer rule now enforces agreement throughout $A_j$. At a
boundary between parts the counts agree, so just require equal
depths and allow the leader to change.

\emph{Filling one group.}

Check the spacer rule and both endpoints of every emptied occurrence.
For each remaining pair $A_j$ within the group require equal incoming
coordinates and equal outgoing coordinates, then identify its positions
one by one. Removing fixed and empty lists leaves paths with $O(kd)$
vertices in total. Scan these as in \cref{lem:paths}, starting each
list at its guessed input and checking its output. At an identified
position choose the entry and endpoint once, testing both incident
edges. Use the original interval indices for resets, final endpoints
and eligibility. Carry one set of used colors through all paths.

To verify a margin against $u$, let $r$ count its preceding positions
in the edge word restricted to this lap. In~\eqref{eq:scan-test} use
the original $q_u$ and take $y_u$ to be the incoming coordinate for
$r=0$, or the endpoint of position $r$ of this occurrence otherwise.
Fixed lists supply these readings directly. For free lists the merged scan preserves each restricted word.
The guessed input already accounts for all earlier laps, which form
a prefix on this edge. Thus the test reads exactly the original
margin, even across a lap boundary. The group scan can visit laps
out of order.

\emph{Joining groups.}
Match the output of each group to the input of the next. Successive
restrictions concatenate to each original edge word. Matching depths ensure consistent
charges on all strips, and the two copies agree position by position
by identification or the spacer rule. A boundary between parts has
equal counts, so it separates the same two positions on both copies.
Each real choice is credited once and consumes its color once.
Conversely, for a best residue the modified optimum supplies every
boundary guess and choice of a successful computation. Thus maximization over shapes and residues
gives the stated guarantee.

After duplication there are at most $2\nu$ scan positions. Process
$O(\nu+1)$ groups, passing the subset and profit across components
and using \cref{lem:paths} for path components. For each shape and
residue the guesses and states per group number at most
$2^{O(\nu)}G^{O(kd)}$, with polynomial work per choice. Endpoints
are grid values, tests involve only boundedly many such values, and
profits sum over distinct items. Hence exact rational arithmetic
uses polynomial bit length.
\end{proof}

\subsection{Grouping items by profit}\label{sec:compress}

We group items twice. First we must fix the thickness of each item
without trying all choices of longitudinal sides. Later we must
represent a whole pool of items by logarithmically many positions
and colors in a transition (\cref{lem:paths,lem:cycles}). Both
operations can change the items assigned to a strip. How can we
certify that the replacements fit before we know either staircase?

For a single L one can sort rows by width and columns by
height~\cite[Section~4]{GGIHKW21}. For exchanges on a whole list
or a sublist, compare~\cite[Lemmas~12 and~27]{HJP26}. Imagine
reading the two corners of a row strip together. Whenever a column
reduces the remaining length to $z$, every row longer than $z$
must already have appeared. The column must therefore allow for
the total thickness of all such rows. This gives one quantity to
compare at each threshold, regardless of which corner we read.

Consider the corner in \cref{fig:corner}.
Two $8\times1$ rows can occupy the position of $h_2$ as one
packet of length eight and thickness two. Now try grouping
$h_2$ and $h_3$ instead. Their packet would have length eight
and thickness three. After $v_2$ only seven units of length
remain, so the whole packet would have to precede $v_2$.
Together with $h_1$ it would use depth four, and $v_2$ can
afford only three. The test at $z=7$ detects precisely this
obstruction.

\begin{lemma}[Exchange]\label{lem:exchange}
Let $X$ be the real entries in a consecutive portion of a feasible
list. A collection $Y$ of new entries can replace them if, for every
$z\ge0$,
\begin{equation}\label{eq:tail}
  \sum_{i\in Y:\,\ell_i>z}t_i \ \le\
  \sum_{i\in X:\,\ell_i>z}t_i .
\end{equation}
We can order $Y$ by nonincreasing length and charge each entry its
thickness. On each edge we keep the two endpoints of the portion
fixed and no outside length test becomes harder.
\end{lemma}
\begin{proof}
Merge the two incident words along the common list. In each gap
of that list concatenate the neighbor steps from the two words in
either order, preserving each sequence. This merge is local to the
strip and works even on a cycle. If there is only one incident word,
use it directly.

Cut immediately before the first and after the last step of the
portion in this merge. Keep the margins at the first cut. Between
the cuts the neighbor steps divide the word into gaps, including
the two end gaps. The length available in a gap is the span less
the cumulative charges of both neighbors. These lengths are
nonincreasing. The first gap can thus accommodate the longest entry
of $X$ when $X$ is nonempty. By~\eqref{eq:tail} at that length, no
entry of $Y$ is longer. If $X$ is empty,~\eqref{eq:tail} at zero
forces $Y$ to be empty.

Place each new entry in its \emph{last} feasible gap. Within each gap
sort by nonincreasing length. Since a longer entry fits in a subset
of the gaps available to a shorter one, the replacement is sorted.
Consider a neighbor step after which the available length is $z$.
The new entries preceding this step are precisely those longer
than $z$. All old entries that long had to precede it too. Thus
the depth read at this step, measured from the start of the portion,
is at most the old depth by~\eqref{eq:tail}, since each old charge
covered its thickness. If $z<0$, use the inequality at zero.

By the same inequality at zero, the new entries fit in the original
total depth. Restore any slack with a final spacer, after all neighbor
steps in the part, even if no real entries remain. Project the merged
word back onto its edges. Both cuts retain their coordinates on
each edge. The projections use the same list because we placed
each new entry just once in the merge. For several exchanges
we may use temporary copies in succession, identifying them with the
input items once the final assignments are disjoint.
\end{proof}

For example, take a strip of span ten. Each neighbor advances once
by two units, first on the left and then on the right. The table
lists pairs of length and thickness.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Available length & $10$ & $8$ & $6$\\
\midrule
Original entries $X$ & $(10,1)$ & $(8,2)$ & $(6,1)$\\
Replacement $Y$      & $(9,1)$  & $(8,1)$ & $(6,2)$\\
\bottomrule
\end{tabular}
\end{center}
Both lists have depth four. The left neighbor sees depth one
in either case, and the right neighbor sees depth two in place of
three. An entry $(9,2)$ alone would require two units before the first
advance. It fails~\eqref{eq:tail} at $z=8$ despite using only half
the original depth.

\begin{corollary}[Sorting]\label{cor:sort}
The real entries of a strip can be ordered by nonincreasing length.
\end{corollary}
\begin{proof}
Take $Y=X$ in \cref{lem:exchange}.
\end{proof}

\subsubsection{One grouping lemma for two purposes}

The packet lemma of Huber et al.~\cite[Lemma~28]{HJP26} also
preserves~\eqref{eq:tail} but allows a small increase in each bin
load. We require that no bin load increase, even when an item's
costs in different bins are unrelated.

Each destination, a list or a bin, orders its eligible
positive-profit items by increasing \emph{key}. On a list the key is the length, and in a bin it is the
cost divided by the profit. A \emph{profit tail} at $z$ is the
total profit assigned there at keys strictly above $z$. Controlling
these tails serves both purposes. In a bin their integral over
$z\ge0$ is exactly the cost. On a list we first group items of
nearly equal profit per unit thickness. Within a group, a small
saving in the profit tails then implies~\eqref{eq:tail}. An item
may use several lists, so the grouping must respect its density
on every eligible list.

Let $n\ge1$ bound the total number of items, even when we work
with a smaller pool. The number $r$ of destinations is fixed.
In the first application
a list specifies a strip and a side. In the second it specifies an
interval of a strip. In both cases an item has at most one option
per destination. Ignore items of zero profit and items with no
destination. With no destinations the empty choice suffices.

For an item $i$ eligible on list $s$, write $\ell_{is}$ and $t_{is}$
for its length and thickness there. Its \emph{rounded density record}
consists of its set of eligible destinations and, for each eligible list
$s$, the integer $a$ satisfying
\[
        (1+\alpha)^a\le p_i/t_{is}<(1+\alpha)^{a+1}.
\]
Bins require no density class. We take $1/\alpha$ integral. For fixed
$\alpha$ the exponents have magnitude linear in the bit length of
the input, so all comparisons can use exact rational arithmetic.

\phantomsection\label{nt:description}%
A \emph{description} gives a fixed set of items for each bin and a
palette of colors. Each color belongs to one list and offers either
one packet or a set of alternative single items. The supports of the
colors and the bin sets are pairwise disjoint. A choice takes all
bin sets and at most one offer per color. A \emph{reference assignment}
uses each item at most once, at an eligible destination. Only the proof
has access to this assignment.

\Needspace{10\baselineskip}
\begin{lemma}[Compression]\label{lem:compression}
Fix the number $r\ge1$ of destinations and $0<\alpha\le1/10$
with $1/\alpha$ integral. Suppose every profit range of ratio
$n/\alpha$ contains items of at most $C_{\rm rec}\log(2n)$ distinct rounded
density records, for a fixed constant $C_{\rm rec}$. In polynomial
time we can enumerate a family of descriptions with $O(\log(2n))$
colors each, such that for any reference assignment of profit $P_0$
some description admits a choice that
\begin{enumerate}
\item keeps at least $(1-20(r+1)\alpha)P_0$,
\item does not increase the cost in any bin, and
\item satisfies~\eqref{eq:tail} separately on every list, using packet lengths on the left.
\end{enumerate}
The degree of the polynomial and the constant in the color bound
depend only on $r,\alpha,C_{\rm rec}$.
\end{lemma}

\noindent Readers interested in the applications can proceed to
\cref{sec:two-apps}. The proof must reconcile two requirements.
An item may occur in several orders but can serve only one
destination. Also, replacing several items by a packet of their
maximum length can increase the thickness above some threshold.

We handle high-profit items individually. Within each remaining
record we cut each order into slices of nearly equal profit.
Allocating items at the \emph{intersections} of the slices prevents
double use. Each slice at a destination then gives one packet.
At any threshold only the slice straddling it can introduce excess
profit. Deleting one suffix of packets pays for this excess at
\emph{all} thresholds simultaneously.

\begin{proof}
\claimsfor{lem:compression}
Fix a reference assignment of profit $P_0$. We describe the
enumeration and follow the guesses corresponding to this assignment.
Break ties by fixed orders throughout.

\Needspace{9\baselineskip}
The parameters below are listed in the order of their choice.\phantomsection\label{nt:compression}
\begin{center}\small
\begin{tabular}{@{}lp{.7\linewidth}@{}}
\toprule
$P$ & A guess with $P_0\le P\le(1+\alpha)P_0$\\
$D$ & The number of records among the items with profits in $[\alpha P/n,P]$\\
$F=r(1+1/\alpha)^r$ & A bound on the number of allocations per record\\
$J=DF/\alpha$,\ \ $p_*=P/J$ & Upper bound on the number of high-profit items in the reference assignment, and the profit threshold\\
$P_g^+$,\ \ $\sigma_g=\alpha P_g^+$ & The budget of record $g$ and its slice size\\
\bottomrule
\end{tabular}
\end{center}

Include the empty description, which suffices if $P_0=0$.
Otherwise guess the largest individual profit $p$ in the reference
assignment. Since $p\le P_0\le np$, trying $p(1+\alpha)^j$ for
$j=0,1,\ldots$ up to the first multiplier at least $n$ gives a guess
\[
                    P_0\le P\le (1+\alpha)P_0 .
\]
Keep only items with profits in $[\alpha P/n,P]$. This discards no
reference item at the upper end and loses at most $\alpha P$ at the
lower end.

Let $D$ be the number of remaining records. If there are none, use
the empty description. Otherwise put
\[
 F=r(1+1/\alpha)^r,\qquad J=DF/\alpha,\qquad p_*=P/J .
\]
Call the remaining items of profit at most $p_*$ \emph{low}
and the others \emph{high}. The choice of $p_*$ allows us to lose
one low item per allocation in \cref{clm:comp-slices}, at a total
cost of at most $DFp_*=\alpha P$.

\begin{auxclaim}[High profits]\label{clm:comp-high}
We can enumerate descriptions with at most $J$ colors each so
that, among the high items, some choice keeps the reference list
entries and loses at most $\alpha P$ in profit across all bins
without increasing any bin cost.
\end{auxclaim}
\begin{claimproof}
The reference uses at most $J$ high items, since each is worth
more than $P/J$ and $P_0\le P$. Put $q=\min\{J,n\}$.
By deterministic color coding
\cite[Section~4]{AYZ95} we can enumerate a family of $q$-colorings
such that every set of at most $q$ items is colored injectively in
some member. This takes $2^{O(q)}n^{O(1)}$ time~\cite{NSS95}.
Consider a coloring separating the high reference items. Guess a
destination for each color, allowing unused colors. There are
$(r+1)^q$ choices.

For a list color offer all eligible high items of that color,
rejecting an empty offer. The reference item remains an option
under the correct guess. For a bin color
guess the reference item's profit rounded down to a multiple of
$\alpha P/J$. Fix a cheapest eligible high item of that color
meeting this lower bound. Reject the guess if none exists. The
correct guess cannot increase cost and loses at most $\alpha P/J$
per color, hence at most $\alpha P$ in all. The integer multiples
sum to at most $J/\alpha$, so there are at most
$\binom{J/\alpha+q}{q}=2^{O_\alpha(J)}$ vectors to try. Distinct
colors have disjoint supports, including the items fixed in bins.
\end{claimproof}

Set aside all high items, including unused alternatives. We can now
work independently within each record, considering only low items.
Let $P_g$ be the profit of all low reference items of record $g$
over all destinations. Guess the upper bound
\[
 P_g^+=\frac{\alpha P}{D}\left\lceil\frac{D P_g}{\alpha P}\right\rceil .
\]
The ceilings sum to at most $D/\alpha+D$. Thus there are
$2^{O_\alpha(D)}$ vectors to try, with $\sum_g P_g^+\le(1+\alpha)P$.
Skip records with zero budget.

Fix a record $g$ with $P_g^+>0$. All its low items have the same
eligible destinations. At each one we use the key order defined
above, restricted to \emph{all} low items of this record, including
those unused by the reference. Set the slice size to
$\sigma_g=\alpha P_g^+$. Each low item is worth at most $\sigma_g$, since
\[
 p_*=\frac{\alpha P}{DF}
       \le\frac{\alpha^2P}{D}\le \sigma_g .
\]

At each destination keep the shortest prefix worth at least $P_g^+$,
or the entire order if it is worth less. These prefixes determine
the slices used in \cref{clm:comp-slices}.

\begin{auxclaim}[Restricting the orders]\label{clm:comp-prefix}
We can restrict the reference assignment of record $g$ to these
prefixes without increasing any profit tail, at a loss of at most
$rp_*$.
\end{auxclaim}
\begin{claimproof}
Process the destinations in turn. Remove from the current destination
all its assigned items of this record outside its prefix, of total
profit $L$. If $L>0$, the prefix is worth at least $P_g^+$. The
profit still assigned anywhere in this record is at most $P_g^+-L$,
so unused items in the prefix are worth at least $L$. Take them in
order, stopping before the first item that would exceed $L$. The
shortfall is at most $p_*$. Every replacement has key at most
that of every removed item. Thus whenever a replacement exceeds a
threshold, all removed items exceeded it and their total profit
covers all replacements. Earlier destinations keep their items
throughout. Summing over the destinations gives the bound.
\end{claimproof}

Only the analysis uses the modified assignment. To describe the
enumeration, give an item preceded by profit $x$ in a prefix the
slice number
$1+\lfloor x/\sigma_g\rfloor$ in that order. Since $x<P_g^+$, the positive
numbers range from $1$ to $1/\alpha$. A slice has profit at most
$\sigma_g+p_*\le2\sigma_g$, accounting for its last item. Give an item slice number
zero outside the prefix and at ineligible destinations. Group the
items by their vectors of $r$ slice numbers. Every member of a group
can serve any destination with positive slice number.

For example, let $S_1,S_2$ be two slices in one list order and
$S'_1,S'_2$ two slices in a bin order. These submatrices give the
available profit and one possible split into (list, bin) profits,
in units of $\sigma_g/10$.
\[
 \begin{array}{c|rr}
       & S'_1 & S'_2\\ \hline
 S_1   & 7 & 3\\
 S_2   & 3 & 7
 \end{array}
 \qquad\qquad
 \begin{array}{c|cc}
       & S'_1 & S'_2\\ \hline
 S_1   & (3,4) & (3,0)\\
 S_2   & (0,3) & (0,7)
 \end{array}
\]
Choosing six units from $S_1$ and seven from $S'_1$ independently
could use the same items twice. The split of their intersection
reserves three units for the list and four for the bin. In the
algorithm we need only approximate these splits.

\begin{auxclaim}[Intersections of slices]\label{clm:comp-slices}
Among the at most $(2F+1)^F$ assignments of whole items we
enumerate for record $g$, one loses at most $\sigma_g+Fp_*$ relative to
the modified reference and does not increase the profit assigned
to any slice at any destination.
\end{auxclaim}
\begin{claimproof}
For each group and each destination with a positive slice number,
guess the profit sent there by the modified reference, rounded down
to a multiple of $\sigma_g/F$. There are at most $r(1+1/\alpha)^r=F$
targets per record. Each admits at most $2F+1$ values since its
slice is worth at most $2\sigma_g$.

Reject any guess for which the targets of a group exceed its
total profit. Otherwise process its targets in a fixed order. For each,
take unused members until the next one would exceed the target,
leaving that member available for the next destination. The
correct guesses pass this check because each assigned item belongs
to one group and serves one destination.
As each step consumes at most its target, unused profit always
suffices for the remaining targets. Hence every shortfall is at most
$p_*$. Rounding the targets costs at most $\sigma_g$ and filling them costs
at most $Fp_*$. Summing over groups, the profit assigned to each
destination in each slice is at most its modified reference profit
there.
\end{claimproof}

For each destination make one packet from the items assigned to it
in each slice, omitting empty packets. Give each packet the maximum
key of its members. In a bin this key is used only for the comparison.
Fix one destination. Write $\Phi_0(z)$ for the original profit tail
of the low items of $g$, and $\Phi(z)$ for their tail after
\cref{clm:comp-prefix}. Thus $\Phi(z)\le\Phi_0(z)$.

\begin{auxclaim}[One suffix for all thresholds]\label{clm:comp-suffix}
For the assignment guaranteed by \cref{clm:comp-slices}, we can
delete a single suffix worth at most $5\sigma_g$ at this destination
so that the surviving packet profit tail $\Psi$ satisfies
\[
    (1+\alpha)\Psi(z)\le\Phi(z)\le\Phi_0(z)
       \qquad\text{for all }z\ge0 .
\]
\end{auxclaim}
\begin{claimproof}
Before deletion the packet tail is at most $\Phi(z)+2\sigma_g$. Indeed,
slices entirely above $z$ contribute at most their modified
reference profit by \cref{clm:comp-slices}, and slices entirely at
or below $z$ contribute nothing. At most one slice straddles $z$,
and it is worth at most $2\sigma_g$.

Delete packets from the end until the total profit deleted
reaches $3\sigma_g$ or no packet remains. This costs at most $5\sigma_g$, including
the last packet. If $\Psi(z)>0$, every deleted packet had key above
$z$ and we deleted at least $3\sigma_g$. Thus
\[
 \Psi(z)\le \Phi(z)+2\sigma_g-3\sigma_g=\Phi(z)-\sigma_g\le \frac{\Phi(z)}{1+\alpha},
\]
since $\sigma_g=\alpha P_g^+\ge\alpha\Phi(z)$. If $\Psi(z)=0$ the inequality
is immediate.
\end{claimproof}

Fix a record $g$ and consider only its low items. On an eligible
list $s$, let $\beta$ be the minimum of $t_{is}/p_i$ over the
items under consideration. All these ratios lie in $[\beta,(1+\alpha)\beta]$.
For every $z\ge0$ we therefore have
\[
 \sum_{\substack{\text{surviving packets }A\\ \text{on }s,\ \ell_A>z}}t_A
 \ \le\ (1+\alpha)\beta\Psi(z)
 \ \le\ \beta\Phi_0(z)
 \ \le\ \sum_{\substack{i\text{ originally on }s\\
                  i\text{ low in }g,\ \ell_{is}>z}}t_{is}.
\]
The first bound counts every member of a long packet, even a member
shorter than $z$. This is precisely the charge required in~\eqref{eq:tail}.

In a bin $B$, item $i$ contributes $p_i$ over an interval of length
$\cost_B(i)/p_i$ to the integral of its profit tail. Since the packet
key dominates every member's key, the surviving items cost at most
$\int_0^\infty\Psi(z)\,dz\le\int_0^\infty\Phi_0(z)\,dz$, the latter
being the original cost for this record. Unpack the surviving bin
packets as fixed bin sets and give each surviving list packet a
fresh color. All supports are disjoint. Summing over records and
including \cref{clm:comp-high} proves properties~2 and~3.

For property~1 the initial cutoff and \cref{clm:comp-high} each lose
at most $\alpha P$. In one record \cref{clm:comp-prefix,clm:comp-slices,clm:comp-suffix}
cost at most $rp_*$, $\sigma_g+Fp_*$ and $5r\sigma_g$, respectively. Substituting
$\sigma_g=\alpha P_g^+$ in each record, we obtain the total loss bound
\[
\begin{aligned}
  2\alpha P+D(r+F)p_*+(1+5r)\alpha\sum_g P_g^+
   &\le \bigl(4+(1+5r)(1+\alpha)\bigr)\alpha P\\
   &\le 20(r+1)\alpha P_0 ,
\end{aligned}
\]
using $r\le F$, $DFp_*=\alpha P$, $P\le(1+\alpha)P_0$ and
$\alpha\le1/10$.

There are at most $J+Dr/\alpha\le J+DF$ colors, since each positive
slice on each list contributes at most one low packet.
For each budget vector the number of target choices is at most
$(2F+1)^{FD}$. All remaining low-item decisions are deterministic.
For fixed $r,\alpha,C_{\rm rec}$ we have $D,J=O(\log(2n))$.
The counts for colorings, destinations, rounded high profits and
record budgets are each at most $2^{O(J+D)}n^{O(1)}$. All guesses
use rational numbers of polynomial bit length. The enumeration
therefore takes polynomial time.
\end{proof}

\subsubsection{Two applications}\label{sec:two-apps}

\begin{corollary}[Choosing a side]\label{cor:side}
Under the hypotheses of \cref{thm:strip}, fix an integer $k\ge2$.
In polynomial time we can enumerate restrictions fixing one
longitudinal side per item with strip options. For every feasible
assignment of profit $P$, some restriction admits a feasible
assignment of profit at least $(1-1/k)P$ with no greater cost in
any bin.
\end{corollary}
\begin{proof}
Apply \cref{lem:compression} only to the set $U$ of \cref{thm:strip},
skipping this step if $U$ is empty. Use one list per pair (strip,
longitudinal side) and keep the bins. There are $r\le 2d+m$
destinations. Choose $\alpha$ with integral reciprocal and
$20(r+1)\alpha\le1/k$, as in \cref{tab:alg-parameters}.

Why does the hypothesis on records hold? Fix an eligibility
pattern in $U$. There is a strip on which every item in the pattern
can use its input width longitudinally, and a possibly different
strip on which all can use their input heights. Thus widths vary
by a factor at most $C$, and so do heights. In a factor-two profit
class the density on any one list varies by at most $2C$. Hence
there are at most $2+\lceil\log_{1+\alpha}(2C)\rceil$ possible
density exponents per list. The numbers of lists and patterns are
fixed, and $O_\alpha(\log(2n))$ such classes cover a profit range
of ratio $n/\alpha$.

For each description fix the side of each item in a color's support
to the side of its list. The supports are disjoint. For each other
item with strip options choose any allowed side. Keep every strip
option using the chosen side and every bin option. Forget the colors
and bin sets.

To verify the guarantee, restrict the given assignment to $U$.
The choice supplied by \cref{lem:compression} is still allowed
after we fix sides. It loses at most $P/k$ and respects all bin
costs. Unpack its packets, which can only decrease the left side
of~\eqref{eq:tail}. On each strip add the two inequalities, one per
side, and add back the unchanged contributions from outside $U$.
The two sides can be interleaved on the strip, so we apply
\cref{lem:exchange} once to its \emph{whole} list.
\end{proof}

Apply \cref{cor:side} after \cref{sec:bins}. Each item now has the
same pair $(\ell_i,t_i)$ on all its eligible strips.

\paragraph{One thickness range.}
Suppose the ratio of largest to smallest thickness in a pool is
at most $N^{O(1)}$, where $N\ge n$ is the padded item bound of
\cref{sec:blocks}, so $N=O(n+1)$. On all its eligible
lists a given item now has the same density $p_i/t_i$. After
restricting profits to a range of ratio $n/\alpha$, the density
ratio is at most $(n/\alpha)N^{O(1)}$. Each eligibility pattern
therefore gives $O_\alpha(\log(2N))$ records, even if it contains
several list destinations.

Apply \cref{lem:compression} with a bounded number of prescribed
sublists and bins. This time keep the bin sets and colors.
Each chosen color uses one position, whether it supplies a single
item or a packet. Thus a whole pool can be represented using only
logarithmically many real positions. The remaining task is to
arrange that each transition need handle only a bounded number of
such pools at a time.

\subsection{The outer schedule}\label{sec:schedule}

Processing one thickness block at a time keeps each palette
logarithmic but may leave arbitrarily many gaps at a single corner
(\cref{fig:gap-order}). We allow thin items to wait. The thickness
of item $i$ determines its block $b_i$. We offer all its remaining
options together at stage $c_i\ge b_i$. The item is \emph{current}
if $c_i=b_i$ and \emph{delayed} otherwise.

Huber et al.~\cite[Lemmas~32 and~37]{HJP26} process vertical blocks
and activate horizontal items. Here either direction can contribute
to the same block. We choose \emph{one word per edge for all stages}
(\cref{lem:runs}). Within a stage we visit delayed blocks one at a
time, using at most two palettes per step. A current position needs
\emph{one insertion step for both corners} (\cref{lem:inner}).
\Cref{tab:inner-terms,tab:tables} summarize the terminology and the two tables.

\begin{table}[!htbp]
\centering\small
\caption{Classifications of items and positions in
\cref{sec:schedule,sec:dp}. The first two rows depend on the stage
$c$ under consideration. Sensitivity is determined from the
reference words before any changes of order.}\label{tab:inner-terms}
\begin{tabular}{@{}lp{.71\linewidth}@{}}
\toprule
Term & Meaning\\
\midrule
Small, big & $b_i\le c$, respectively $b_i>c$ (\cref{sec:blocks}).\\
Completed, pending & $c_i\le c$, respectively $c_i>c$ (\cref{sec:runs}).\\[2pt]
Block $b_i$ & Determined by the thickness of item $i$.\\
Outer stage $c_i$ & The stage at which all remaining options of $i$ are offered.\\
Current, delayed & $c_i=b_i$, respectively $c_i>b_i$. In the transition to stage $c_i$ a delayed position is processed at inner step $b_i$.\\
Sensitive & Current with fewer than $k$ reference predecessors of block
at least $b_i$ on each neighbor. Both ends must agree on an inner step.\\
Robust & Any other current position. It can wait until the final step.\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering\small
\caption{The two uses of \cref{def:state}. Only the current palette
persists between inner steps. The path and cycle algorithms fill
the transitions of the inner table.}
\label{tab:tables}
\begin{tabular}{@{}lp{.365\linewidth}p{.38\linewidth}@{}}
\toprule
Table & Stored besides the bin loads & Choices offered\\
\midrule
Outer & Stage $c$, staircase state, and set $I_c$ of items
offered through $c$ & All items of $I_c\setminus I_{c-1}$,
handled by one inner computation\\[4pt]
Inner & Step within stage $c$, state inside the new segments,
and current colors already offered &
At a regular step $b<c$, the delayed palette for block $b$
and a subset of the unoffered current colors\\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:witnesses} distinguishes the information used in the proof
from the choices available to the algorithm.

\begin{table}[!htbp]
\centering\small
\caption{How the algorithm searches for the schedule constructed in the proof.}
\label{tab:witnesses}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.405\linewidth}>{\raggedright\arraybackslash}p{.56\linewidth}@{}}
\toprule
Used in the existence proof & Enumerated by the algorithm\\
\midrule
A reference packing & Candidate layouts\\
Reference corner words & Staircase states specified by breakpoints and the status of each segment\\
Length labels of reference positions & Candidate windows and nested sets $I_c$ of items offered through stage $c$\\
Insertion times of sensitive positions & Inner transitions and subsets of unspent current colors\\
Reference assignment within each pool & Descriptions with fixed bin sets and disjoint color supports\\
\bottomrule
\end{tabular}
\end{table}

\Needspace{18\baselineskip}
\noindent We enumerate polynomially many candidates for each $I_c$.
In five steps we show that some nested sequence admits a near-optimal
packing with few gaps at every stage.

\begin{enumerate}[leftmargin=2em,label=\arabic*.,itemsep=2pt]
\item \emph{Blocks} (\cref{sec:blocks}). Delete the items of one
residue class of thickness scales, at a loss of $1/k$. The remaining
scales form blocks separated by large factors.
\item \emph{Labels} (\cref{lem:labels}). Sort each list by length and
move thin items into a few vacated thick positions, at a loss of $1/k$.
Each item receives a length label that does not depend on its final
strip.
\item \emph{Rounding} (\cref{sec:labels}). Round all prefix depths by
\cref{lem:grid}, at a loss of $1/k$. This fixes the reference words.
\item \emph{Stages} (\cref{sec:windows}). A window of labels, common
to all strips, determines the stage at which each item is offered.
\item \emph{Words} (\cref{sec:runs}). On each edge choose, among the
words permitted by a common margin budget, one with the fewest
switches between strips. By \cref{lem:runs} it has few gaps at every
stage.
\end{enumerate}
Fix the comparison solution after \cref{sec:bins,sec:two-apps}.
Remove any spacers and use true thicknesses. Each item has the same pair
$(\ell_i,t_i)$ on every strip in its eligibility set $E_i$.\phantomsection\label{nt:eligible} Use $(1,1)$
if $E_i=\emptyset$.

\subsubsection{Separating thickness scales}\label{sec:blocks}

Let $k\ge2$, let $d$ be the number of strips and put $M=\max\{1,dk^2\}$.
Take $N$ to be the least integer at least $\max\{3,n\}$ satisfying
$N^6/2>(4M+4)N$, where $n$ bounds the number of items in the
strip-and-bin instance, including frames. Thus $N=O_{d,k}(n+1)$.

Class $e\in\mathbb Z$ consists of items with
$N^{6e}\le t_i<N^{6(e+1)}$. Delete the classes of one residue modulo
$k$ from the instance, including all bin options of their items.
We try all residues. One costs at most $1/k$ of the comparison profit.
Each group of $k-1$ consecutive classes between deleted classes forms
a block, even if the bordering classes are empty (\cref{fig:blocks}).
Number the nonempty blocks $1,\ldots,Z$ in increasing order and write
$b_i$ for the block of $i$.\phantomsection\label{nt:blocks} The thickness ratio is less than
$N^{6(k-1)}$ within a block and greater than $N^6$ across blocks.
For a rational thickness of bit length $B$, the class index has
magnitude at most $B+1$, so we can find it by exact comparisons
with powers of $N$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.7cm]
  \foreach \e in {0,...,11} {
     \draw (\e,0) rectangle (\e+1,1);
  }
  \foreach \e in {3,7,11} {
     \fill[pattern=diagonal hatch,pattern color=verdraw] (\e,0) rectangle (\e+1,1);
     \draw[verdraw] (\e,0) rectangle (\e+1,1);
  }
  \foreach \e in {0,1,2,4,5,6,8,9,10} \fill[horfill] (\e,0) rectangle (\e+1,1);
  \foreach \e in {0,...,11} \draw (\e,0) rectangle (\e+1,1);
  \foreach \a/\b/\lab in {0/3/block 1,4/7/block 2,8/11/block 3}
     \draw[decorate,decoration={brace,amplitude=4pt}] (\a,1.25) -- (\b,1.25)
        node[midway,above=4pt] {\small \lab};
  \draw[-{Stealth[length=5pt]}] (0,-0.35) -- (12.4,-0.35)
        node[right] {\small thickness};
  \foreach \e in {0,1,4} \draw (\e,-.28) -- (\e,-.43);
  \node[below,inner sep=2pt,xshift=-2pt] at (0,-0.43) {\scriptsize $N^{6e}$};
  \node[below,inner sep=2pt,xshift=2pt] at (1,-0.43) {\scriptsize $N^{6(e+1)}$};
  \node[below,inner sep=2pt] at (4,-0.43) {\scriptsize $N^{6(e+4)}$};
\end{tikzpicture}
\caption{Classes and blocks for $k=4$. Every fourth class (hatched) is deleted. A block
consists of $k-1$ consecutive classes, and two blocks are separated by a
factor larger than $N^6$ in thickness.}
\label{fig:blocks}
\end{figure}

At stage $c\in\{0,\ldots,Z+1\}$ call item $i$ \emph{small} if $b_i\le c$
and \emph{big} otherwise. For $1\le c\le Z$ put
$\tmax_c=\max\{t_i:b_i\le c\}$.\phantomsection\label{nt:max} Each big item exceeds $N^6\tmax_c$
in thickness.

\subsubsection{When can a thin row wait?}

As in \cref{fig:window}, let $z$ be the length left for a row after
paying for its big predecessors at the two ends. If all small columns
together have thickness at most $\Delta$, only lengths in
$(z-\Delta,z]$ can force a choice among the small columns that go
first. There are two obstacles to using this test. The row may be
eligible on several strips, and a list sorted by length may
alternate between big and small items. We remove the dependence on the strip by taking the union of
the windows over all strips. To control the alternations we first
move thin entries forward, keeping a common length label for each
item. Filtering by block and then by label will leave few runs on
each list.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.6cm]
  \fill[horfill] (0,0) rectangle (5.4,1);
  \fill[verfill] (5.4,0) rectangle (8.5,1);
  \fill[neutral] (8.5,0) rectangle (12,1);
  \draw (0,0) -- (12,0);
  \draw (5.4,-0.25) -- (5.4,1); \draw (8.5,-0.25) -- (8.5,1);
  \node[] at (2.7,0.5) {\small fits after all small columns};
  \node[] at (6.95,0.5) {\small order may matter};
  \node[] at (10.25,0.5) {\small does not fit};
  \node[below] at (5.4,-0.25) {\small $z-\Delta$};
  \node[below] at (8.5,-0.25) {\small $z$};
  \draw[-{Stealth[length=5pt]}] (0,-1.5) -- (12.3,-1.5) node[right] {\small length of the row};
\end{tikzpicture}
\caption{A row has length $z$ available after its big
predecessors, and the small columns have total thickness at most
$\Delta$. Only for row lengths in $(z-\Delta,z]$ can the order of the
small columns relative to the row affect whether it fits.}
\label{fig:window}
\end{figure}

\subsubsection{A common length label}\label{sec:labels}

A thin row may occupy space vacated by a thicker row. We use
the \emph{length} of the vacated row when testing membership
in a window. The following lemma makes this label independent of
the final destination. Its last property bounds the exceptions
to having all small positions before all big positions.

\Needspace{10\baselineskip}
\begin{lemma}[Common labels]\label{lem:labels}
Fix $k\ge2$ and the blocks of \cref{sec:blocks}. At a cost of at
most $1/k$ of the strip profit we can modify the
comparison solution and choose, for each set $E$ of strips, a
nonnegative function $\lmark_E(b)$ nonincreasing in the block $b$.
The labels $\lhat_i=\max\{\ell_i,\lmark_{E_i}(b_i)\}$ then satisfy
the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt,topsep=3pt]
\item Every strip entry passes its length test with $\lhat_i$ in place
      of $\ell_i$.
\item On every list the labels are nonincreasing.
\item At every stage fewer than $k$ big entries precede the last small
      entry of any list that has one.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is to empty a few thick positions and use each of them
to hold a whole group of thinner items. We shall use the length of
the former occupant as the common label of the group. The algorithm need not recover these moves. It will guess the
resulting sets of offered items using only the monotonicity of
$\lmark_E$ (\cref{sec:windows}).

\emph{Choosing the positions.}
By \cref{cor:sort} we may sort each list by nonincreasing length.
Fix a total order of the positions of all lists by nonincreasing
length, preserving each list order in ties. We use this order only
to compare lengths and resolve ties. The edge words need not respect
it. Write $\ell(\pi),t(\pi),b(\pi)$ for the length, thickness and
block of the original occupant of a position $\pi$.

On each list apply \cref{lem:mark-threshold} with block numbers as
sizes and profits as weights. Delete the occupants of the marked
positions, keeping the positions in both incident words. The lists
are disjoint, so the profit lost is at most $1/k$ of the strip profit.
For every $E,b$ let
\[
 \lmark_E(b)=\max\bigl(\{0\}\cup
    \{\ell(\pi):\pi\text{ is marked on a strip in }E,\ b(\pi)>b\}\bigr).
\]
Increasing $b$ only removes candidates. If a surviving strip item
$i$ satisfies $\ell_i\le\lmark_{E_i}(b_i)$, send it to the first
candidate in the total order for $E_i,b_i$. This candidate attains
the maximum. Otherwise leave $i$ in place. All decisions refer to
the original positions, so an item moves at most once.

\emph{Checking both margins.}
In a list and in each of its incident words replace a marked position
$\pi$ by its arrivals in increasing block order, with the same tie
breaking everywhere. Erase empty positions, including the old
positions of items that moved. Each arrival is eligible on the
receiving strip. Its block is strictly smaller than $b(\pi)$, so
the total thickness replacing $\pi$ is at most
$N\cdot N^{-6}t(\pi)\le t(\pi)$. An unmarked position either retains
its occupant or becomes empty. Thus every original prefix, with
each position replaced by its whole group, uses at most its former depth.

In particular, on either incident edge all arrivals at $\pi$ see
exactly the groups replacing the opposite positions that preceded
$\pi$. Their margin on that edge is at most the original margin
of $\pi$. Their labels all equal $\ell(\pi)$, so the old length
test at $\pi$ proves the new tests. The argument also applies to
an unmoved item, whose label equals its length. This proves (a).
The new label sequence is obtained from the old length sequence
by deleting some terms and repeating others, proving (b).

\emph{One set of moves for all stages.}
Fix any stage $c$ and list with a small item. Let $i$ be its last small
item after the moves, and let $\pi$ be the original position that
now holds $i$. We claim that no earlier position on this list was
both marked and big. Indeed, such a position $\pi'$ would satisfy
\[
 b(\pi')>c\ge b_i,\qquad
 \ell(\pi')\ge\ell(\pi)=\lhat_i\ge\ell_i .
\]
Its strip belongs to $E_i$ because $i$ now occupies $\pi$.
If $i$ stayed in place, the existence of $\pi'$ would have forced
it to move. If $i$ moved, $\pi'$ would have been preferred to
$\pi$, even in a tie.

If there had been $k$ original big positions strictly before $\pi$,
one of the first $k$ would have been marked, by the threshold
property with threshold $c$. Hence there were fewer than $k$.
None of the earlier marked positions can now hold a big item,
since it accepts only smaller blocks. Finally, within $\pi$ all
big arrivals follow $i$ by the order of insertion. This proves
(c) for the arbitrary stage $c$.
\end{proof}

The same formula defines a label for every remaining input item,
including those put in bins or omitted from the comparison solution.
In particular $\lmark_{\emptyset}=0$.

\paragraph{Rounding the depths.}
Apply \cref{lem:grid} to each modified list without padding. This
second marking costs at most $1/k$ of the remaining strip profit.
Each new spacer retains its former label, block and length test for
the analysis. Call the resulting words the \emph{reference
words}.\phantomsection\label{nt:reference}
Let $\theta_j$ be the $k$th largest thickness in the list prefix through
$j$, or zero for fewer than $k$ positions. We have
\[
  t_j/2\le\gamma_j\le t_j+\theta_j/8,\qquad
  \sum_{h\le j}\gamma_h\le\sum_{h\le j}t_h-3\theta_j/8 .
\]
Real entries have charge at least their thickness. Every margin is
a prefix sum, so the tests with labels still hold.

For $1\le c\le Z$ a small position $j$ has $\theta_j\le\tmax_c$ by
\cref{lem:labels}(c). Hence
\begin{equation}\label{eq:charges}
  \gamma_j\le 2\tmax_c\quad\text{for small positions},\qquad
  \gamma_j>N^6\tmax_c/2\quad\text{for big positions}.
\end{equation}
All small charges together are at most $2N\tmax_c$. Any one prefix
containing $k$ big positions saves more than $3N^6\tmax_c/8$ in
rounding, enough to pay for all small positions on both neighbors.

\subsubsection{Windows and stages}\label{sec:windows}

A prefix with $k$ big positions already saves enough for all small
ones. For shorter big prefixes we define windows using unrounded
thicknesses.

For $1\le c\le Z$ write $\Tbig_{u,c}(r)$ for the total
\emph{unrounded} thickness of the first $r$ big positions on $u$ in
the reference order. Include the former thickness of every position
turned into a spacer. For a strip $s$ and each neighbor $u$, choose
$0\le r_u<k$ up to the number of big positions on $u$. Define
\begin{equation}\label{eq:window}
  z=L_s-\sum_{u\sim s}\Tbig_{u,c}(r_u),\qquad
  W_c=\bigcup_{s,(r_u)}[z-4N\tmax_c,z].
\end{equation}
We call $z$ a center and $W_c$ the window. Each strip has at most
two neighbors, so the union uses at most $M$ intervals.
Set $W_0=\emptyset$ and $W_{Z+1}=\R$.

\begin{lemma}[Nested windows]\label{lem:nested}
$W_c\subseteq W_{c+1}$ for $0\le c\le Z$.
\end{lemma}

\begin{proof}
For $1\le c<Z$ take a center $z$ of stage $c$. Dropping the newly
small positions from each big prefix leaves an initial segment of
the big positions at stage $c+1$, still with fewer than $k$ members.
The resulting center $z'$ satisfies $0\le z'-z\le N\tmax_{c+1}$.
Since $\tmax_{c+1}>N^6\tmax_c$, this shift is at most
$4N(\tmax_{c+1}-\tmax_c)$. Thus the old interval lies in the new
one. The two end cases follow from the definitions.
\end{proof}

\Needspace{7\baselineskip}
\begin{definition}[Stage of an item]\label{def:stage}
Offer item $i$ at the first stage at which it is small and its
label lies in the window. By \cref{lem:nested},
\begin{equation}\label{eq:stage}
   c_i=\max\{b_i,\min\{c:\lhat_i\in W_c\}\},\qquad
   I_c=\{i:c_i\le c\}=\{i:b_i\le c,\ \lhat_i\in W_c\}.
\end{equation}
\end{definition}

A position rounded to a spacer keeps its stage on every incident edge.

\paragraph{Six blocks in one stage.}
Apply~\eqref{eq:stage} to the following labeled lists with $k=2$.
Set $n=N=11$ to cover both this example and its extension in
\cref{sec:inner}. Take thicknesses $t^{(b)}=N^{12(b-1)}$ for
$1\le b\le6$. Deleting the odd classes leaves six blocks.
Put $T=t^{(6)}$. Place strips of span $10T$ and budget $T$ along
the bottom, left and right sides of a square. The bottom strip
contains one row $f$ of block~$6$. Each occurrence of a number denotes
a separate column of that block.
\[
    \text{left}\quad 2\;\;4\;\;f\;\;5 ,
    \qquad
    \text{right}\quad 1\;\;f\;\;1\;\;3 .
\]
Give $f$ and its predecessors label $19T/2$ and the remaining
columns label $17T/2$. The latter pay a margin of $T$, while
$f$ pays at most $3t^{(5)}<T/2$. Thus all labels fit.

At stages $1$ through $5$, a center on either vertical strip is $10T$
or $9T$, according as $f$ is excluded or included. On the
horizontal strip it is within $2t^{(5)}$ of $10T$, since each
big prefix has at most one member. The window widths are at most
$4Nt^{(5)}$. As $(4N+2)t^{(5)}<T/2$, neither label lies in
any of these windows. At stage $6$ the interval
$[10T-4NT,10T]$ contains both labels. Thus $I_5=\emptyset$
and $I_6$ contains all seven items. Only $f$ is current.
The block-$2$ column is small from stage~$2$ on but pending
through stage~$5$. We process its position at inner step~$2$ of
stage~$6$ (\cref{fig:inner-stage}).

\paragraph{Enumerating the sets $I_c$.}
For $1\le c\le Z$, guess at most $M$ intervals of known width.
Each center uses one span and at most $2(k-1)$ input thicknesses.
For an interval $[l,r]$ we test
\[
   \lhat_i\in[l,r]\quad\Longleftrightarrow\quad
   \ell_i\le r,\quad \lmark_{E_i}(b_i)\le r,\quad
   \bigl(\ell_i\ge l\ \text{or}\ \lmark_{E_i}(b_i)\ge l\bigr).
\]
For each of at most $2^d$ sets $E$, the function $\lmark_E$ is
nonincreasing. Hence $\lmark_E(b)\le r$ selects a suffix of the
block indices, and $\lmark_E(b)\ge l$ selects a prefix. Guess
both cutoffs, allowing empty and full segments. Take the union over
intervals and keep only items with $b_i\le c$.
This yields polynomially many sets per stage for fixed $d,k$, since
$Z\le N$ and all center calculations use polynomially many bits.
Store a set by its description or a bit vector. Test nesting on consecutive pairs of sets, with $I_0=\emptyset$
and $I_{Z+1}$ the remaining instance. We never enumerate entire
sequences. The guesses need not come from common functions
$\lmark_E$. Nestedness offers each item exactly once, and feasibility
will be checked with true lengths.

\subsubsection{The edge words have few boundaries}\label{sec:runs}

Call position $i$ \emph{completed} at stage $c$ if $c_i\le c$ and
\emph{pending} otherwise. Even if each list has just one status, their
interleaving could alternate at every position. We now choose the
interleavings. First allocate a common margin budget to both
ends of each strip. Within those budgets we can minimize the
number of switches between strips on each edge separately.
The objective is independent of the stage, which is essential
for obtaining one word that works throughout the computation.

\paragraph{Accounting for both ends.}
Row $i$ has only $L_s-\lhat_i$ to spend on columns at its two ends
together. As \cref{fig:joint-prefix} illustrates, we can allocate this
budget by taking a prefix of one merged list.

For a strip $s$, merge its incident reference words along the common
list of $s$. In each gap of this list, including the end gaps, merge
the neighbor positions in any fixed order respecting both projections.
Erase the list of $s$ to get $U_s$.\phantomsection\label{nt:us} For every $i$ on $s$ the union
$P_i$ of its reference predecessors on its neighbors is a prefix of
this one sequence. Merges at different strips are independent.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.88cm,y=.75cm,font=\small]
 \node[anchor=east] at (-.15,1) {$U_s$};
 \foreach \x/\w/\a/\c in {0/1.5/u_1/horfill,1.5/3/v_1/verfill,4.5/1/v_2/verfill,5.5/3.5/u_2/horfill}{
   \draw[fill=\c] (\x,.65) rectangle (\x+\w,1.35);
   \node at (\x+\w/2,1) {$\a$};
 }
 \draw[decorate,decoration={brace,amplitude=4pt}] (0,1.50)--(5.5,1.50)
 node[midway,above=5pt] {cost $11$};
 \node[anchor=east] at (-.15,-.5) {$u$};
 \node[anchor=east] at (5.1,-.5) {$v$};
 \draw[fill=horfill] (0,-.85) rectangle (1.5,-.15) node[midway] {$u_1$};
 \draw[fill=verfill] (5.3,-.85) rectangle (8.3,-.15) node[midway] {$v_1$};
 \draw[fill=verfill] (8.3,-.85) rectangle (9.3,-.15) node[midway] {$v_2$};
 \draw[->,neutraldraw] (.75,.60)--(.75,-.10);
 \draw[->,neutraldraw] (3,.60)--(6.8,-.10);
 \draw[->,neutraldraw] (5,.60)--(8.8,-.10);
\end{tikzpicture}
\caption{Two neighbors share a budget of $L_s-\lhat_i=12$.
In the merged order $U_s$ the charges are $3,6,2,7$.
The longest affordable prefix costs $11$ and permits at most one
predecessor on $u$ and two on $v$. Allowing each neighbor its own
budget of $12$ would admit all four, at cost $18$.}
\label{fig:joint-prefix}
\end{figure}

\begin{definition}[Types of positions]\label{def:types}
A position $i$ is \emph{delayed} if $c_i>b_i$ and \emph{current}
otherwise. A current position on $s$ is \emph{sensitive} if on each
neighbor fewer than $k$ reference predecessors have block at least
$b_i$. Other current positions are \emph{robust}.
\end{definition}

Among the current positions of one block on a list, sensitive
positions precede robust ones because the reference prefixes grow
by inclusion.
Write $\gamma(A)=\sum_{j\in A}\gamma_j$\phantomsection\label{nt:charge} for any set of positions $A$.

The next lemma says that a delayed or robust position can afford to
let \emph{all} neighbor positions of blocks below its stage precede
it, at both ends at once.

\begin{lemma}[Room for earlier blocks]\label{lem:room}
For a delayed or robust position $i$ on $s$, let $R_i$ consist of all
positions in $U_s$ of block less than $c_i$. Then
$\lhat_i+\gamma(P_i\cup R_i)\le L_s$.
\end{lemma}

\begin{proof}
Take $c=c_i-1$. For $c=0$, $R_i$ is empty and the reference test
suffices. Suppose $c\ge1$. Then $R_i$ consists of the small neighbor
positions at stage $c$. If either reference prefix contains $k$ big
positions, the saving there exceeds $2N\tmax_c\ge\gamma(R_i)$,
and rounding cannot increase the other margin. This covers every
robust $i$, since for such an $i$ we have $c=b_i-1$ and some
neighbor contributes $k$ predecessors of block at least $b_i$.

Otherwise $i$ is delayed, $b_i\le c$ and $\lhat_i\notin W_c$. Its big
predecessors define a center $z$ in~\eqref{eq:window}. The unrounded
length test gives $\lhat_i\le z$, hence $\lhat_i<z-4N\tmax_c$.
Rounding never increases a whole prefix, so
$\gamma(P_i)\le L_s-z+N\tmax_c$, including the original small
thicknesses. Adding $\gamma(R_i\setminus P_i)\le2N\tmax_c$ proves
the claim.
\end{proof}

\begin{definition}[Permitted words]\label{def:permitted}
For each position $i$ on a strip $s$ define a set $D_i$ of possible
neighbor predecessors.\phantomsection\label{nt:allowed}
If $i$ is sensitive, $D_i=P_i$. Otherwise erase $R_i$ from $U_s$, let
$H_i$ be the longest remaining prefix with
$\gamma(H_i)\le L_s-\lhat_i-\gamma(R_i)$, and put $D_i=R_i\cup H_i$.
An edge word is \emph{permitted} if it respects both list orders and
each $i$ has only predecessors from $D_i$ on the opposite list.
\end{definition}

By \cref{lem:room} the residual budget in the second case is
nonnegative and pays for $P_i\setminus R_i$, a prefix after the
erasure. In both cases
\[
   P_i\subseteq D_i,\qquad \lhat_i+\gamma(D_i)\le L_s .
\]
The reference words are permitted. In any combination of permitted
words the two actual predecessor sets of $i$ are disjoint subsets
of $D_i$. Their charges therefore sum to at most $\gamma(D_i)$,
so every length test holds. Independently on each edge,
choose a permitted word minimizing the number of \emph{switches},
adjacent pairs from different lists. Fix these words once for the
proof.

\begin{lemma}[One order for all stages]\label{lem:runs}
Fix $k\ge 2$ and $M=\max\{1,dk^2\}$ as in \cref{sec:blocks}.
Each chosen edge word has at most $5(4k+4M+9)(2M+k+1)$ runs of
completed and pending positions at every stage, before final padding.
\end{lemma}

\begin{proof}
\claimsfor{lem:runs}
On a single list the block and label tests change only a bounded
number of times. Two such lists could still alternate arbitrarily
often. The key is that moving a cutoff past one big position costs
more than the width of an entire window component. This limits the
number of distinct cutoffs. Between them, too many status changes
would contradict the choice of a word with the fewest switches.

At stages $0$ and $Z+1$ all positions have the same status.
Fix $1\le c\le Z$ and an edge. By~\eqref{eq:stage} its positions
fall into three categories at stage $c$,
\[
  \underbrace{b_i\le c,\ \lhat_i\in W_c}_{\text{completed}},\qquad
  \underbrace{b_i\le c,\ \lhat_i\notin W_c}_{\text{pending small}},\qquad
  \underbrace{b_i>c}_{\text{pending big}} .
\]

\begin{auxclaim}[Cuts on the two lists]\label{clm:outer-cuts}
The edge word splits into at most $4k+4M+9$ pieces in each of
which all positions from the same list have the same category.
\end{auxclaim}
\begin{claimproof}
On a list, fewer than $k$ big positions interrupt the prefix ending
at the last small position, by \cref{lem:labels}(c). Each accounts
for at most two changes between big and small, and the remaining
suffix is entirely big. If no position is small there is no change.
Thus $2k+1$ changes suffice. By \cref{lem:labels}(b) the labels are
nonincreasing, so each of the at most $M$ intervals of $W_c$
contributes at most two changes in window membership. Together
these tests give at most $2k+2M+4$ category runs on either list.

Cut the edge word immediately before each position that changes
category relative to the preceding position \emph{on its own list}.
The two lists together give at most $2(2k+2M+4)$ cuts.
\end{claimproof}

In a piece containing both statuses, all positions from one strip
$s$ are completed and all those from the other strip $u$ are pending.
A change of status in this piece is exactly a switch between strips.
To bound these switches we first count the possible cutoffs for
big predecessors. Number the big positions of $u$ in their order
on its \emph{entire} list.

\Needspace{4\baselineskip}
\begin{auxclaim}[Permitted prefixes]\label{clm:outer-prefixes}
For each completed $i$ on $s$, the big positions of $u$ in $D_i$
are precisely the first $q_i$ in this numbering, where $q_i$ takes
at most $2M+k$ distinct values as $i$ varies.
\end{auxclaim}
\begin{claimproof}
For sensitive $i$, $D_i=P_i$ gives the prefix assertion directly.
Also $q_i<k$ since each big position has block greater than
$c\ge b_i$. For all other completed $i$, the reservations $R_i$
have block less than $c_i\le c$. Thus erasing them from $U_s$
preserves the entire subsequence of big positions. If $H_i$
contains $j$ big positions, they are exactly the first $j$ in
this common subsequence. Projecting these positions onto $u$
gives the asserted prefix and determines $q_i$ from $j$.

To bound the number of values of $j$, let $\Gamma_j$ denote the
total charge of the first $j$ big positions in $U_s$, including
both neighbors of $s$, with $\Gamma_0=0$. For the count $j$ of
a nonsensitive completed $i$ we have
\[
   \Gamma_j\le L_s-\lhat_i,\qquad
   \Gamma_{j+1}>L_s-\lhat_i-2N\tmax_c
   \quad\text{if a next big position exists}.
\]
The first inequality always holds since these $j$ positions belong
to $D_i$. For the second, consider extending $H_i$ up to and
including the next big position. Besides $\Gamma_{j+1}$ the cost,
including all of $R_i$, is at most the charge of all small positions,
at most $2N\tmax_c$. If the second inequality failed, this longer
prefix would be affordable, contradicting the definition of $H_i$.

Now take such completed positions $i,i'$ with labels in the same
connected component of $W_c$ and counts $j<j'$. This component
has length at most $4MN\tmax_c$, since $W_c$ is a union of at
most $M$ intervals of length $4N\tmax_c$. Hence
\[
  \Gamma_{j'}-\Gamma_{j+1}
     <\lhat_i-\lhat_{i'}+2N\tmax_c
     \le (4M+2)N\tmax_c .
\]
If $j'\ge j+2$, the left side includes a big charge, which exceeds
$N^6\tmax_c/2$ by~\eqref{eq:charges}. This contradicts the choice
of $N$. Thus any two distinct counts in one component are consecutive.
There are at most two per component, and every completed label
belongs to $W_c$. Projection to $u$ and the $k$ sensitive possibilities
give at most $2M+k$ values of $q_i$.
\end{claimproof}

We use these cutoffs to group pending positions locally and compare switch counts.

\begin{auxclaim}[Local switches]\label{clm:outer-switches}
Each piece of \cref{clm:outer-cuts} splits into at most $2M+k+1$
parts with at most five status runs each in the chosen word.
\end{auxclaim}
\begin{claimproof}
A piece with a single status already has one run. In a piece
with both statuses we will rearrange one part at a time, keeping
both list orders. This changes no comparisons with positions
outside that part.

\emph{Pending small.} Take the whole piece as one part and put the
completed positions first. Indeed, each pending
$y$ is delayed with $b_y\le c<c_y$,
so every completed $x$ opposite it satisfies $b_x<c_y$ and belongs
to $R_y$. The completed positions only lose predecessors.

\emph{Pending big.} Cut just before the big position of rank
$q+1$ on $u$ for each possible value $q$ of $q_i$, whenever
that position lies in this piece. By \cref{clm:outer-prefixes}
this gives at most $2M+k+1$ parts. Each completed position now
permits either all big positions in its part as predecessors or none.

Keep the shortest initial segment containing every completed
position that permits none. This segment is empty if there is no
such position. Otherwise its last position $x^\ast$ cannot have
any big predecessor in the part, so the entire segment consists of
completed positions. Next place all the big positions and finally
all remaining completed positions, preserving both list orders.
The big positions only lose predecessors and all completed positions
that gain predecessors permit them.

For $x^\ast=x_2$, the rearrangement below saves three internal switches.
\begin{center}
\begin{tikzpicture}[x=1.03cm,y=.67cm,font=\small,
  complete/.style={draw=hordraw,fill=horfill,minimum width=9.5mm,minimum height=5mm},
  big/.style={draw=verdraw,fill=verfill,minimum width=9.5mm,minimum height=5mm}]
  \node[anchor=east] at (-.6,1) {before};
  \node[anchor=east] at (-.6,0) {after};
  \foreach \j/\a in {0/1,1/2,3/3,5/4}
       \node[complete] at (\j,1) {$x_{\a}$};
  \foreach \j/\a in {0/1,1/2,5/3,6/4}
       \node[complete] at (\j,0) {$x_{\a}$};
  \foreach \j/\a in {2/1,4/2,6/3}
       \node[big] at (\j,1) {$y_{\a}$};
  \foreach \j/\a in {2/1,3/2,4/3}
       \node[big] at (\j,0) {$y_{\a}$};
  \node[anchor=west] at (6.6,1) {5 switches};
  \node[anchor=west] at (6.6,0) {2 switches};
\end{tikzpicture}
\end{center}

In either case the permitted rearrangement has at most two internal
switches and creates at most one switch at each end. By minimality,
the chosen word has at most four internal switches per part, hence at
most five status runs.
\end{claimproof}

By \cref{clm:outer-cuts,clm:outer-switches} the number of runs on
the edge is at most $5(4k+4M+9)(2M+k+1)$.
Only the cuts depend on the stage. The rearrangements merely compare
switch counts, so the same word satisfies the bound at every stage.
\end{proof}

\paragraph{Outer schedule guarantee.}
For a suitable residue, deletion, labeling and rounding together
lose at most $3/k$ of the comparison profit after \cref{sec:bins,cor:side}.
No bin cost increases. Among the candidates of \cref{sec:windows}
is a nested sequence of sets $I_c$ that offers each remaining item
once. One word per edge works for all stages.

Append the padding of \cref{def:charge} last and keep it pending
through stage $Z+1$. This adds at most one run per edge to the bound
in \cref{lem:runs}. Mark completed runs filled and pending runs
unfilled. Their endpoints lie on the prefix grid of \cref{lem:grid}
augmented by zero and the strip budgets. The incident words of a strip
agree on its list, charges and stages. Thus their filled projections
coincide, and taking the union of their cuts cannot split an entry
because each cut is a list prefix sum.

\subsection{The inner schedule and the two tables}\label{sec:dp}

In \cref{sec:windows} six blocks contribute to one stage.
In general, arbitrarily many can. Huber et al.~\cite[Lemma~38 and Section~5.10]{HJP26}
process horizontal blocks within an outer transition. We retain the current
palette and visit each delayed block once, in both strip directions.

The \emph{word} fixes the margins. The \emph{schedule} fixes when we
choose the entries. A predecessor may be chosen later because its
depth is reserved. When can we insert a sensitive row with many delayed
predecessors on the left and few on the right? We wait until fewer
than $k$ relevant predecessors remain pending at \emph{each} end.
Rounding at the end that makes us wait pays for rearranging both ends.

We construct a filling for one outer transition in three steps.
\begin{enumerate}[leftmargin=2em,label=\arabic*.,itemsep=2pt]
\item Fix the breakpoints and classify the new segments
(\cref{sec:inside,sec:kinds}).
\item Form packets and prepare delayed intervals
(\cref{sec:kinds,sec:inner}). Only this step loses profit.
\item Choose insertion times and rearrange the words to bound
the gaps at every step (\cref{lem:inner}).
\end{enumerate}

\subsubsection{One outer transition}\label{sec:inside}

Fix $1\le c\le Z+1$. The new items $I_c\setminus I_{c-1}$ with
$b_i=c$ are \emph{current} and those with $b_i<c$ are \emph{delayed}.
At $Z+1$ only delayed items remain. Stage $Z+2$ supplies the final
padding.

On each edge superimpose the status runs of \cref{lem:runs}
before and after stage $c$. A run already completed or still pending
stays intact. The new segments consist exactly of stage-$c$ positions.
Since each position has the same stage on both edges, the projections
agree separately for each label, as required by \cref{def:transition}.
We subdivide only new segments.

\subsubsection{Three kinds of new segments}\label{sec:kinds}

\begin{lemma}[Kinds of segments]\label{lem:kinds}
Within the new segments we can reorder positions, keeping the words
permitted, and add boundedly many breakpoints on the outer prefix grid
so that each resulting new segment has one of the following forms.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=1pt,topsep=3pt]
\item One strip advances, using a single type from \cref{def:types}.
\item Both strips contribute robust current positions.
\item One strip contributes delayed positions and the other sensitive
      current positions.
\end{enumerate}
\end{lemma}

\begin{proof}
At stage $c-1$ the current positions of stage $c$ were big and the delayed ones
small. By \cref{lem:labels}(c) fewer than $k$ current positions precede
the last delayed one on a list. Among current positions of this block
the sensitive ones precede the robust ones, by nesting of the reference
prefixes. Up to the last delayed position there are at most $k$
delayed runs and $k-1$ intervening current positions. The remaining
current suffix has at most two runs. Thus $2k+2$ type runs per list
suffice, also when no position is delayed. In each new segment cut
immediately before a change of type on either projected list.

In a piece with two delayed lists, each reserves the other in full,
by \cref{def:permitted}, so concatenate them in either order.
Against a robust current list
put the delayed list first. Only the robust positions gain predecessors,
all reserved. If both lists are current and one is sensitive, fewer
than $k$ positions of the other list in this piece precede the last
sensitive position on the chosen list, by its permitted prefix.
This gives at most $2k+1$ single-list runs. Cut each of these three
cases into single-list runs. The other pairs give (2) and (3).
All changes preserve both list orders and all comparisons outside
the pieces. Each new endpoint uses two existing list prefix sums.
\end{proof}

Thus only case (3) couples a current position to an earlier
block. In case (2) the two robust lists can be inserted together
at the end. In case (1) the order on that edge is already fixed,
although the timing may still depend on the opposite edge.

\paragraph{Compression and exchange.}
Project the breakpoints of this outer refinement from both edges onto
each strip. A new elementary interval has a single type and projects
into one prescribed new segment on each edge. Use \cref{lem:compression}
once on the current pool and separately on each nonempty delayed
block of this stage. For the current pool the destinations are the
current elementary intervals and the bins. For each earlier block use
the delayed intervals and the bins. An interval inherits its strip's
options, with true lengths as keys. The reference assignments consist
of the real entries and bin assignments of the respective pools.
The single-block bound of \cref{sec:two-apps} applies. For a delayed
interval sum~\eqref{eq:tail} over the blocks before making any exchange.

Regard a selected singleton as a packet. Apply \cref{lem:exchange}
to each new interval, first on horizontal strips and then on
vertical ones, using temporary copies as needed.

\paragraph{What an exchange preserves.}
Both incident words, when present, use the same list of packets in
nonincreasing length order, charged their thicknesses. On either
edge the exchange is confined to the subword from the first to the
last position of the interval. This subword lies in one prescribed
new segment and keeps both endpoints. A later exchange on a
neighbor preserves our list order. Thus all prescribed breakpoints
survive, including those of other stages.

Close each interval with the final spacer from the exchange,
called its \emph{end spacer}.\phantomsection\label{nt:endspacer}
Include it even when the slack is zero. Transfer all depth saved by later deletions and rounding to
this spacer without moving it in either word. A neighbor before the
spacer sees at most its former depth. One after it sees exactly the
prescribed total. A new position inherits its interval's type,
even if it is a spacer. We no longer test membership in the sets
$D_i$, which concerned the original positions only.

Apply \cref{lem:grid} to the packets in each current interval,
measuring from its start and retaining marked positions as spacers
of the same type. There are $O(\log(2N))$ current positions in all,
since one description covers them and there are boundedly many end
spacers. We can now erase a zero-charge end spacer of a current
interval on every incident edge. Its charge will never
change. Keep the end spacers of delayed intervals through
the construction of the inner schedule.

\subsubsection{When to insert a sensitive position}\label{sec:inner}

\paragraph{Preparing delayed intervals.}
In each delayed interval set aside the end spacer. Apply
\cref{lem:mark-threshold} in packet order, with block index as size
and profit as weight. Delete the marks. Move each survivor to the
\emph{earliest} marked position strictly before it with a larger
block, if one exists. In both words replace each vacancy by its
arrivals in increasing block order, breaking ties consistently.
All moves refer to the lists before the deletion. The construction
resembles the proof of \cref{lem:labels}, now within a single interval
and without length labels.

A packet contains at most $N$ items of one block. Across distinct
blocks packet thicknesses therefore differ by a factor greater than
$N^5$. Even $N$ arrivals together fit in the deleted charge. Each
arrival is no longer than the former occupant. The charge through
each original position before the end spacer can only decrease, so
the arrivals pass the tests at their new places and all other tests
remain valid.

Write $b_j$ for the block of packet $j$ in the resulting interval.
For every $b$ we have
\begin{equation}\label{eq:delay-prefix}
     b_j\le b\quad\Longrightarrow\quad
     \bigl|\{h<j:b_h>b\}\bigr|<k .
\end{equation}
It suffices to check the last packet of block at most $b$, if any. Indeed, let $a$
be the original site now holding that last packet. No marked site of
block above $b$ lies strictly before $a$, by the earliest-vacancy
rule. Thus fewer than $k$ original sites of block above $b$ precede
$a$, by threshold marking. No earlier vacancy could receive a packet
of block above $b$, and at $a$ such packets come last.

Call the resulting words the \emph{intermediate
words}.\phantomsection\label{nt:intermediate} Round the
surviving delayed packets by \cref{lem:grid} within each interval.
Keep each marked position as a spacer with its old block index and
restore the endpoint as above. These two operations lose at most
$2/k$ of the delayed packet profit.

\paragraph{A common time at both ends.}
Cut each new segment at changes of elementary interval on either
projected list and isolate every end spacer. Each resulting
\emph{piece} uses at most one interval per list. A piece with
delayed and sensitive positions is \emph{mixed}.\phantomsection\label{nt:mixed}

Consider a sensitive position $f$. On each edge $e$ where its piece
is mixed, take the prefix of the opposing delayed interval before
$f$. Count from the \emph{start of the interval}, including earlier
pieces. Write $q_e(f)$\phantomsection\label{nt:q} for the $k$th
largest block in this prefix, or zero if it has fewer than $k$
positions. Thus $q_e(f)\le b$ precisely when fewer than $k$
positions in the prefix have block above $b$.

Insert delayed positions at their blocks. The first step at which
the preceding condition holds at every mixed end of $f$ is
\phantomsection\label{nt:time}
\[
 \cin_f=\max\bigl(\{0\}\cup
     \{q_e(f): f\text{ is in a mixed piece on }e\}\bigr).
\]
Insert $f$ at this step on all its incident edges. Robust positions
and end spacers go last. Positions turned into spacers by grid
rounding keep their steps.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.78cm,y=.7cm,font=\small,
  delay/.style={draw=hordraw,fill=horfill,minimum height=5.3mm,
    minimum width=5.3mm,inner sep=1pt},
  sens/.style={delay,draw=verdraw,fill=verfill},
  endsp/.style={delay,draw=neutraldraw,fill=white}]
  \node at (2,1) {Before the extension};
  \node at (11,1) {After the extension};
  \node[anchor=east] at (-.65,0) {Left edge};
  \node[anchor=east] at (-.65,-1.2) {Right edge};
  \foreach \offset in {0,9}{
    \foreach \y in {0,-1.2}{
      \draw[line width=1.02pt] (\offset-.52,\y-.46)--(\offset-.52,\y+.46)
         (\offset+4.52,\y-.46)--(\offset+4.52,\y+.46);
      \node[endsp] at (\offset+4,\y) {$E$};
    }
    \foreach \i/\v in {0/2,1/4,3/5}
      \node[delay] at ({\offset+\i},0) {$\v$};
    \node[sens] at ({\offset+2},0) {$f$};
  }
  \foreach \i/\v in {0/1,2/1,3/3,9/1,10/1,12/3}
    \node[delay] at (\i,-1.2) {$\v$};
  \foreach \i in {1,11}
    \node[sens] at (\i,-1.2) {$f$};
  \node at (6.5,0) {$q_L(f)=2$};
  \node at (6.5,-1.2) {$q_R(f)=0$};
  \draw[densely dashed,line width=1.02pt] (10.5,-.5)--(10.5,.5);
\end{tikzpicture}
\caption{Two edges of a sensitive row $f$, with $k=2$, in the
intermediate words of the stage-six example. Solid bars
delimit each delayed interval, numbers give blocks and $E$ is the
end spacer. Even a later cut at the dashed line leaves the saving
from blocks $2,4$ available at $f$, since $E$ follows $f$. This
pays for the extra block-$1$ predecessor on the right edge.}

\label{fig:inner-stage}
\end{figure}

\paragraph{Inside stage six.}
We recover the words in \cref{sec:windows} by applying the preparation
to two longer lists with the same dimensions. The sensitive
row $f$ fills its current interval of depth $T$, so we erase its
end spacer. On each side take one delayed interval of unit-profit
packets in the following order, omitting its end spacer.
\[
  \text{left}\quad 2\;\;2'\;\;4\;\;4'\;\;f\;\;5,
  \qquad
  \text{right}\quad 1\;\;1'\;\;f\;\;1\;\;1'\;\;3.
\]
Each prime denotes an extra packet of that block. Give $f$ and
all preceding columns length $19T/2$ and all later columns length
$17T/2$. The six preceding columns together take at most
$6t^{(5)}<T/2$. Exactly the shorter columns fit after $f$.

For $k=2$ break ties in favor of the later packet. On each delayed
list the two colors in \cref{lem:mark-threshold} alternate, so the
primed packets form the lighter class. No later packet has a smaller
block. Deleting the marks therefore gives exactly the two words
on the left of \cref{fig:inner-stage}.

The left prefix has blocks $2,4$ and the right prefix has only block $1$.
Thus $q_L(f)=2$, $q_R(f)=0$, and the common insertion step is $2$.
With this step fixed, we let the second block-$1$ position
on the right pass $f$ (\cref{fig:inner-stage}).
Even if rounding replaces this position by a spacer, the charge
it adds is at most $2t^{(1)}$,
whereas rounding the left prefix saves at least $3t^{(2)}/8$.
The latter exceeds the former even though the saving and the
extra charge occur at opposite ends of the row.

After step $2$, the two words have the following status, with
filled boxes for inserted positions and dashed boxes for pending
ones. Numbers still denote blocks.
\begin{center}
\begin{tikzpicture}[x=.92cm,y=.65cm,font=\small,
   inserted/.style={draw=hordraw,fill=horfill,minimum width=7mm,minimum height=5mm},
   waiting/.style={draw=neutraldraw,dashed,minimum width=7mm,minimum height=5mm}]
  \node[anchor=east] at (-.58,0) {Left};
  \node[anchor=east] at (6.42,0) {Right};
  \foreach \j/\a in {0/2,2/f,7/1,8/1,9/f}
    \node[inserted] at (\j,0) {$\a$};
  \foreach \j/\a in {1/4,3/5,10/3}
    \node[waiting] at (\j,0) {$\a$};
\end{tikzpicture}
\end{center}
The left block-$4$ position precedes $f$ in the word and will
be filled two steps later. Steps $3,4,5$ fill the remaining
column positions, in that order. The final step restores end
spacers, omitted here.

\begin{lemma}[Inner order]\label{lem:inner}
Fix $k\ge2$ and a stage $1\le c\le Z+1$. Let $\Npc$ bound the number of pieces
per edge used to define the insertion times. The mixed pieces admit
a single choice of interleavings preserving both list orders and
all length tests. On each edge we can subdivide the pieces into at
most $3\Npc$ parts in total, independent of the step, with at most
$2k$ runs of inserted and pending positions per part after every
inner step.
\end{lemma}

\begin{proof}
\claimsfor{lem:inner}
The saving at the end that determines $\cin_f$ pays for any
increase in \emph{both} margins of $f$. We use it to let earlier
blocks pass $f$, so that every change from pending to inserted
can be charged to one of fewer than $k$ delayed positions in a part.

Keep the values $q_e(f)$ and $\cin_f$ fixed throughout. We first
show how to change the order at every mixed corner without
reversing two positions of the same list.

\begin{auxclaim}[Extending the delayed prefixes]\label{clm:inner-prefixes}
We can subdivide into at most $3\Npc$ parts per edge so that sensitive
insertion times are nondecreasing within each part and each sensitive
$f$ can move right past successive delayed positions of block
below $\cin_f$ without changing either list order.
\end{auxclaim}
\begin{claimproof}
On an edge $e$, consider the sensitive positions of one piece
in their list order. If the
strip has a second edge, cut just before a sensitive position
whenever its piece on that second edge differs from that of the
preceding sensitive position. Do this even in a piece containing
only sensitive positions. Use the original partitions on both
edges for all these cuts, so that new cuts generate no further
requests. The two edges read the same list in the same order,
hence each opposite piece boundary induces at most one cut.
Each of the two strips on $e$ has at most one other incident edge.
Thus at most $2\Npc$ cuts are added to at most $\Npc$ original pieces.

In a resulting part, the sensitive positions belong to a single
original piece at each end. On an edge where this piece is mixed,
their preceding delayed positions form nested prefixes of the
same interval. The $k$th largest block of a prefix cannot
decrease as it grows, with our convention of zero before the
prefix has $k$ positions. At an end with no mixed piece we may
use zero throughout. The maximum $\cin_f$ is therefore
nondecreasing along the sensitive positions of this part.

In a part containing both types, number the delayed positions
$1,\ldots,n_{\rm d}$ in list order and denote their blocks by
$b'_1,\ldots,b'_{n_{\rm d}}$. Let $p_f$ be the number of these positions
preceding $f$ before any change of order. Starting just after
this prefix, let consecutive delayed positions pass $f$ until
we encounter the first block at least $\cin_f$ or reach the
end of the part. In other words, put $f$ after exactly
\[
 p'_f=\min\bigl(\{n_{\rm d}\}\cup
    \{j-1:p_f<j\le n_{\rm d},\ b'_j\ge\cin_f\}\bigr)
\]
delayed positions of this part (\cref{fig:inner-stage}). The original
prefix lengths $p_f$ are nondecreasing. Increasing either $p_f$ or
$\cin_f$ can only remove candidates for the minimum. Thus the
$p'_f$ are nondecreasing as well. Place ties in sensitive list order.
This defines a single interleaving preserving both lists, and
$p'_f\ge p_f$ ensures that delayed positions only lose sensitive
predecessors. Leave all other parts alone.
\end{claimproof}

The only possible cost of the extension is an increase in the
margins of a sensitive position. It can occur on the edge
\emph{opposite} the one that determined its insertion time.

\begin{auxclaim}[Paying for both margins]\label{clm:inner-margins}
After rounding the delayed packets and extending the prefixes,
the sum of the two margins of each sensitive position is at most
its value in the intermediate words.
\end{auxclaim}
\begin{claimproof}
Compare with the intermediate words, just before rounding
the delayed packets. Rounding alone weakly decreases every
prefix charge up to the end spacer of
each delayed interval and preserves its total charge including
that spacer. The subsequent interleaving changes no comparison
between parts. It therefore suffices to check a sensitive position
$f$ that gains delayed predecessors. Write $c^\star=\cin_f$. We have
$c^\star>0$, since all block indices are positive.

Choose an incident edge $e$ with $q_e(f)=c^\star$. In its original mixed
piece, take the delayed prefix preceding $f$, measured from the
\emph{start of the elementary interval}, even if some positions
of this prefix lie in earlier parts. This is precisely the prefix
used in defining $q_e(f)$. There are at least $k$ positions in it.
The end spacer of that interval follows $f$, since the original
piece contains a delayed position of the interval and no end spacer.
In particular, the saving on this prefix has not yet been paid back
when $f$ is read, even if a later subdivision isolated $f$.

Let $t^\star$ be the $k$th largest\phantomsection\label{nt:star} unrounded packet thickness in
this prefix. Packets of a larger block are thicker than all packets
of a smaller block, so $t^\star$ is the thickness of a packet of block
$c^\star$. By~\eqref{eq:round} the margin on $e$ before changing the order
has decreased by at least $3t^\star/8$. All preceding full intervals
contribute exactly their old charges. On the other edge the margin
has not increased under rounding.

Consider any delayed position $j$ newly preceding $f$, on either edge.
Its block is below $c^\star$. Its unrounded packet thickness is therefore
less than $t^\star/N^5$. To bound its \emph{charge} we must also control
the rounding error. In its own delayed interval, fewer than $k$
positions of block at least $c^\star$ precede $j$, by the preparation
of that interval (\eqref{eq:delay-prefix} with $b=c^\star-1$).
Consequently the $k$th
largest thickness in the prefix through $j$ is also less than
$t^\star/N^5$, taking it to be zero for a short prefix. Applying
\eqref{eq:round} to that prefix bounds the charge at $j$ by
$2t^\star/N^5$. This argument includes positions rounded to spacers,
since they retain their old blocks.

The newly preceding positions on the two edges together number at
most $N$. Indeed, they come from distinct packets on the neighboring
strips, each originally containing at least one item. Thus the net
change in the sum of the two margins is at most
\[
                 -3t^\star/8+2Nt^\star/N^5<0 ,
\]
as $N\ge3$.
\end{claimproof}

By \cref{clm:inner-margins} every sensitive position passes its
length test. Delayed positions can only lose predecessors. Elsewhere
rounding can only decrease the margins. It remains to bound the number of gaps
created while filling these words.

\Needspace{4\baselineskip}
\begin{auxclaim}[Changes of status]\label{clm:inner-runs}
In every part of \cref{clm:inner-prefixes}, at most $k-1$ adjacent
pairs go from pending to inserted after any inner step.
\end{auxclaim}
\begin{claimproof}
Fix a step $0\le b<c$ and a part containing both sensitive and
delayed positions. Call a position \emph{inserted} if its step is
at most $b$. If none is inserted the claim holds. Otherwise let $x$
be the last inserted position in the word of this part.

Fewer than $k$ pending delayed positions precede $x$. For a delayed
$x$ this follows from~\eqref{eq:delay-prefix}, since extensions
preserve the delayed list. For a sensitive $x$, we have $q_e(x)\le\cin_x\le b$ on this
edge $e$. Thus fewer than $k$ delayed positions in its original
prefix had block above $b$. The extension added only positions of
block below $\cin_x$, all of which are inserted.

Now consider any change from pending to inserted. It cannot start
at a pending sensitive position $f$. The next sensitive position,
if any, is pending by monotonicity. The first delayed position
after $f$, if any in this part, has block at least $\cin_f>b$
by the stopping rule for $p'_f$. Thus every such change starts at
a distinct pending delayed position before $x$, giving the bound.

In a part containing only delayed positions the same count before
the last inserted position applies. A part containing only sensitive
positions has no such change by monotonicity. Robust positions finish together
and end spacers were isolated. After the final step all positions
are inserted.
\end{claimproof}

By \cref{clm:inner-runs} there are at most $k-1$ changes from
pending to inserted and hence at most $k$ in the reverse direction.
This gives at most $2k$ runs per part. Both the partition and the
interleavings were fixed before we chose the step.
\end{proof}

\paragraph{Inner schedule guarantee.}
The extra subdivisions served only to count runs. Erase any remaining
zero-charge end spacers on both edges. This changes no depth or test
and cannot add a run within a prescribed new segment.

The filling preserves all prescribed endpoints and never increases
bin costs. With $\alpha$ as in \cref{tab:alg-parameters}, compression
retains at least $(1-1/k)$ of the stage's comparison profit.
Marking and rounding keep at least $(1-2/k)$ of the rest.
The total loss before cycle cuts is at most $3/k$.

Each position has one insertion step common to all its incident edges.
Each step uses the current palette and at most one delayed palette.
After every step the new segments on each edge contain at most
$6k\Npc$ status runs in total (\cref{lem:inner}).

\subsubsection{The two tables}\label{sec:two-tables}

The algorithm tests breakpoints, colors, bin loads and length
inequalities without knowing the reference words, labels or values
$q_e(f)$ (\cref{tab:tables,fig:schedule-map}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 outer/.style={draw=neutraldraw,fill=neutral,inner sep=4pt,rounded corners=1.5pt},
 schedstep/.style={draw=hordraw,fill=horfill,minimum width=1.22cm,minimum height=.62cm,inner sep=2pt},
 conn/.style={-{Stealth[length=4pt]},neutraldraw},
 guide/.style={densely dashed,neutraldraw!80}]
\node[anchor=east] at (-.1,3.3) {Outer table};
\node[outer] (before) at (1.15,3.3) {$I_5,\pi_5,\mathbf z_5$};
\node[outer] (after) at (10.25,3.3) {$I_6,\pi_6,\mathbf z_6$};
\draw[conn] (before)--node[above] {one transition at stage $6$} (after);
\node[anchor=east] at (-.1,1.8) {Inner steps};
\foreach \j/\txt in {0/$0$,1/$1$,2/$2$,3/$3$,4/$4$,5/$5$,6/final}{
 \ifnum\j=2
   \node[schedstep,fill=verfill,draw=verdraw,thick] (n\j) at (.7+1.67*\j,1.8) {\txt};
 \else
   \node[schedstep] (n\j) at (.7+1.67*\j,1.8) {\txt};
 \fi
}
\foreach \j/\k in {0/1,1/2,2/3,3/4,4/5,5/6}
 \draw[conn] (n\j)--(n\k);
\draw[guide] (before.south west)--(n0.north west)
             (after.south east)--(n6.north east);
\node[anchor=east] at (-.1,.2) {Step $2$};
\node[draw=verdraw,rounded corners=2pt,fill=verfill!50,
       align=center,text width=5.3cm,inner sep=4pt] (pal) at (2.95,.2)
 {Delayed colors of block $2$\\and selected current colors};
\node[outer,align=center,text width=4.25cm] (scan) at (8.95,.2)
 {Fill the new portions\\on paths and cycles};
\draw[guide] (n2.south west)--(pal.north west)
             (n2.south east)--(pal.north east);
\draw[conn] (pal)--(scan);
\end{tikzpicture}
\caption{Outer stage $6$ for the intermediate words of
\cref{fig:inner-stage}. Here $I_c$
records the items offered through stage $c$, $\pi_c$ the partial staircases
and $\mathbf z_c$ the bin loads. At step $2$ the row $f$ is inserted at
both corners, although only the left corner receives a new column.}
\label{fig:schedule-map}
\end{figure}

\paragraph{One stage of the algorithm.}
Start with $I_0=\emptyset$ and the initial state. For each
$c=1,\ldots,Z+1$ proceed as follows.
\begin{enumerate}[leftmargin=1.65em,label=\arabic*.,itemsep=2pt]
\item \emph{Enter the stage.} Enumerate the next outer state and a
candidate $I_c$ from \cref{sec:windows}. Require $I_{c-1}\subseteq I_c$,
$b_i\le c$ for $i\in I_c$, and all remaining items in $I_{Z+1}$.
Enumerate a common refinement and types as in \cref{lem:kinds},
checking agreement on both edges and the forms of the new segments.
Fix these guesses and a current description throughout the inner
computation. Credit its bin profits and rounded loads once.
Initially all new outer segments are unfilled and no color is spent.
\item \emph{Generate offers.} Step zero offers any subset of current
colors. At each $b=1,\ldots,c-1$, guess one delayed description
for block $b$ (empty for an empty pool). Credit its bin profits
and rounded loads once. Offer its palette with any subset of unspent
current colors. The final step offers all remaining current colors
and allows end spacers.
\item \emph{Update at each step.} Mark every offered current color
spent, even if unused. Enumerate compatible states and refinements
inside the new segments. Retain all outer boundaries and never
split a filled segment. Fill the new portions by \cref{lem:cycles},
using each color only within its designated outer elementary
interval. Spacers need no color. Apply~\eqref{eq:update} for each
state, spent set and load vector. Forget the delayed description.
\item \emph{Close the stage.} Require all new outer segments filled.
Pass the best profit for each final load vector to the outer table.
\end{enumerate}
Stage $Z+2$ fills the remaining gaps with padding. One spacer per
remaining elementary interval suffices. Interleave these spacers
in list order within each prescribed segment.

If $\Ncol$ bounds the number of colors in one description\phantomsection\label{nt:ncol}
and $\Nint$ the number of new outer elementary intervals, use
$\nu=2\Ncol+\Nint$. At each step the comparison positions other than
end spacers correspond injectively to colors in the two palettes,
even when grid rounding turns positions into spacers. Each interval
contributes at most one end spacer.

\subsubsection{Correctness and running time}\label{sec:bounds}

\paragraph{Feasibility.}
The differences of the nested sets $I_c$ are disjoint on every path,
even for windows unrelated to any comparison solution. Each difference
partitions into the current pool and the individual delayed blocks.
Within a description the colors and bin sets have disjoint supports.
Each color is offered at most once and may be used at most once.
The length tests use true lengths and absolute margins, including
the fixed prefixes before the new segments. By \cref{lem:join} the
inner fillings form one filling of the outer refinement. Applying
the same lemma across outer stages proves feasibility.

\paragraph{Comparison.}
Take the outer runs from \cref{lem:runs} and, inside each prescribed
new segment, the maximal status runs from \cref{lem:inner}. A position
has one step on both edges, so these partitions give identical filled
depths on a common strip. Superimposing consecutive partitions splits
only previously unfilled segments and merges only segments now filled.
Each interval boundary is between list positions. Thus the constructed
words supply valid states and refinements at every cut.

Offer each chosen current color at the step of its position, including
positions rounded to spacers, and offer unused colors at the last
step. Keep the bin choices fixed. Compression never increases
the comparison cost in a bin. Since each nonempty addition accounts
for a distinct item, the rounding allowance of \cref{sec:bins} still
suffices. For a step of strip profit $p$ in
this comparison, \cref{lem:cycles} returns at least $(1-1/k)p$
with the same prescribed endpoints. The next state, loads and spent
colors remain available. Indeed the algorithm spends \emph{all}
offered colors, regardless of which ones the filling uses. Thus a
better history with these same data admits every continuation of
the comparison history. Forgetting internal boundaries when the
stage closes changes no margin. Induction in the two tables charges
the loss only to newly inserted entries.

\paragraph{Choosing the state bounds.}
First fix $k\ge\max\{2,12/\delta\}$ integral and let
$M=\max\{1,dk^2\}$. We use the following bounds per edge.\phantomsection\label{nt:bounds}
\[
\begin{aligned}
 S_{\rm out}&=5(4k+4M+9)(2M+k+1)+4
       &&\text{segments in an outer state},\\
 S_{\rm ref}&=2S_{\rm out}(4k+6)(2k+2)
       &&\text{segments in its refinement},\\
 S_{\rm in}&=S_{\rm ref}+120k(S_{\rm ref}+1)
       &&\text{segments in an inner state}.
\end{aligned}
\]
The first bound follows from \cref{lem:runs}, including padding.
Superimposing two outer states gives at most $2S_{\rm out}$
segments. In \cref{lem:kinds} each new segment gives at most
$4k+6$ type pieces, each cut into at most $2k+2$ segments. This
gives the second bound. The projections from both edges of a strip
now give at most $2S_{\rm ref}+2$ elementary intervals on it.
In particular we may take $\Nint=d(2S_{\rm ref}+2)$.

For the third bound, cutting at interval changes and isolating
end spacers requires at most three cuts per interval on either
projection. Hence
$S_{\rm ref}+2\cdot3(2S_{\rm ref}+2)\le 20(S_{\rm ref}+1)$,
so we may take $\Npc=20(S_{\rm ref}+1)$. By \cref{lem:inner}
the $3\Npc$ parts contribute at most $6k\Npc$ runs in total.
Retaining the fixed boundaries gives
$S_{\rm in}$, and $2S_{\rm in}$ suffices for a common refinement.

There are at most $2d+m$ destinations when fixing sides and at
most $\Nint+m$ in a stage pool. Their maximum $r_{\max}$ is now
fixed independently of $\alpha$. Thus the choice of $\alpha$ in
\cref{tab:alg-parameters} gives $20(r+1)\alpha\le 1/k$ in both
applications of \cref{lem:compression}.

\paragraph{Grids and enumeration.}
Use \cref{lem:grid} on all item thicknesses for the outer grid,
including zero and budgets. Enumerate the polynomially many outer
transitions and refinements. In a first pass through these
refinements, enumerate descriptions for the current pool and
for each delayed block \emph{separately}. Take the union of the offered
thicknesses, including each singleton alternative, and let $\Ncol$
be the maximum palette size, or zero for an empty family.
Apply \cref{lem:grid} to this polynomial set of thicknesses with
list size bound $N$. Indeed, each packet of a comparison interval
contains at least one distinct item before marking, and the end
spacer is excluded from the rounding. Translate the resulting grid by each
possible outer interval start and include all prescribed endpoints.
Every inner prefix is measured from just one such start, even after
our cuts. Hence this one grid suffices for a second pass in which we
evaluate the tables.

Here $\Ncol=O(\log(2N))$, so the subsets of a current palette and the
work of \cref{lem:cycles} are polynomial. The tables have boundedly
many coordinates per state, polynomially many bin loads and at most
$O((Z+1)^2)$ step indices. No product of descriptions over blocks
is enumerated. Each packet thickness and each finite profit is a sum
of at most $N$ input numbers. Grid coordinates combine boundedly many
such thicknesses with polynomial-bit coefficients and loads use
the steps in \cref{sec:bins}. All arithmetic has polynomial bit length.

\begin{proof}[Proof of \cref{thm:strip}]
With the preceding choices of $k$ and $\alpha$, \cref{tab:strip-loss}
lists the losses as fractions of the original optimum.
\begin{center}
\begin{minipage}{\linewidth}\centering\small
\captionsetup{hypcap=false}%
\captionof{table}{Losses in the proof of \cref{thm:strip}.}\label{tab:strip-loss}
\begin{tabular}{@{}p{0.83\linewidth}r@{}}
\toprule
Source of loss & Bound\\
\midrule
Bin guesses and choice of sides (\cref{sec:bins,sec:two-apps}) & $2/k$\\
Thickness residue, labels and outer rounding (\cref{sec:schedule}) & $3/k$\\
Compression over the disjoint stage pools (\cref{sec:kinds}) & $1/k$\\
One rounding for current packets or two operations for delayed packets
(\cref{sec:kinds,sec:inner}) & $2/k$\\
Opening cycles on newly inserted positions (\cref{lem:cycles}) & $1/k$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
For each operation its reference sets are disjoint across applications.
The comparison solution at that point is feasible after expanding
packets, dropping spacers and restoring fixed items, so its profit is
at most the original optimum. Thus the total loss is at most
$9/k<\delta$. Restore the fixed bin choices, expand packets, remove
spacers and lower charges to true thicknesses. This yields the
claimed profit in polynomial time for fixed $d,m,C,\delta$.
Only the \hyperref[cor:side]{choice of sides} uses the length ratio bound.
\end{proof}

\FloatBarrier

\section{Polygonal knapsacks and hardness}\label{sec:extensions}

Two restrictions enter the scheme at different points. The number
of sides of the knapsack affects how many objects the decomposition
produces. The relation between the two orientations of an item
enters when we fix its longitudinal side. We examine the two
restrictions separately.

\subsection{A bounded number of vertices}

Let $Q$ be a closed, bounded rectilinear region with rational
vertices. It may have holes or several disjoint components. Count
all boundary vertices in $v_Q$. Each packed rectangle must lie in
$Q$ and may touch its boundary.

\begin{theorem}[Bounded-complexity knapsacks]
\label{thm:polygon}
For every fixed $v_Q$ and $\eps>0$, the approximation scheme extends
to such a region with at most $v_Q$ boundary vertices. It permits
arbitrary profits, aspect ratios and prescribed orientation sets.
\end{theorem}

\begin{proof}
A partition of $Q$ into rectangles need not respect a good
packing. In \cref{fig:obstacle}, even a single item would be
lost if we required it to lie in one of the two pieces. We use
a grid to describe the \emph{exterior} of $Q$ and leave the
items free to cross grid lines inside $Q$.

Translate the bounding rectangle of $Q$ to $[0,W]\times[0,H]$
and draw both coordinate lines through each vertex. Each open
cell lies either inside or outside $Q$. Take the closures of the
exterior cells, including those in holes, as a family $\mathcal D$
of $O(v_Q^2)$ rectangular obstacles with pairwise disjoint interiors.
A positive-area rectangle in the bounding rectangle lies in $Q$
if and only if its interior misses all obstacle interiors. Indeed,
if a point of the rectangle lies outside $Q$, then so does a
nearby interior point off the grid, since $Q$ is closed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.2cm,y=1.2cm,font=\small]
 \foreach \offset in {0,5.6}{
  \begin{scope}[shift={(\offset,0)}]
   \fill[horfill] (0,0)--(2,0)--(2,1)--(1,1)--(1,2)--(0,2)--cycle;
   \draw[thick,neutraldraw] (0,0)--(2,0)--(2,1)--(1,1)--(1,2)--(0,2)--cycle;
  \end{scope}}
 \draw[very thick,verdraw,dashed] (0,1)--(1,1);
 \node at (.5,1.5) {$1\times1$};\node at (1,.5) {$2\times1$};
 \draw[-{Stealth},neutraldraw] (2.6,1)--(5,1)
 node[midway,above] {keep the L};
 \filldraw[pattern=diagonal hatch,pattern color=neutraldraw!72,draw=neutraldraw]
 (6.6,1) rectangle (7.6,2);
 \node[fill=white,inner sep=1pt] at (7.1,1.5) {$D$};
 \filldraw[fill=verfill,draw=verdraw,thick] (5.6,0) rectangle (6.6,2);
 \node[rotate=90] at (6.1,1) {$1\times2$};
\end{tikzpicture}
\caption{Cutting the L along the dashed line leaves no part
tall enough for the $1\times2$ item. Protecting the hatched exterior
cell $D$ allows the item to cross the cut.}\label{fig:obstacle}
\end{figure}

\paragraph{The structure theorem.}
In \cref{sec:protected}, include all obstacles as protected
rectangles of zero profit in every round. The initial protected
count is now $|\mathcal D|$. Rounds still start from the original
packing, and the sets of new exceptional items are still disjoint.
All reserves lie in free cells. The rule for choosing a receiving
cell remains valid since each source rectangle avoids the obstacle
interiors. \Cref{lem:corridor} ensures that the full arms avoid
the obstacles, so the translations inside the arms preserve this
property. Partition the complement of the arms only in the free
space, excluding all protected rectangles and reserves as before.
At the end put only the protected \emph{items} in singletons.
Thus \cref{thm:geometry} holds with the same profit bound and an
object bound $K=K(\rho,v_Q)$. Every free container and every full
strip rectangle lies in $Q$.

\paragraph{Finding the layout.}
Use the same candidate dimensions as in \cref{sec:guess}. For
each obstacle $D=[a^-,a^+]\times[b^-,b^+]$ and each free container or
full strip rectangle $[x^-,x^+]\times[y^-,y^+]$, guess one
inequality from
\[
       x^+\le a^-,\qquad x^-\ge a^+,\qquad
       y^+\le b^-,\qquad y^-\ge b^+ .
\]
These are difference constraints relative to the fixed origin.
The comparison layout witnesses one set of guesses, since the
physical strips can retain their original dimensions and the free
containers can shrink in place. Each frame lies inside its strip,
so its local placement requires no further test against obstacles.
There are at most $4^{K|\mathcal D|}$ additional guesses.

\paragraph{Filling the layout.}
Use the same inequalities to test whether a single rectangle of
given dimensions can be placed anywhere in $Q$. Remove infeasible
item orientations and reject any guessed frame that fails this
test in its prescribed orientation. Hence the maximum remaining
individual profit still lies between $\OPT/n$ and $\OPT$ for a
nonempty instance, where $\OPT$ now refers to $Q$. Moreover, if
an artificial frame entry is omitted, its contents alone can be
translated with the frame to a feasible position in $Q$. They
are worth at most $\OPT$, exactly the bound needed in the frame
reward argument of \cref{sec:guess}. The strip and bin algorithm
uses only the resulting dimensions and options. Its running time
is polynomial for fixed $v_Q$ and $\eps$, and the approximation
guarantee follows as in \cref{thm:main}.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}[Several knapsacks]\label{cor:several}
For fixed $q$, geometric knapsack admits a PTAS for $q$ rectangular
knapsacks, with each item usable at most once in total.
\end{corollary}
\begin{proof}
Translate the knapsacks apart, leaving positive gaps, and apply
\cref{thm:polygon} to their union with $v_Q=4q$. Each rectangle
is connected, so it lies in a single component. The one call to
\cref{thm:strip} uses a single copy of each item across all components.
\end{proof}

\subsection{An unbounded number of vertices}\label{sec:poly-hard}

Abrahamsen and Stade~\cite{AS24} proved NP-hardness of packing a
prescribed number of unit squares in an orthogonally convex polygon.
For rectangles of varying sizes we obtain hardness of approximation
in the same class of polygons.

\begin{theorem}[Unbounded-complexity knapsacks]\label{thm:polygon-hard}
It is NP-hard to approximate geometric knapsack within
$r=1+1/76000$ on simply connected rectilinear polygons monotone
in both axes, or on an unrestricted number of identical unit
squares as knapsacks. Each assertion holds with fixed orientations
or with rotations, for unit profits or profits equal to area.
\end{theorem}

\begin{proof}
Bansal and Sviridenko~\cite{BS04} ruled out an asymptotic PTAS
for two-dimensional bin packing without rotations. We use the
gap of Chleb\'ik and Chleb\'ikov\'a~\cite[Section~2, Theorems~A and~1]{CC09}.
Their yes instances fit in $B$ unit bins without rotations.
Their no instances need more than $(1+1/3800)B$ bins even with
rotations. Indeed, for three parts of size $s$ and $2s$ triples,
their proof gives $B=5s-3\beta$ and a gap of $(\beta-\alpha)/19$
bins, where $\beta=\lfloor0.979338843s\rfloor$ and
$\alpha=\lceil0.9690082645s\rceil$. Thus
$(\beta-\alpha)/(19B)>1/3800$ for all sufficiently large $s$.
With their perturbation $0<\delta\le10^{-4}$ every side is at
least $1/4-13\delta>0.24$, so every item has area greater than $1/20$.

The reduction joins unit bins along seams shorter than every item side.
For $m=B$ form the polygon
\[
 Q_m=\bigcup_{j=0}^{m-1}
      [j,j+1]\times[9j/10,9j/10+1].
\]
It consists of $m$ unit squares $B_0,\ldots,B_{m-1}$, each consecutive pair sharing a vertical
segment of length $1/10$ (see \cref{fig:polygon-hard}). The union is
simply connected, has $O(m)$ vertices, and its intersection with any
horizontal or vertical line is empty or an interval.
A rectangle crossing a shared side must have its entire vertical projection
inside the common height interval of length $1/10$. Since every item has
both sides longer than $1/10$, this is impossible. Hence a subset fits into
$Q_m$ if and only if it fits into $m$ unit bins, for either orientation rule.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.15]
  \foreach \j in {0,...,4}{
    \fill[horfill] (\j,{0.9*\j}) rectangle ({\j+1},{0.9*\j+1});
    \draw[thick,hordraw] (\j,{0.9*\j}) rectangle ({\j+1},{0.9*\j+1});
    \node at ({\j+.5},{0.9*\j+.5}) {$B_{\j}$};
  }
  \foreach \j in {1,...,4}{
    \draw[verdraw,line width=2pt] (\j,{0.9*\j}) -- (\j,{0.9*\j+.1});
  }
  \draw[neutraldraw,->] (2.65,.95) -- (2,1.85);
  \node[below,align=center] at (2.65,.95) {\small shared side of\\[-1pt]\small length $1/10$};
\end{tikzpicture}
\caption{A monotone polygon simulating five unit bins. Items with both
sides greater than $1/10$ cannot pass across a shared side.}
\label{fig:polygon-hard}
\end{figure}

Following~\cite[proof of Theorem~5]{CC09}, run the $r$-approximation
and accept if it omits at most $20(1-1/r)B$ items. In a yes instance
the total area is at most $B$, so there are fewer than $20B$ items.
For unit profits this gives the claimed omission bound directly.
For area profits divide the lost area, at most $(1-1/r)B$, by
$1/20$. Conversely, whenever the test accepts, putting each
omitted item in a separate bin gives at most
\[
       \bigl(1+20(1-1/r)\bigr)B
           = (1+20/76001)B < (1+1/3800)B
\]
bins, impossible in a no instance. This distinguishes the two
cases in polynomial time. The same argument applies directly
to $B$ separate unit squares.
\end{proof}

\subsection{Multiple-choice geometric knapsack}\label{sec:choice}

Sharma~\cite[p.~32:4]{Sharma21} studied multiple-choice
geometric knapsack in dimension $d$ and obtained a
$(1-\eps)3^{-d}$ fraction of the optimum. In the plane, each item
offers a set of ordered pairs of dimensions. We may choose at most
one pair and must use the orientation specified by that pair.
A rotatable rectangle has the two options $(w,h)$ and $(h,w)$.

\begin{theorem}[Multiple choice]\label{thm:choice-hard}
Multiple-choice geometric knapsack in a square does not admit a PTAS
unless $\mathrm{P}=\mathrm{NP}$, even with unit profits and at most two
alternatives per item. More precisely, for any sufficiently small fixed $\delta>0$ it is
NP-hard to approximate within $22/21-\delta$ with at most two alternatives,
or within $8/7-\delta$ with at most three alternatives.
\end{theorem}

\begin{proof}
We construct an instance whose optimum equals the maximum number of
simultaneously satisfiable clauses. As in Karp's reduction from
satisfiability to clique~\cite{Karp72}, groups enforce one choice
per clause.
The geometry must forbid complementary literals and allow every
consistent selection, including repeated occurrences. The key is
to make the thickness of a rectangle for variable $i$ more than
twice the total thickness of all selected rectangles for smaller
indices.

Let the formula have variables $x_1,\ldots,x_{\bar n}$ and $m\ge1$ clauses.
Each clause will give one group, with repeated clauses giving
distinct groups.
Choose the smallest power of two $R>2m+1$. For $i=1,\ldots,\bar n$ define
\[
 t_i=R^{i-\bar n-1},\qquad
 H_i=(1-t_i/2,t_i),\qquad V_i=(t_i,1-t_i/2).
\]
Give each group profit~$1$ and offer the rectangle
$H_i$ for a positive literal $x_i$ and $V_i$ for a negative literal
$\neg x_i$. The knapsack is the unit square.
There are as many alternatives in a group as literals in its clause.

\emph{From a packing to an assignment.}
The rectangles $H_i$ and $V_i$ cannot both be packed since their widths sum to
$1+t_i/2>1$, and so do their heights. Thus the choices made by a packing
are consistent with an assignment, setting $x_i$ true when an $H_i$ is
chosen and false when a $V_i$ is chosen. Variables not represented in the
packing can be set arbitrarily. Every packed group corresponds to a
satisfied clause.

\emph{From an assignment to a packing.}
For every satisfied clause choose one true literal and take the
corresponding rectangle. Process these rectangles in increasing order of
their variable index. Maintain $X$ as the total thickness of the vertical
rectangles placed so far and $Y$ as the total thickness of the horizontal
ones. Initially $X=Y=0$. Place the next rectangle at $(X,Y)$. Increase $Y$
by $t_i$ if it is $H_i$, or increase $X$ by $t_i$ if it is $V_i$.
It is disjoint in its interior from all previous rectangles, since
they are either entirely to its left or entirely below it.

All selected rectangles belonging to variable $i$ have the same
orientation. Hence, just before placing an $H_i$, the value of $X$
comes only from smaller indices, and
\[
 X\le m\sum_{j<i}t_j < \frac{mt_i}{R-1}<t_i/2.
\]
Its right side is therefore at most $1$. The top side is at most
$mt_{\bar n}=m/R<1$. For a $V_i$, the symmetric argument uses
$Y<t_i/2$ and $X+t_i\le m/R$. Thus all selected rectangles lie in the
unit square.

\Cref{fig:choices} illustrates the separation between successive
thicknesses for the two clauses $(\neg x_1\lor\neg x_2)$ and
$(x_1\lor x_2)$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=3.7cm,y=3.7cm,font=\small]
 \begin{scope}
  \draw[neutraldraw] (0,0) rectangle (1,1);
  \draw[hordraw,fill=horfill] (0,0) rectangle (.9375,.125);
  \draw[verdraw,fill=verfill] (.875,.0625) rectangle (1,1);
  \fill[neutraldraw] (.875,.0625) rectangle (.9375,.125);
  \node at (.45,.0625) {$H_2$};
  \node at (.9375,.55) {$V_2$};
  \draw[->,neutraldraw,thin] (.64,.32) -- (.90,.10);
  \node[above left,inner sep=0pt] at (.64,.32) {overlap};
  \node[below] at (.5,-.035) {opposite signs of $x_2$};
 \end{scope}
 \begin{scope}[shift={(1.55,0)}]
  \draw[neutraldraw] (0,0) rectangle (1,1);
  \draw[verdraw,fill=verfill] (0,0) rectangle (.015625,.9921875);
  \draw[hordraw,fill=horfill] (.015625,0) rectangle (.953125,.125);
  \node at (.48,.0625) {$H_2$};
  \draw[->,verdraw,thin] (.25,.68) -- (.009,.68);
  \node[right] at (.25,.68) {$V_1$};
  \node[below] at (.5,-.035) {different variables};
 \end{scope}
\end{tikzpicture}
\caption{For $R=8$, even in opposite corners $H_2$ and $V_2$ overlap
in a square of side $1/16$. On the right, $V_1$ needs only $1/64$ of the
width and fits beside $H_2$.}
\label{fig:choices}
\end{figure}

Thus the two optima coincide, and a packing yields an assignment of
at least its value. Scaling by $2R^{\bar n}$ gives integer dimensions and
coordinates of polynomial bit length. The ratios now follow from
H\aa stad's hardness results for MAX-E2-SAT and
MAX-E3-SAT~\cite[Theorems~6.16 and~6.1]{Hastad01}, respectively.
\end{proof}

\begin{observation}
The two-choice lower bound also applies to the conflict-graph model
of de Queiroz et al.~\cite{QHSM17} even for a matching. Make each
option an item and join the two options of each group of size two.
\end{observation}

Why does the reduction fail for rotations? In a clause
$(x_i\lor\neg x_j)$ with $i\ne j$, the options $H_i$ and $V_j$
have different thicknesses. If we allowed each option to rotate,
we could choose one per nonempty clause, turn all of them horizontally
and stack them in height at most $m/R$.

\clearpage
\appendix
\section{Frequently used notation and terms}\label{sec:notation}
Positions are counted from the outer edge. A spacer replacing an item
inherits its stage and block. Page numbers link to the definitions.
\newcommand{\definitionpages}[2]{\pageref{#1}\ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax\else,\,\pageref{#2}\fi}

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.173\linewidth}>{\raggedright\arraybackslash}p{.537\linewidth}>{\raggedright\arraybackslash}p{.179\linewidth}>{\raggedleft\arraybackslash}p{.067\linewidth}@{}}
\toprule
Symbol & Meaning & Reference & Page\\
\midrule
\multicolumn{4}{@{}l}{\emph{Packing and geometry}}\\[2pt]
$\eps$, $\rho$, $K$ & Target accuracy, layout accuracy and object bound & Thm.~\ref{thm:main}, Def.~\ref{def:layout} & \definitionpages{thm:main}{def:layout}\\
$\OPTlay$ & Best profit with at most $K$ objects at accuracy $\rho$ & \cref{def:layout} & \pageref{def:layout}\\
$u\sim s$ & Strips $u$ and $s$ share a corner & \cref{def:strip} & \pageref{nt:adjacent}\\
$L_s$, $T_s$, $\lmin_s$ & Span, transverse budget and base item length on $s$ & \S\S\ref{sec:strips}, \ref{sec:layouts} & \definitionpages{def:strip}{def:layout}\\
$\ell_i$, $t_i$ & Length and thickness of entry $i$ & \cref{def:word} & \pageref{def:word}\\
$x_{u,i}$ & Margin of entry $i$ towards neighbor $u$ & \cref{def:word} & \pageref{def:word}\\
$\eta$, $\kround$ & Loss per operation and number of rounds & \cref{sec:structure} & \pageref{nt:rounds}\\
$\lambda$, $\mu$ & Thresholds for long and short normalized sides & \cref{sec:protected} & \definitionpages{eq:scales}{eq:tiny-choice}\\
$g$, $\tau$ & Grid dimension bound and reserve side fraction & \cref{sec:protected} & \pageref{nt:mesh}\\
$w_*, h_*$ & Physical dimensions of the receiving cell & \cref{sec:protected} & \pageref{nt:receiver}\\
$\sigma$, $\omega$ & Reserve area scale and normalized arm width bound & \cref{sec:protected} & \definitionpages{nt:mesh}{eq:scales}\\
$\zeta$ & Extra height fraction for frames & \cref{sec:protected} & \pageref{eq:scales}\\
$\nbox$ & Bound on complement boxes and cuts & \cref{sec:protected} & \pageref{nt:boxes}\\
$\lcore$ & Core length of an arm, the base length of its strip & \cref{sec:from-corr} & \pageref{nt:lcore}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Filling strips and bins}}\\[2pt]
$d,m,C,\delta$ & Strip count, bin count, length ratio and accuracy & \cref{thm:strip} & \pageref{thm:strip}\\
$k_{\rm lay}$ & Prefix grid parameter for finding the layout & \cref{sec:guess} & \pageref{nt:klay}\\
$k$ & Loss parameter for filling the strips and bins & \cref{tab:alg-parameters} & \pageref{tab:alg-parameters}\\
$\gamma_j$, $Q_j$ & Charge at $j$ and cumulative charge through $j$ & \cref{lem:grid} & \pageref{lem:grid}\\
$\theta_j$ & $k$th largest thickness through $j$, or zero if $j<k$ & \cref{lem:grid} & \pageref{lem:grid}\\
$\nu$, $G$ & Bounds on positions per step and grid size per strip & \cref{sec:shape} & \pageref{sec:shape}\\
$E_i$ & Strips eligible for $i$ after fixing its longitudinal side & \cref{sec:schedule} & \pageref{nt:eligible}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Compression}}\\[2pt]
$\alpha,r$ & Grouping accuracy and number of destinations & \cref{lem:compression} & \pageref{lem:compression}\\
$D,F,p_*$ & Record count, allocation bound per record and high-profit threshold & \hyperref[nt:compression]{Proof of Lemma~\ref*{lem:compression}} & \pageref{nt:compression}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Outer schedule}}\\[2pt]
$n$, $N$ & Item count bound and its padded value & \cref{sec:blocks} & \pageref{sec:blocks}\\
$b_i$, $Z$ & Thickness block of $i$ and number of nonempty blocks & \cref{sec:blocks} & \pageref{nt:blocks}\\
$\tmax_c$ & Maximum thickness in blocks through $c$ & \cref{sec:blocks} & \pageref{nt:max}\\
$\lmark_E(b)$, $\lhat_i$ & Marked length threshold and common length label & \cref{lem:labels} & \pageref{lem:labels}\\
$\Tbig_{u,c}(r)$ & Total unrounded thickness of the first $r$ big positions on $u$ at stage $c$ & \cref{sec:windows} & \pageref{sec:windows}\\
$M$, $W_c$ & Interval bound and window at stage $c$ & \cref{sec:windows} & \definitionpages{sec:blocks}{eq:window}\\
$c_i$, $I_c$ & Stage of $i$ and set of items offered through stage $c$ & \cref{def:stage} & \pageref{def:stage}\\
$U_s$, $P_i$ & Merged neighbor list and reference prefix before $i$ & \cref{sec:runs} & \pageref{nt:us}\\
$R_i$, $D_i$ & Reserved positions and permitted predecessors & \cref{sec:runs} & \definitionpages{lem:room}{nt:allowed}\\
$\gamma(A)$ & Sum of charges in a set $A$ of positions & \cref{sec:runs} & \pageref{nt:charge}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Inner schedule and table sizes}}\\[2pt]
$q_e(f)$ & $k$th largest block in the opposing delayed prefix at $f$ on edge $e$, or zero if the prefix is shorter & \cref{sec:inner} & \pageref{nt:q}\\
$\cin_f$, $t^\star$ & Insertion step of $f$ and thickness paying for both margins & \cref{sec:inner} & \definitionpages{nt:time}{nt:star}\\
$\Npc$ & Bound on the pieces per edge in a stage & \cref{lem:inner} & \pageref{lem:inner}\\
$\Ncol$, $\Nint$ & Bounds on colors per description and on new outer elementary intervals & \cref{sec:two-tables} & \pageref{nt:ncol}\\
$S_{\rm out},S_{\rm ref},S_{\rm in}$ & Segment bounds per edge for outer states, refinements and inner states & \cref{sec:bounds} & \pageref{nt:bounds}\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{12\baselineskip}
\paragraph{Terms.}
Page numbers link to the definitions.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}p{.59\linewidth}>{\raggedleft\arraybackslash}p{.067\linewidth}@{}}
\toprule
Term & Meaning & Page\\
\midrule
\multicolumn{3}{@{}l}{\textit{Geometry}}\\[1pt]
Strip, span, budget, depth & A rectangle with an outer edge, its length along and across that edge, and the distance from it & \pageref{def:strip}\\
Word, margin, length test & An interleaving at a corner, the opposite thickness before an entry, and the second inequality of~\eqref{eq:feasible} & \pageref{def:word}\\
Layout, frame, container & A layout consists of strips, frames and containers. A frame holds containers inside a strip & \pageref{def:layout}\\
Corridor, arm & A path or cycle of perpendicular rectangles sharing end corners & \pageref{sec:fixed}\\
Core & The part of an arm outside its end corners & \pageref{lem:reassembly}\\
Slice, advance, sweep, time, band, mark & Sweep terminology with the two orders at a corner (\cref{tab:sweep-terms}) & \pageref{tab:sweep-terms}\\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\textit{Assignments and partial staircases}}\\[1pt]
Strip option, bin, cost & A strip option fixes the strip and the side used as length. A bin charges a cost against its capacity & \pageref{def:instance}\\
Charge, spacer, packet & Reserved depth, an entry without an item, and items sharing one position & \pageref{def:charge}\\
End spacer & Final spacer absorbing the unused depth of a new elementary interval & \pageref{nt:endspacer}\\
Corner path & The monotone path traced by an edge word & \pageref{def:path}\\
State, breakpoint, segment, elementary interval & Breakpoints delimit filled and unfilled path segments. Their projections from both ends partition a strip & \pageref{def:state}\\
Transition, refinement & Superimpose two states to identify the old, new and future segments & \pageref{def:transition}\\
Palette, color, position & A color offers a packet or a choice of items for one position. Colors in a palette have disjoint supports & \pageref{sec:shape}\\
Record, description, reference assignment & Eligibility and rounded densities, the enumerated bin sets and palette, and the assignment used for comparison & \pageref{nt:description}\\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\textit{Stages and insertion steps}}\\[1pt]
Block, small, big & Thickness classes and their status at a stage & \pageref{nt:blocks}\\
Label, window, center & A length label selects the first eligible stage whose window covers it. Centers specify the window intervals & \definitionpages{lem:labels}{eq:window}\\
Reference words & The words of the rounded comparison solution & \pageref{nt:reference}\\
Completed, pending & Already offered by the end of this stage or still to be offered & \pageref{sec:runs}\\
Current, delayed, sensitive, robust & For $c_i=b_i$, position $i$ is current. It is sensitive if each reference prefix has fewer than $k$ entries of block at least $b_i$. For $c_i>b_i$ it is delayed & \pageref{def:types}\\
Permitted word & The opposite-list predecessors of $i$ all belong to $D_i$ & \pageref{def:permitted}\\
Intermediate words & The words after preparing the delayed intervals & \pageref{nt:intermediate}\\
Piece, mixed piece & A subword using at most one interval per list, mixed if it contains both delayed and sensitive positions & \pageref{nt:mixed}\\
Insertion step & The common inner step $\cin_f$ of a sensitive position & \pageref{nt:time}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\section{Proof of \cref{lem:corridor}}\label{app:proofs}
\begin{proof}
\claimsfor{lem:corridor}
The first two claims cover the surviving bars by thin rectangles
called tracks. A cut on one track can force a cut on another
(\cref{tab:corridor-terms}). Between U-tracks a chain is monotone
in the grid. On a U-track we stop the chain if a proposed cut and
an earlier interior cut enclose little profit. Sorting the cuts at
which we continued therefore gives disjoint gaps of high profit.
For a grid with at most $g_0$ rows and columns, this bounds the number
of tests by $O(g_0^4(1+1/\eta))$ (\cref{clm:track-cost}).

\begin{table}[!htb]
\centering\small
\caption{Vocabulary of the proof of \cref{lem:corridor}.}
\label{tab:corridor-terms}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lp{.8\linewidth}@{}}
\toprule
Term & Meaning\\
\midrule
Bar & An unprotected rectangle, with a chosen direction along which its length is at least $\lambda$.\\
Seam & A side of a grid cell. A shared side counts once.\\
Port & A designated side of a box through which bars enter.\\
Channel & A box with ports on opposite sides of its cell. All its bars are parallel.\\
Corner box & A box with ports on adjacent sides of its cell.\\
Track & A maximal string of seams joined by channels over one transverse interval.\\
Dead end & An end of a track at a seam with no port on the other side.\\
U-track & A track with two corner ends whose staircases read its transverse interval in the same direction.\\
Cut & A transverse coordinate at which a track is subdivided. The bars straddling an interior cut become exceptions.\\
Mark & A recorded point of a corner staircase. Its two projections must be cuts.\\
Request & A cut for which a mark is missing at a specified corner end of the track.\\
Chain & A sequence of requests in which meeting one request creates the next.\\
\bottomrule
\end{tabular}
\end{table}

Let $P_0$ be the unprotected profit. If $P_0=0$, discard all
unprotected rectangles. Otherwise $0<\lambda\le1$. The specified axis
of a bar is its direction, the other its transverse axis.

Take a uniform square grid of mesh $\delta=1/\lceil5/\omega\rceil$.
Add the lines containing the sides of the protected rectangles.
There are at most $g_0=1/\delta+2s$ rows and as many columns.
Every open cell is either free or covered. Work with interiors
when testing for intersections and take closures for containment.

A cut at a transverse coordinate makes every bar of the corresponding
direction straddling it an exception. For horizontal bars this is a
horizontal cut. At most $1/\lambda$ of them meet the cutting line
in their interiors, since their open horizontal projections are
disjoint. The vertical case is symmetric. Apply these tests to the
grid lines. Henceforth every horizontal bar lies in one row and
every vertical bar in one column. A bar may cross many grid lines
perpendicular to its direction.

We first determine how bars can meet within a free cell. A
\emph{port} is a side of a box on the cell boundary through
which bars may enter. A channel has two opposite ports, a corner
box two adjacent ports. A port may be unused.

\begin{auxclaim}[Cell subdivision]\label{clm:track-cell}
After at most four transverse tests in a free cell, at most four
corner boxes and one channel with disjoint interiors cover the
surviving portions of bars in the cell, with each such portion
entering just one box through a port and each spanning bar
passing through a channel.
\end{auxclaim}
\begin{claimproof}
Fix all subdivisions using the bars left after the grid tests and
only then collect the new exceptions. A witness in one cell may
thus become exceptional in another. Omit all boxes of zero area.

Rescale a free cell to $[0,1]^2$. A horizontal bar meeting its interior
enters from the left or the right, since the original cell width is
less than $\lambda$. Count a bar spanning the cell on both sides,
even if it ends exactly on one of them. Similarly a vertical
bar enters from below, from above, or from both sides. Let
$x_\ell$ be the rightmost point reached from the left and $x_r$
the leftmost point reached from the right, measured along the
horizontal axis. Similarly let $y_b$ be the greatest height reached
from below and $y_t$ the least height reached from above. If a
family is empty, use the coordinate of its entering side.

A gap between the projections from opposite sides gives a channel.
If both pairs of projections overlap strictly, the four extremal
bars leave an empty rectangle in the middle.

\emph{Case 1.} Suppose $y_b\le y_t$. Cut the horizontal bars at
$y_b$ and $y_t$. The middle band $[0,1]\times[y_b,y_t]$ is a horizontal
channel. If $y_b>0$, choose $\xi_b$ strictly inside the horizontal
projection of a bottom bar reaching $y_b$. Split the \emph{lower}
band $[0,1]\times[0,y_b]$ at $\xi_b$. No horizontal bar in this band
can cross the split, since it would meet the chosen bar. We obtain
two corner boxes, making the vertical bars straddling the split
exceptional. Similarly, if $y_t<1$, split $[0,1]\times[y_t,1]$ at
an abscissa $\xi_t$ inside a top bar reaching $y_t$
(\cref{fig:cell-partition}a). This argument also applies, with
the axes interchanged, whenever $x_\ell\le x_r$.

\emph{Case 2.} Suppose $y_b>y_t$ and $x_\ell>x_r$. A horizontal bar spanning
the cell would separate the bottom bars from the top bars, forcing
$y_b\le y_t$. Similarly no vertical bar spans the cell. Choose $\xi_b,\xi_t$
as above. The two extremal vertical bars overlap in height. Reflect
the cell left to right if needed so that $\xi_b<\xi_t$, relabeling
$x_\ell,x_r$ accordingly. A horizontal bar cannot cross both abscissae,
since at every interior height at least one of them is blocked.
Thus the bars entering from the left stop by $\xi_t$, and those
entering from the right stop by $\xi_b$, giving
\[
                  \xi_b\le x_r<x_\ell\le \xi_t .
\]
In particular a left bar attaining $x_\ell$ passes $\xi_b$ and lies above
$y_b$. A right bar attaining $x_r$ passes $\xi_t$ and lies below $y_t$.
These four extremal bars determine the subdivision
in \cref{fig:cell-partition}b.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.77cm,y=.69cm,font=\small]
\begin{scope}
\fill[horfill!55] (0,2) rectangle (8,4);
\fill[neutral!90] (0,0) rectangle (8,2);
\fill[neutral!90] (0,4) rectangle (8,6);
\filldraw[fill=verfill,draw=verdraw] (2.65,0) rectangle (3.35,2);
\filldraw[fill=verfill,draw=verdraw] (4.65,4) rectangle (5.35,6);
\foreach \l/\r/\y in {0/2.1/.65,4.3/8/1.2,0/4/5,6/8/4.6,0/8/2.75}{
  \filldraw[fill=horfill,draw=hordraw] (\l,\y) rectangle (\r,{\y+.38});}
\draw[thick,neutraldraw] (0,0) rectangle (8,6);
\draw[neutraldraw,dashed] (0,2)--(8,2) (0,4)--(8,4)
(3,0)--(3,2) (5,4)--(5,6);
\node[left] at (0,2) {$y_b$}; \node[left] at (0,4) {$y_t$};
\node[above] at (5,6) {$\xi_t$}; \node[below] at (3,0) {$\xi_b$};
\node[] at (4,3.57) {\footnotesize channel};
\node at (4,-1.12) {(a) $y_b\le y_t$};
\end{scope}
\begin{scope}[shift={(10,0)}]
\foreach \x/\y/\a/\b in {0/0/3/4,3/0/8/2,5/2/8/6,0/4/5/6}{
 \fill[neutral!90] (\x,\y) rectangle (\a,\b);}
\filldraw[fill=horfill,draw=hordraw] (0,4.7) rectangle (5,5.3);
\filldraw[fill=horfill,draw=hordraw] (3,.7) rectangle (8,1.3);
\filldraw[fill=verfill,draw=verdraw] (1.15,0) rectangle (1.85,4);
\filldraw[fill=verfill,draw=verdraw] (6.15,2) rectangle (6.85,6);
\draw[thick,neutraldraw] (0,0) rectangle (8,6);
\draw[neutraldraw,dashed] (0,4)--(5,4) (8,2)--(3,2) (3,0)--(3,4) (5,6)--(5,2);
\draw[verdraw,densely dotted] (1.5,0)--(1.5,4) (6.5,2)--(6.5,6);
\node[left] at (0,4) {$y_b$}; \node[right] at (8,2) {$y_t$};
\node[below] at (3,0) {$x_r$};\node[above] at (5,6) {$x_\ell$};
\node[above] at (6.5,6) {$\xi_t$};\node[below] at (1.5,0) {$\xi_b$};
\node at (4,-1.12) {(b) $y_b>y_t$ and $x_\ell>x_r$};
\end{scope}
\end{tikzpicture}
\caption{Two subdivisions of a free cell. The gray rectangles at
its vertices are corner boxes. In (a) the vertical cuts pass
through two extremal bars, which become exceptions. In (b) the four
extremal bars force the central white rectangle to be empty.}
\label{fig:cell-partition}
\end{figure}

Indeed, cut left bars at height $y_b$ and right bars at height $y_t$.
Below $y_b$ a left bar stops by $\xi_b\le x_r$, and above $y_t$ a right bar
starts at or beyond $\xi_t\ge x_\ell$. Cut bottom bars at $x_r$ and top bars
at $x_\ell$. A bottom bar to the right of $x_r$ stops below $y_t$, since
its horizontal projection overlaps that of the right bar attaining
$x_r$. Symmetrically a top bar to the left of $x_\ell$ stops above $y_b$.
The four corner boxes are therefore
\[
 [0,x_r]\times[0,y_b],\quad [x_r,1]\times[0,y_t],\quad
 [x_\ell,1]\times[y_t,1],\quad [0,x_\ell]\times[y_b,1].
\]
Their interiors are disjoint. The central open rectangle
$(x_r,x_\ell)\times(y_t,y_b)$ contains no part of a surviving bar.

In either case every surviving bar meets just one box of the cell
in its interior. A spanning bar can occur only in the channel in
Case~1.
\end{claimproof}

Undo the local rescalings. We next join the channels so that a
bar crossing several cells belongs to a single track. A \emph{seam}
is a side of a grid cell, shared sides counted once. Include the
outside boundary and the sides of protected cells.

\begin{auxclaim}[Tracks]\label{clm:track-join}
After $O(g_0^2)$ further transverse tests, each remaining bar
belongs to one of $q=O(g_0^3)$ parallel or perpendicular tracks of
thickness at most $\delta$, whose interiors overlap only in corner
boxes and only between perpendicular tracks.
\end{auxclaim}
\begin{claimproof}
In a grid row, subdivide all vertical seams at the heights of all
port endpoints on these seams. Use the same subdivision on
every seam of the row, including the heights coming from either
side of each seam. Fix one positive interval of this subdivision.
Join consecutive seams if a horizontal channel connects
them throughout this interval. A maximal string of joined seams,
possibly just one seam, defines a horizontal \emph{track} with
this transverse interval. Between seams it consists of the
corresponding portions of the channels. At either end it enters a
corner box or stops at a seam with no port on the other side. In the former case extend it
straight across the box for now. Call the latter case a dead end.
A single seam can connect two corner boxes without a channel.
Omit isolated seams with no port on either side. Construct vertical
tracks in the same way in each column. Keep every positive-length
track, even if empty, so that the tracks partition every port.

Cut horizontal bars at the subdivision heights of their row and
vertical bars at the subdivision abscissae of their column. Every
surviving bar now belongs to one track. Indeed it crosses at least
one seam in its interior, since its length exceeds the mesh. In each
intervening cell it spans the cell, hence passes through a channel.
The first and last cells contribute portions of channels or of end
boxes. The whole transverse interval of the bar belongs to a single
subdivision interval. Parallel tracks have disjoint interiors, and
perpendicular tracks can overlap only within a corner box.

Each row has $O(g_0)$ seams and, by \cref{clm:track-cell},
$O(g_0)$ subdivision intervals. Each such interval lies within one
row, so its length is at most $\delta$. The same holds for columns.
Each interval yields at most one track per seam and each of its
endpoints requires just one transverse test in the row or column.
This gives the stated bounds.
\end{claimproof}

If no bar remains, we are done. Otherwise fix the $q$ tracks of
\cref{clm:track-join}. We now match the subdivisions at their ends.
Draw the separating staircase of \cref{sec:fixed} in each corner
box, starting at the vertex opposite the intersection of its ports.
For instance, with ports on the right and top, the starting vertex
is the bottom left one. A staircase point projects to one transverse
coordinate on each port. We want to mark points so that the cuts
on each port coincide with the projections of its marks. Then a
part of the staircase between consecutive marks pairs at most one
band on each port with at most one on the other. Begin by marking
the two endpoints of every staircase.

The transverse interval of a track is initially cut only at its
endpoints. At each corner end of the track, every cut requires a mark
projecting to it. Dead ends impose no requirement.
A mark at a boundary shared by two tracks on a port serves both
tracks there. There are at most $D=4q$ initial requests, two endpoints
of the transverse interval at each of two track ends. Whenever we add an
interior cut to a track, make the bars of that track straddling
the cut exceptional, as in the grid tests. Maintain the invariant
\begin{quote}
Every mark projects to cuts on both ports. Every \emph{interior}
cut is marked at all required ends, with one possible exception
during a chain, namely the far end of the most recent cut.
\end{quote}
The staircase endpoints satisfy the first condition, and initially
there are no interior cuts. Keep the unmet requests at track
boundaries on the initial list. Thus each chain removes at least
one initial request if it terminates. It remains to bound the
lengths of the chains.

Start a chain at an unsatisfied initial request. At each request
choose a staircase point with the requested projection. Such a point
exists since the staircase projects onto both ports. Its other
projection proposes a coordinate $v$ on the other port. If $v$ is already a cut,
including a boundary between tracks, mark the point and stop.
Any unsatisfied initial request elsewhere stays on the list.
Otherwise $v$ is interior to a unique track $E$. The
\emph{ordinary step} marks the point and cuts $E$ at $v$. If the
far end of $E$ is a dead end we stop. Otherwise we call the step
a \emph{continuation} and proceed with the request at that end.
This meets the current request and creates at most one new one.
Crucially, before this step every interior cut of $E$ has all
its required marks. The only possible missing interior mark is
on the incoming track, perpendicular to $E$. This lets us stop
some chains early.

Call a track with two corner ends a \emph{U-track} if the two
staircases read its transverse interval in the same direction
(\cref{fig:stop-chain}a). On each track $E$ with transverse
interval $I_E$, spread the profit of
every assigned bar uniformly over its transverse interval and
sum these measures to give $p_E$. Fix these measures before the
first chain. In particular, they have no atoms, their total mass
over all tracks is at most $P_0$, and they continue to bound the
profit of the bars left on the tracks. Put
\[
                        \beta=\frac{\eta P_0}{D}.
\]

The following stopping rule makes successive continuations on
the same U-track expensive. Whenever it applies, use it in place
of the ordinary step.

\begin{auxclaim}[Stopping at a U-track]\label{clm:track-stop}
On a U-track $E$ consider a new proposal $v$. On each side where
an interior cut exists, take the nearest one. Suppose the interval
$I$ between $v$ and one such cut $u$ satisfies $p_E(I)\le\beta$.
We can end the chain preserving the invariant and every old mark,
using at most two tests and discarding profit at most $\beta$.
\end{auxclaim}
\begin{claimproof}
Fix such a cut $u$. It has marks at both ends of $E$, and
there is no cut strictly between $u$ and $v$. Set aside as
exceptions the bars of $E$ straddling either endpoint of $I$. Discard
the remaining bars of $E$ whose transverse intervals lie in $I$.
Their full profit contributes to $p_E(I)$, and no bar of $E$ now
meets the interior of $I$ in its transverse projection.

Write the common transverse coordinate first, increasing in the
order in which both staircases read it. Denote the proposed point
by $(v,y)$, so $y$ is the requested coordinate. We use a single
local change. For a subpath from $(a,d)$ to $(b,h)$ with
$[a,b]=I$, replace it by
\[
                 (a,d)\longrightarrow(a,h)\longrightarrow(b,h).
\]
This postpones the advances of $E$ on $I$. No surviving bar of
$E$ uses these levels. At any interior level of the other port
the first coordinate can only decrease, leaving at least as much
room for the bars entering there. Thus separation is preserved. The order of $u,v$ determines which staircase to edit
(\cref{fig:stop-chain}b).

\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item If $u<v$, edit the incoming staircase from its last point
with first coordinate $u$ to $(v,y)$. Mark $(u,y)$ on the new
path. This meets the request for $y$, and $u$ already has its mark
at the far end. Here $v$ is only a test for exceptions.
\item If $v<u$, mark $(v,y)$ and cut at $v$. At the far end
let $(u,z)$ be the first old mark with first coordinate $u$.
Edit that staircase from its last point with first coordinate $v$
to $(u,z)$. Mark $(v,z)$ as well. The two marks match at $v$, and
$z$ was already a cut by the old mark at $(u,z)$.
\end{itemize}
Neither edit loses a mark. There is no mark with first coordinate
strictly between $u$ and $v$ or equal to $v$ on the staircase
being edited. In the first case we start after all marks at $u$,
possibly at the last such mark itself. In the second we end at
the first mark at $u$. This also handles flat portions of the
staircases. In either case the chain ends and the invariant holds
again.
\end{claimproof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.84cm,y=.74cm,font=\small]
\begin{scope}
\fill[neutral] (0,4.1)--(0,0)--(8,0)--(8,4.1)--(6,4.1)--(6,2)--(2,2)--(2,4.1)--cycle;
\fill[horfill] (0,.6) rectangle (8,1.45);
\draw[neutraldraw,thick] (0,4.1)--(0,0)--(8,0)--(8,4.1)
 (2,4.1)--(2,2)--(6,2)--(6,4.1);
\draw[neutraldraw,dotted] (0,2)--(2,2)--(2,0) (6,0)--(6,2)--(8,2);
\draw[verdraw,thick] (0,0)--(.45,0)--(.45,1)--(1.4,1)--(1.4,1.75)--(2,1.75)--(2,2)
 (8,0)--(7.25,0)--(7.25,1.12)--(6.6,1.12)--(6.6,2)--(6,2);
\foreach \h/\lab in {.6/a,1.45/b}{
 \draw[hordraw,dashed] (0,\h)--(8,\h);
 \node[left] at (0,\h) {$\lab$};}
\foreach \p in {(.45,.6),(1.4,1.45),(7.25,.6),(6.6,1.45)}
  \fill[verdraw] \p circle (1.6pt);
\foreach \x in {2.65,5.35}
 \draw[thick,hordraw,-{Stealth[length=5pt]}] (\x,.1)--(\x,1.9);
\draw[thick,neutraldraw,-{Stealth[length=5pt]}] (1,3.8)--(1,2.24);
\draw[thick,neutraldraw,-{Stealth[length=5pt]}] (7,2.24)--(7,3.8);
\node at (4,3.16) {U-track};
\node at (4,-.96) {(a) Common transverse order};
\end{scope}
\begin{scope}[shift={(10,0)}]
\fill[horfill] (2,0) rectangle (4,4.1);
\draw[neutraldraw,-{Stealth[length=4pt]}] (0,0)--(6.85,0);
\draw[neutraldraw,-{Stealth[length=4pt]}] (0,0)--(0,4.38);
\draw[neutraldraw,densely dotted] (0,3)--(2,3) (2,0)--(2,1) (4,0)--(4,3);
\draw[thick,verdraw,dashed] (2,1)--(3,1)--(3,2)--(4,2)--(4,3);
\draw[hordraw,very thick] (0,0)--(1,0)--(1,1)--(2,1)--(2,3)--(5,3)--(5,4)--(6.5,4);
\foreach \x/\l/\point in {2/a/Q_a,4/b/Q_b}{
 \node[below] at (\x,0) {$\l$};
 \fill[hordraw] (\x,3) circle (1.8pt) node[above] {$\point$};}
\node[left] at (0,3) {$h$};
\node at (3.36,-.96) {(b) Postponing an advance};
\end{scope}
\end{tikzpicture}
\caption{Stopping a chain of cuts. In (a) the two staircases read
the shaded interval from bottom to top. In (b) we plot the track's
transverse coordinate horizontally. Replace the dashed part by the
solid path through $Q_a=(a,h)$ and $Q_b=(b,h)$. For $u<v$ we replace a
proposed mark at $Q_b$ by one at $Q_a$. For $v<u$ we edit the other
staircase, keep the old mark at $Q_b$ and add $Q_a$.}
\label{fig:stop-chain}
\end{figure}

It remains to control the number of times a chain can continue.
The stopping rule bounds the passages through U-tracks. The grid
bounds the distances between them.

\begin{auxclaim}[Termination and cost]\label{clm:track-cost}
All chains terminate, and the total number of transverse tests,
including the grid and cell tests, is $O(g_0^4(1+1/\eta))$.
Only terminal steps discard profit, at most $D\beta=\eta P_0$ in total.
\end{auxclaim}
\begin{claimproof}
Consider any finite prefix of the procedure.

For each U-track $E$ let $r_E$ count its new interior cuts at which
the ordinary step continued the chain. Sort these cuts by transverse
coordinate. Between each consecutive pair the $p_E$-mass exceeds
$\beta$. Indeed, when the later cut was proposed, the earlier one
was already present. Any intervening interior cut would have provided
a nearer candidate with at most the same mass. A mass at most
$\beta$ would therefore have ended the chain by
\cref{clm:track-stop}. The intervals between
successive cuts have disjoint interiors. Since $p_E$ has no atoms,
their masses sum to at most $p_E(I_E)$. Summing the inequality
$r_E\le 1+p_E(I_E)/\beta$ over U-tracks gives
\[
 r_{\mathrm U}=\sum_{E\text{ a U-track}} r_E
 \le q+\frac{1}{\beta}\sum_{E\text{ a U-track}} p_E(I_E)
 \le q+\frac{D}{\eta}.
\]

For the remaining continuations, follow the sequence of grid
cells. A continuation turns from one port to the other in a corner
box, then traverses the proposed track to its far corner. Those
corners are in different cells, even when their ports share a
single seam. Two successive turns have the same sense precisely when
the intervening track is a U-track. For example, two left turns
joined by an eastward track bring us into the first corner from
above and out of the second upwards. Both staircases read the track
from bottom to top. If the second turn is to the right, the second
staircase reads it from top to bottom. Reflections give the other
cases. On a stretch without U-tracks, turns alternate. All crossings
are therefore in two fixed directions, say east and north. Each
increases the sum of the cell indices by one, so there are at most
$2g_0$ crossings.

There are at most $D$ chains, hence at most $r_{\mathrm U}+D$ stretches
between or outside U-track continuations. Thus at most $2g_0(r_{\mathrm U}+D)$
continuations use other tracks. There are at most $D$ terminal
steps, each using at most two tests. These bounds hold for every
finite prefix, so all chains terminate. Substituting
$q=O(g_0^3)$ and $D=4q$ gives the test bound, including the
$O(g_0^2)$ tests before the chains. Only a terminal step can
discard profit, so the total loss is at most $D\beta=\eta P_0$.
\end{claimproof}

Each test creates at most $1/\lambda$ exceptions. Thus
\cref{clm:track-cost} bounds both the number of exceptions and
the number of cuts. Every request has now been met.

\begin{auxclaim}[Matching the bands]\label{clm:track-arms}
The extensions of the bands between consecutive cuts into the
corner boxes can be chosen so that each band retains its bars and
meets at most one perpendicular band in its interior at each end,
in a corner spanning both thicknesses.
\end{auxclaim}
\begin{claimproof}
Subdivide each track at its distinct cuts. Each surviving bar
lies in one resulting band. At a corner end the projections of the
marks are now exactly the cuts on that port. In staircase order these projections are
monotone. Measure each coordinate in the direction of traversal. For
consecutive distinct cuts $a<b$ on one port, the last mark at
$a$ and the first at $b$ are consecutive on the staircase. Their
subpath is the unique part between successive marks projecting to
$[a,b]$, even if several marks project to the same cut.

Use local coordinates with the starting vertex at the origin.
For a part from $(x_0,y_0)$ to $(x_1,y_1)$, extend the horizontal
band $[y_0,y_1]$ from the right port leftwards to $x_0$ and the
vertical band $[x_0,x_1]$ from the top port down to $y_0$. Omit
zero bands. Throughout the horizontal band the staircase has
abscissa at least $x_0$, so every assigned horizontal bar is
retained. The same holds vertically. Perform this construction
at each corner end, leaving a dead end at its seam.

If both bands are positive, their overlap is precisely
$[x_0,x_1]\times[y_0,y_1]$, an end corner spanning both thicknesses.
A later vertical band starts at height at least $y_1$, above
the present horizontal band. A later horizontal band starts at
abscissa at least $x_1$, to the right of the present vertical band.
Thus no other pair of perpendicular bands intersects in its interior.
\end{claimproof}

Retain only the bands of \cref{clm:track-arms} with assigned bars.
Each gives one rectangular arm in free cells, of
thickness at most $\delta$ and length at least $\lambda$. The
two possible end corners leave at least $\lambda-2\delta>0$
between them. Each arm has at most one neighbor at either end,
and the same neighbor cannot occur at both ends since its thickness
is at most $\delta$. Hence the components are paths, cycles and
isolated arms. Their total number of arms is at most $q$ plus the
number of added cuts. Parallel arms have disjoint interiors and a
perpendicular arm is too thin to contain the bar. This proves
uniqueness and completes the proof.
\end{proof}

\bibliographystyle{alpha}
\bibliography{GK}

\end{document}